\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,fancyhdr,xcolor}
\definecolor{navy}{RGB}{24,45,65}
\definecolor{teal}{RGB}{0,92,96}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainthm}{Main theorem}
\usepackage[bookmarksnumbered,colorlinks,linkcolor=teal,urlcolor=teal,citecolor=teal,
  pdfauthor={Jamal Agbanwa},
  pdftitle={Finiteness of D(n)-quadruples for nonsquare n},
  pdfsubject={Two proofs of the finiteness assertion in Problem 1.7(d) and a Lean 4 formalisation},
  pdfkeywords={Diophantine quadruples, Pell equations, auxiliary polynomials, Lean 4}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\preprint}[1]{\href{https://hexagonmath.org/pdf/#1}{\texttt{Hexagon:#1}}}
\newcommand{\leanfile}[1]{\href{https://github.com/JAgbanwa/DujellaProject/blob/7fb28f0e439b451faf5265c0ab35fe4b926b522a/Problem\%201.7\%28d\%29\%20/Lean\%20formalization\%20/#1}{\texttt{#1}}}
\newcommand{\leanproject}{\href{https://github.com/JAgbanwa/DujellaProject/tree/7fb28f0e439b451faf5265c0ab35fe4b926b522a/Problem\%201.7\%28d\%29\%20/Lean\%20formalization\%20}{\texttt{JAgbanwa/DujellaProject}}}
\newcommand{\plainsection}[1]{\section*{#1}\addcontentsline{toc}{section}{#1}}
\makeatletter
\renewcommand*\l@section{\vskip 4.5pt plus 0.3pt\@dottedtocline{1}{0pt}{2em}}
\makeatother
\title{Finiteness of \(D(n)\)-quadruples for nonsquare \(n\)}
\author{Jamal Agbanwa}
\date{26 December 2026}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Finiteness of D(n)-quadruples for nonsquare n}{title}
\noindent{\small\sffamily\color{teal}\textbf{PREPRINT}\hfill 26 December 2026}\par
\vspace{1.15em}
\noindent{\LARGE\bfseries\color{navy}Finiteness of \(\boldsymbol{D(n)}\)-quadruples for nonsquare \(\boldsymbol{n}\)}\par
\vspace{0.55em}
\noindent{\large Jamal Agbanwa}\par
\vspace{0.65em}
\noindent\textcolor{teal}{\rule{\linewidth}{0.6pt}}\par
\vspace{0.55em}
\begingroup\small
\noindent\textbf{Abstract.}
Fix a nonsquare integer \(n\). We prove that there are only finitely many
quadruples of positive integers \(a<b<c<d\) for which all six pairwise
products increased by \(n\) are integer squares. This answers
Problem~1.7(d) in Dujella's list. Dražić previously proposed an effective
solution. We give two qualitative proofs. Both use a Pellian descent to
show that for every fixed \(M>0\), only finitely many quadruples satisfy
\(d\le c^M\). The first proof controls denominators and orders of vanishing
in two Pell parameters to bound \(\log d/\log c\) for large \(c\).
The second studies the relative growth of the first three entries and
excludes both possible outcomes of a subtraction process on their
limiting logarithmic proportions. Two formal proofs in Lean~4 establish
the same finiteness statement.
\par\medskip
\noindent\emph{Keywords.} Diophantine quadruples, Pell equations, auxiliary polynomials, Lean~4.\\
\emph{Mathematics Subject Classification (2020).} Primary 11D45, secondary 11D09.
\par\endgroup

\plainsection{The finiteness problem}
For \(n\in\mathbb Z\), a \(D(n)\)-quadruple is a set \(\{a,b,c,d\}\) of
positive integers, written in the unique order \(a<b<c<d\), such that
\[
  ab+n,\quad ac+n,\quad ad+n,\quad bc+n,\quad bd+n,\quad cd+n
\]
are integer squares. We allow zero as a square. Write \(D_{4,n}(N)\)
for the number of these sets with \(d\le N\).

\begin{mainthm}
For every integer \(n\) with \(n\ne t^2\) for all \(t\in\mathbb Z\),
there are only finitely many \(D(n)\)-quadruples. Equivalently,
\[
                 \sup_{N\ge1}D_{4,n}(N)<\infty .
\]
\end{mainthm}

Indeed, each quadruple is counted from \(N=d\) onwards. The count is
a nondecreasing sequence of integers, so boundedness is equivalent to
eventual constancy. The theorem includes negative \(n\). It gives no
explicit bound for the total count as a function of \(n\).

The nonsquare hypothesis is essential. For example, for every
integer \(r\ge2\) the set
\[
           \{r-1,\ r+1,\ 4r,\ 4r(4r^2-1)\}
\]
is a \(D(1)\)-quadruple~\cite[Problem~1.2]{List}, as one can check by
squaring \(r\), \(2r\pm1\), \(4r^2\pm2r-1\) and \(8r^2-1\).
For each fixed positive integer \(k\), multiplying the four entries
by \(k\) gives infinitely many \(D(k^2)\)-quadruples as \(r\) varies.

The question comes from Dujella's list~\cite[Problem~1.7(d), pp.~3--4]{List}.
The two unconditional proofs share the descent in Sections~1--6
and diverge after Theorem~\ref{thm:super}. The
\hyperref[sec:lean]{Lean formalisation} accompanies this preprint.
AI contributed substantially to the mathematical arguments, the writing
and the Lean code, as detailed in the \hyperref[sec:ai]{declaration of AI use}.

\clearpage
\plainsection{Earlier work and proof strategy}
Dujella stated the finiteness conjecture in 2008~\cite{D08}. It also
appears in his book~\cite[Conjecture~1.5.2]{Book}. See also
Dujella and Petričević~\cite[Conjecture~1]{DP}, who allow nonzero
integer entries. Here the entries are positive throughout.
For fixed nonsquare \(n\), the number of \(D(n)\)-triples with entries
at most \(N\) grows linearly in \(N\)~\cite{Badesa,DKM}.
The main theorem therefore implies that only finitely many of these
triples extend to a quadruple.

\paragraph{Dražić's earlier preprint.}
On 21 December 2026, Goran Dražić~\cite[Theorems~1 and~2]{Dr}
proposed an effective proof of the same finiteness assertion. He
combines a quantitative Pellian descent with the five near-squares
theorem of Dujella, Kazalicki and Slijepčević~\cite[Theorem~7.5]{DKS}.
In his notation, with \(B=100|n|\) and \(X_*=B^{10^{354}}\), his
Theorem~1 states
\[
             c\le X_*,\qquad \sup_N D_{4,n}(N)<X_*^{1.005}.
\]
It also gives an explicit bound for \(\log d\). His Theorem~2 bounds
\(\log c\) under \(d\le c^K\) for integral \(K\ge2\).
This is a quantitative counterpart of Theorem~\ref{thm:super} below.
The present paper gives two qualitative arguments and Lean proofs of
finiteness. We make no claim of priority for the finiteness assertion.
The Lean proofs do not verify Dražić's numerical bounds.

\paragraph{The common descent.}
Suppose that infinitely many distinct quadruples exist. Corollary~4
allows us to take a sequence with \(c\to\infty\). Sections~1--3 give gap
estimates and a polynomial bound for \(c\) in terms of \(b\).
After treating regular triples in Section~4, Sections~5 and~6 handle
the cases of growing and fixed \(a\). By Theorem~\ref{thm:super},
only finitely many terms lie in any fixed range \(d\le c^M\). Thus
\[
                         m=\frac{\log d}{\log c}\longrightarrow\infty .
\]

\paragraph{The first proof.}
Theorem~\ref{thm:pellpad} excludes this growth for every fixed \(n\ne0\).
Its conclusion also follows from the more general five near-squares
theorem~\cite{DKS}. For large \(c\), the products \(ab,ac,bc\) are
nonsquares, as shown at the start of Section~8. Each of \(ac,bc,ad,bd,cd\)
differs from a square by the fixed amount \(|n|\), which eventually
lies below the tolerance \(c^{1/K_0}\) of that theorem. Hence \(d\le c^{K_0}\).
Dražić makes this deduction in~\cite[\S1.1]{Dr} and derives an
explicit exponent in his Appendix~A. In Section~8 we prove the
fixed-shift estimate directly. As in the multiplicity problem of
\cite[\S7]{DKS}, one must control cancellation in a sparse family.
Here we obtain high divisibility before specialising the parameters.
If a low-degree curve passes through the point of evaluation, we
restrict the determinant argument to that curve.

\paragraph{The second proof.}
Sections~10--18 start from Theorem~\ref{thm:super} without using
Theorem~\ref{thm:pellpad}. We divide the first three logarithms by
\(\log(abc)\) and pass to a limiting direction. Successive subtractions
either reach a tie for the largest coordinate or continue indefinitely.
At a finite tie the coordinates satisfy a rational linear relation.
In the infinite case they are rationally independent. Sections~17 and~18
use these different arithmetic properties to rule out both alternatives.

\clearpage
\pdfbookmark[1]{Contents}{contents}
{\small\setlength{\parskip}{0pt}\tableofcontents}
\medskip
\noindent\textcolor{teal}{\rule{\linewidth}{0.5pt}}
\paragraph{Why the denominators matter.}
In Section~8 the two norm-one parameters are
\[
 u_0=\frac{(\sqrt{ac+n}+\sqrt{ac})^2}{n},\qquad
 v_0=\frac{(\sqrt{bc+n}+\sqrt{bc})^2}{n}.
\]
The denominators of their powers can grow exponentially in \(m\).
We impose vanishing conditions on an auxiliary polynomial in formal
parameters \(R,S\) before substituting \(R=ac,\ S=bc\). After clearing
denominators, high powers of \(c\) divide the resulting Taylor coefficients.
Size estimates then force exact vanishing. A determinant argument, also
on a possible algebraic curve through the point, rules out this multiplicity.

\paragraph{Conventions.}
Constants implicit in \(\ll,\ O\) may depend on \(n\)
and on explicitly fixed parameters. For positive \(Y\to\infty\),
\(X=Y^{o(1)}\) means \(\log X/\log Y\to0\) when \(X>0\).
A bound \(X\ge Y^{k-o(1)}\) means
\(\liminf\log X/\log Y\ge k\). All logarithms are natural.
We retain the theorem numbers of the original GitHub manuscript
for cross-reference. Numbers 12--16 are unused.
\clearpage

\section{An elementary gap}

\begin{lemma}\label{lem:gap}
For fixed nonsquare \(n\), every quadruple with \(c\) sufficiently
large satisfies \(d\gg_n a^2 c^3\).
\end{lemma}
\begin{proof}
Put \(z=\sqrt{cd+n}\), \(v=\sqrt{d/c}\), and
\(X_t=\sqrt{tc+n}\sqrt{td+n}-tz\) for \(t=a,b\). These \(X_t\) are
integers. Squaring gives
\begin{equation}\label{eq:gap}
 2zX_t=n(c+d-t)+(n^2-X_t^2)/t.
\end{equation}
If \(X_a=X_b=X\), subtraction gives \(X^2=n(ab+n)\). This is
impossible if \(ab+n\ne0\). If \(ab+n=0\), then \(X=0\) and
\eqref{eq:gap} gives \(c+d=a+b\), also impossible.
Rationalizing gives
\[
 X_t=\frac{n(c+d-t+n/t)}
 {\sqrt{(c+n/t)(d+n/t)}+z}=O_n(v).
\]
Since \(|X_b-X_a|\ge1\), subtracting \eqref{eq:gap} yields
\begin{equation}\label{eq:crude}
 cv\ll_n b+v^2/a .
\end{equation}

We show that \(v\to\infty\) whenever \(c\to\infty\).
Otherwise take a subsequence with \(v\) bounded. By \eqref{eq:crude},
\(b\asymp c\) on this subsequence. Put \(t=\sqrt{bc+n}\), \(y=\sqrt{bd+n}\).
The integer \(E=n(b+c+d)+2bcd-2tyz\)
is \(O(1/c)\) on that subsequence. Indeed, multiplying by its
counterpart with \(+2tyz\) gives
\(n^2((b+c-d)^2-4bc-4n)\), while that counterpart is of order \(c^3\).
Thus \(E=0\) eventually, and \(2t>b\) for large \(c\), so the ordering forces \(d=b+c+2t\).
Let \(r=\sqrt{ab+n},s=\sqrt{ac+n},x=\sqrt{ad+n}\).
Then
\[
 x^2-(r+s)^2=2(at-rs)-n,\qquad
 (rs)^2-(at)^2=n\{a(b+c-a)+n\}.
\]
As \(rs+at\gg ac\) here, the first difference is bounded.
Since \(x+r+s\to\infty\), integrality gives \(x=r+s\).
Substituting \(rs=at-n/2\) now gives
\(a(b+c+t-a)+3n/4=0\), impossible as \(c\to\infty\).
Hence \(b=o(cv)\). Absorbing \(b\) in \eqref{eq:crude} gives
\(v\gg_n ac\), as claimed.
\end{proof}
\section{A lower bound when the second entry grows slowly}

\begin{lemma}
Fix a nonsquare integer \(n\). Along any sequence of \(D(n)\)-quadruples
\(a<b<c<d\) with \(c\to\infty\) and \(b=c^{o(1)}\), one has
\[
 d\ge c^{9-o(1)}.
\]
\end{lemma}

\begin{proof}
Put \(v=\sqrt{d/c}\), \(z=\sqrt{cd+n}\), \(\delta=b-a\), and
\[
 X_t=\sqrt{tc+n}\sqrt{td+n}-tz\quad(t=a,b),\qquad
 w=X_a,\quad h=X_b-X_a.
\]
These last three quantities are integers. The cubic gap
\(d\gg_n a^2c^3\) gives \(v\gg_n c\).
We will prove successively for \(m=1,2,3\) that
\[
 v\ge c^{m-o(1)}\quad\Longrightarrow\quad v\ge c^{m+1-o(1)}.
\]
All rational heights below are the maximum of the absolute numerator
and positive denominator in lowest terms. A nonzero rational of height
at most \(c^{o(1)}\) has absolute value at least \(c^{-o(1)}\).

\medskip
\noindent\textit{Rational approximations.}
Write \(U=1/a\), \(V=1/b\), so \(0<V<U\le 1\). Define
\[
 g(u)=\frac{1}{1+\sqrt{1+u}},\qquad
 F_0(Z)=\frac{1+\sqrt{1+V/Z}}{1+\sqrt{1+U/Z}}.
\]
We construct monic polynomials \(P,Q\in\mathbb Q[T]\) of degree \(m\)
whose coefficients have heights at most \(c^{o(1)}\), satisfying
\begin{align*}
 Q(c)F_0(c/n)-P(c)
   &=c^{-m-1}\bigl(\kappa+O(c^{-1+o(1)})\bigr),\\
 Q(c)-P(c)&=\frac{n(U-V)}4 c^{m-1}+O(c^{m-2+o(1)}),
\end{align*}
where \(\kappa\ne0\) is rational of height at most \(c^{o(1)}\).

For \(Z>0\) and \(x>y\ge0\), the substitution
\(t=(x+y)/2+((x-y)/2)\cos\theta\) gives
\[
 \sqrt{(Z+x)(Z+y)}
  =Z+\frac{x+y}{2}
    -\frac1\pi\int_y^x\frac{\sqrt{(x-t)(t-y)}}{Z+t}\,dt .
\]
Rationalizing the denominator of \(F_0\) gives
\[
 UF_0(Z)=\sqrt{(Z+U)(Z+V)}-Z
              +\sqrt{Z(Z+U)}-\sqrt{Z(Z+V)}.
\]
Thus for a positive measure \(\mu\) on \([-U,0]\),
\[
 F_0(Z)=1-\int_{-U}^{0}\frac{d\mu(s)}{Z-s}.
\]
Indeed, under \(s=-t\), its density for \(0<t<U\), multiplied by
\(\pi U\), equals
\[
 \sqrt{(U-t)(t-V)_+}+\sqrt{(U-t)t}-\sqrt{(V-t)_+t}>0,
 \qquad x_+=\max(x,0).
\]
The representation holds as a Laurent expansion at infinity, so it
also applies at \(Z=c/n\) for negative \(n\) and large \(c\).
The moments of every fixed order are rational of height at most
\(c^{o(1)}\), by the binomial expansion of \(F_0\) and \(b=c^{o(1)}\).
The total mass is \((U-V)/4\).

Let \(q\) be the monic orthogonal polynomial of degree \(m\) for \(\mu\),
and \(p\) the polynomial part of \(qF_0\). The moment matrix is positive
definite because the density is positive on the whole open interval.
Its fixed size and Cramer's rule show that the coefficients of \(p,q\)
and the positive number \(J=\int q(s)^2\,d\mu(s)\) are rational of
height at most \(c^{o(1)}\). Orthogonality gives
\[
 q(Z)F_0(Z)-p(Z)=-\int\frac{q(s)}{Z-s}\,d\mu(s)
      =-JZ^{-m-1}+O\bigl(c^{o(1)}|Z|^{-m-2}\bigr)
 \qquad (|Z|\ge 2).
\]
The error bound follows from \(|s|\le1\) and the coefficient bounds.
Also \(p,q\) are coprime. Dividing by a common nonconstant rational
polynomial would give a denominator of degree \(<m\) whose first
\(m\) moments against \(\mu\) vanish, contradicting positive definiteness.
Indeed for a common factor of degree \(h>0\), the error after division
is \(O(|Z|^{-m-1-h})\) for fixed parameters as \(Z\to\infty\).
The polynomial part is still the divided numerator and the
coefficients of \(Z^{-1},\ldots,Z^{-m}\) are the negatives of
the corresponding moments of the divided denominator.
Taking \(Q(T)=n^m q(T/n)\), \(P(T)=n^m p(T/n)\) proves the stated
expansions with \(\kappa=-n^{2m+1}J\). The second expansion follows
from the coefficient of \(Z^{-1}\) in \(F_0\).

\medskip
\noindent\textit{An integer constraint.}
Rationalizing the square roots yields
\begin{align*}
 X_t&=nv\,g\bigl(n/(tc)\bigr)+E_t,\\
 E_t&=\frac{n}{v}\left[
 \sqrt{1+\frac n{tc}}\,g\bigl(n/(td)\bigr)
       -\frac tc g\bigl(n/(cd)\bigr)\right]\\
 &=\frac{n}{2v}\left[1+\frac{n/(2t)-t}{c}
                              +O(c^{-2+o(1)})\right].
\end{align*}
Since \(g(n/(ac))/g(n/(bc))=F_0(c/n)\), the rational number
\(L=Q(c)X_a-P(c)X_b\) satisfies
\[
 \frac{2L}{n}
 =\frac{v}{c^{m+1}}\bigl(\kappa+O(c^{-1+o(1)})\bigr)
 +\frac{c^{m-1}}{v}
 \left(\frac{\delta(4ab+3n)}{4ab}+O(c^{-1+o(1)})\right).
\]
Here the second coefficient is
\(n(U-V)/4+n(U-V)/2+\delta\). It is at least \(\delta/4\)
since \(ab+n\ge0\). The denominator of \(L\) is at most \(c^{o(1)}\).
Assuming \(v\ge c^{m-o(1)}\), the second term is
\(O(c^{-1+o(1)})\). Thus \(L\ne0\) implies \(v\ge c^{m+1-o(1)}\).

\medskip
\noindent\textit{Excluding exact equality.}
Suppose \(L=0\) along a subsequence. The two nonzero leading
coefficients in the last display give \(v=c^{m+o(1)}\).
There is a rational \(\lambda\) with
\[
 X_a=\lambda P(c),\qquad X_b=\lambda Q(c).
\]
Since \(P(c)=c^m(1+O(c^{-1+o(1)}))\) and \(X_a\sim nv/2\),
we have \(0<|\lambda|\le c^{o(1)}\) for large \(c\).
Coprimality gives \(A P+B Q=1\) with \(A,B\in\mathbb Q[T]\)
of degree less than \(m\). Solving this fixed linear system shows that
their coefficients have heights at most \(c^{o(1)}\).
Hence \(\lambda=A(c)X_a+B(c)X_b\) has denominator at most
\(c^{o(1)}\), and therefore height at most \(c^{o(1)}\).

Squaring the definition of \(X_t\) gives
\[
 2zX_t=n(c+d-t)+(n^2-X_t^2)/t.
\]
Set \(W(T)=\lambda P(T)\), \(H(T)=\lambda(Q(T)-P(T))\), and define
\begin{align*}
 Z(T)&=\frac{\delta(W(T)^2-n(ab+n))-2aH(T)W(T)-aH(T)^2}
                 {2abH(T)},\\
 S(T)&=\frac{2Z(T)W(T)+an+(W(T)^2-n^2)/a}{n}.
\end{align*}
The expansion for \(Q-P\) shows \(H(c)\ne0\) for large \(c\).
Subtracting the two squared identities now gives \(Z(c)=z\),
and then \(S(c)=c+d\). Thus \(c\) is a zero of
\[
 G(T)=T(S(T)-T)-Z(T)^2+n.
\]
This rational function is nonzero. If \(Z\) is regular at zero, then
\(G(0)=n-Z(0)^2\ne0\) since \(n\) is nonsquare. If \(Z\) has a pole
there, \(Z^2\) has strictly higher pole order than \(TS\).
After clearing denominators we obtain a nonzero integer polynomial of
bounded degree and height at most \(c^{o(1)}\) with root \(c\).
This contradicts the elementary polynomial root bound as \(c\to\infty\).
The induction follows, giving \(v\ge c^{4-o(1)}\) and
\(d=cv^2\ge c^{9-o(1)}\).
\end{proof}
\section{A polynomial bound for the third entry}

\begin{theorem}\label{thm:third}
There are positive constants \(C_n,K_n\) such that \(c\le C_n b^{K_n}\)
in every \(D(n)\)-quadruple.
\end{theorem}
\begin{proof}
If this fails, choose a sequence with \(c\to\infty\) and
\(b=c^{o(1)}\). Write \(v=\sqrt{d/c}\), so the preceding lower bound
gives \(v\ge c^{4-o(1)}\). We construct three simultaneous
approximations, with estimates uniform in their order \(k\ge1\).

Write \(u_0=0,u_1=n/a,u_2=n/b\), \(f_j=\sqrt{1+u_j/c}\).
With \(D(T)=\prod_{j=0}^2(T-u_j)\), define rational numbers \(P_{ij}\)
by
\[
 P_{ij} f_j =
 \mathop{\rm Res}_{T=u_j}
 \frac{c^k(1+T/c)^{k+1/2}}{(T-u_i)D(T)^k}\,dT,
 \qquad 0\le i,j\le2 .
\]
The root is the branch positive on the real interval containing the
three \(u_j\). Write \(e_l=k+\mathbf 1_{l=i}\). Expanding at \(u_j\)
shows that \(P_{ij}\) is the sum over \(h+\sum_{l\ne j}h_l=e_j-1\)
of the terms
\[
 \binom{k+1/2}{h}(c+u_j)^{k-h}
 \prod_{l\ne j}\frac{(-1)^{h_l}\binom{e_l+h_l-1}{h_l}}
 {(u_j-u_l)^{e_l+h_l}} .
\]
Each index is nonnegative. Put
\(B=4ab\bigl(|n|(b-a)\bigr)^6\).
The formulas show that \(B^kP_{ij}\) are integers. Indeed, the
half-integer binomial has denominator dividing \(4^h\), as follows by
expanding \((1+X)^k\sqrt{1+X}\). The reciprocal differences have
denominators dividing \(|n|(b-a)\).
Their total exponent is \(\sum_{l\ne j}(e_l+h_l)=3k-h\).
The remaining power \((c+u_j)^{k-h}\) has denominator dividing
\((ab)^k\).
Since the reciprocal differences have size at most \(b^2\), the
binomial coefficients and the number of terms are at most exponential
in \(k\), and \(|u_j|\le |n|\), we get
\[
 |B^kP_{ij}|\le c^{(1+o(1))k}.
\]
On the circle \(|T|=c/2\), each \(|T-u_j|\ge c/4\) for large \(c\).
The residue theorem consequently gives
\[
 \left| B^k\sum_{j=0}^2P_{ij} f_j\right|
 \le (C B)^k c^{-2k}=c^{(-2+o(1))k}
\]
with an absolute constant \(C\).
All the \(o(1)\) terms here are independent of \(k\).

\paragraph{Invertibility.}
A nonzero relation among the rows would give a nonzero polynomial
\(A\) of degree at most two such that the differential with numerator
\(c^k(1+T/c)^{k+1/2}A(T)\) and denominator \(D(T)^{k+1}\) has zero
residues at all three points. Indeed the three polynomials
\(D(T)/(T-u_i)\) are independent. Substitute \(T=S^2-c\).
Up to a nonzero factor the resulting differential is
\[
 \frac{S^{2k+2}A(S^2-c)}{\prod_{j=0}^2(S^2-c-u_j)^{k+1}}\,dS.
\]
At either lift of a pole its residue vanishes, since changing the
square root only reverses the sign. By partial fractions there is a
rational primitive vanishing at infinity. It is odd since its derivative
is even. Its denominator divides \(\prod_j(S^2-c-u_j)^k\).
The derivative is \(O(S^{-4k})\) at infinity, so the numerator of the primitive has
degree at most \(2k+1\). Yet the primitive vanishes to order at least
\(2k+3\) at zero, a contradiction. Thus the matrix is invertible.

\paragraph{The contradiction.}
Use the integer vector
\[
 Q=ab\sqrt{cd+n},\qquad
 P_1=b\sqrt{ac+n}\sqrt{ad+n},\qquad
 P_2=a\sqrt{bc+n}\sqrt{bd+n},\qquad P_0=Q.
\]
Then \(Q\ll abcv\) and \(|Qf_j-P_j|\ll_n b^2/v\).
For example \(P_1=ab\sqrt{cd}\,f_1\sqrt{1+n/(ad)}\), giving the bound
by rationalization. At least one integer \(B^k\sum_j P_{ij}P_j\)
is nonzero, whence
\[
 1\le c^{1+o(1)}v\,c^{(-2+o(1))k}
      +c^{(1+o(1))k}/v .
\]
Write \(\lambda=\log v/\log c\ge4-o(1)\).
Choose \(k=\lfloor 4\lambda/5+3/10\rfloor\). Then
\(k\le 0.8\lambda+0.3\) and \(k>0.8\lambda-0.7\).
For \(3.9\le\lambda\le4.5\) we have \(k=3\).
For \(\lambda\ge4.5\) we have
\(2k-1-\lambda>0.6\lambda-2.4\).
Thus both \(2k-1-\lambda\) and \(\lambda-k\) are at least
\(0.05\lambda\) for \(\lambda\ge3.9\).
The right side tends to zero, which is impossible.
\end{proof}

\begin{corollary}
Every fixed pair of positive integers belongs to only finitely many
\(D(n)\)-quadruples.
\end{corollary}
\begin{proof}
The second smallest entry is bounded by the larger member of that pair.
Theorem~\ref{thm:third} therefore bounds \(c\). For any fixed \(a,b,c\),
the point
\[
 (X,Y)=\left(d,\sqrt{ad+n}\sqrt{bd+n}\sqrt{cd+n}\right)
\]
is integral on \(Y^2=(aX+n)(bX+n)(cX+n)\). The cubic has distinct
roots since \(n\ne0\) and \(a,b,c\) are distinct. Its smooth projective
model has genus one, so Siegel's theorem on integral points~\cite{Siegel} gives only
finitely many such \(d\). This last step is qualitative.
\end{proof}
\section{A regular triple forces superpolynomial growth}

\begin{theorem}
Fix a nonsquare integer $n$ and a real number $M>0$.
There are only finitely many $D(n)$-quadruples $a<b<c<d$ with
\[
 c=a+b+2\sqrt{ab+n},\qquad d\le c^M.
\]
\end{theorem}

\begin{proof}
Suppose there is a sequence of such quadruples with $b\to\infty$.
Write
\[
 u=\sqrt a,\quad v=\sqrt b,\quad w=\sqrt c,\quad r=\sqrt{ab+n},
 \qquad (x,y,z)=(\sqrt{ad+n},\sqrt{bd+n},\sqrt{cd+n}).
\]
We use the preceding bound $d\gg_n a^2c^3$.
Since $c\asymp b$, the quantity $R=\sqrt{d/a}$ satisfies
$R/b\to\infty$ and is bounded above by a fixed power of $b$.
Passing to a subsequence, choose a fixed integer $m\ge2$ with
\begin{equation}\label{eq:reg-window}
 b^{m-1}=o(R),\qquad R=O(b^m).
\end{equation}
Indeed, take the least integer $m$ for which $R/b^m$ has a bounded
subsequence, then restrict to that subsequence.
All estimates below allow dependence on $m$ and $n$.

\paragraph{Two forms with bounded denominators.}
Set
\[
 t=w-v,\quad q=w+v,\quad H=b+r,\quad E=H-vw,\quad J=H+vw.
\]
Then $EJ=n$, $t^2=a+2E$ and $tq=c-b$.
In particular $E\sim n/(2vw)$, $t\sim u$ and $w\sim u+v$.
For $j\ge0$ write
\[
 C_j=\binom{2j}{j},\qquad e_j=(-1)^j C_j/2^j,
 \qquad L_j=-a^j u+t\sum_{i=0}^j e_i a^{j-i} E^i.
\]
Define also
\[
 G_m=(c-b)L_{m-1}+e_m q E^m.
\]
Each expression is a linear form $F=\alpha u+\beta v+\gamma w$
with coefficients in $2^{-m}\mathbb Z$ for $j\le m$.
We always use the coefficients obtained by expanding and reducing
$u^2=a$, $v^2=b$ and $w^2=c$.
This convention can be implemented in the free rank-eight quotient
by those three monic equations over \(\mathbb Q\). In particular all
coefficient identities hold even if the numerical radicals are
dependent. The terms involving \(E\) use only \(v,w\) and have odd
total parity when multiplied by \(t\) or \(q\).
Denote by $F^*$ the evaluation
$\alpha x+\beta y+\gamma z$, so $2^m F^*\in\mathbb Z$.
The identity
\begin{equation}\label{eq:reg-combination}
 aG_m-(c-b)L_m=-2e_m qE^{m+1}
\end{equation}
holds coefficient by coefficient since $t^2=a+2E$ and $tq=c-b$.

For any such form we have the exact error formula
\begin{equation}\label{eq:reg-error}
 \Delta(F):=F^*-\frac zw F
 =n\left(\frac{\alpha(c-a)}{cx+uwz}
         +\frac{\beta(c-b)}{cy+vwz}\right).
\end{equation}
The two fractions, with the coefficients omitted, are
asymptotic to $(1/u-u/c)/(2\sqrt d)$ and
$(1/v-v/c)/(2\sqrt d)$, respectively.
The latter is $O(u/(b\sqrt d))$.
The coefficient of $v$ in $tE^j$ is
$(tE^j-qJ^j)/(2v)$ and in $qE^j$ it is
$(qE^j-tJ^j)/(2v)$, by substituting $-v$ for $v$.
Thus for $L_m$ the two coefficients are $-a^m$ and $O(b^m)$.
For $G_m$ they are $-(c-b)a^{m-1}$ and $O(kb^m)$,
where $k=u/v\le1$.
Since $c-b=tq=O(uv)$ and $m\ge2$, we have
$(c-b)a^{m-2}\ll b^{m-1}$, and equation~\eqref{eq:reg-error} gives
\[
 |\Delta(L_m)|+|\Delta(G_m)|\ll b^{m-1}/R.
\]

The expansion of $u=t(1+2E/a)^{-1/2}$ gives, for fixed $j$,
\begin{equation}\label{eq:reg-leading}
 L_j\sim -e_{j+1}\frac{t E^{j+1}}a
 \sim\frac{(-1)^j B_j n^{j+1}}{2\cdot4^j u(vw)^{j+1}},
 \qquad B_j=\binom{2j+1}{j}.
\end{equation}
By \eqref{eq:reg-combination},
$G_m=O(v/(a b^{m+1}))$.
Consequently
\[
 |L_m^*|+|G_m^*|\ll
 \frac{R}{k b^{m+1}}+\frac{b^{m-1}}{R}=o(1),
\]
because $k\ge b^{-1/2}$ and \eqref{eq:reg-window} holds.
The bounded denominators now imply
\begin{equation}\label{eq:reg-both}
 L_m^*=G_m^*=(qE^{m+1})^*=0
\end{equation}
eventually, using \eqref{eq:reg-combination} for the last equality.

\paragraph{Incompatible leading terms.}
For $Q=qE^{m+1}$ we have $\alpha=0$ and
$\beta\sim-t(2vw)^{m+1}/(2v)$.
Substitute these and $Q\sim q(n/(2vw))^{m+1}$ into
$0=(z/w)Q+\Delta(Q)$.
Since $c-b=tq$, $t\sim u$ and $z/w\sim\sqrt d$, we obtain
\begin{equation}\label{eq:reg-size}
 \frac{n^m d}{4^m a(vw)^{2m}}=1+o(1).
\end{equation}

Here the two signed terms being compared are
\[
  \sqrt d\,q\left(\frac{n}{2vw}\right)^{m+1}(1+o(1)),
  \qquad
  -\frac{n\,t^2q(2vw)^{m+1}}{4v^2 c\sqrt d}(1+o(1)).
\]
Their sum vanishes. The comparison already contradicts \(n^m<0\).

For $L_j$ we claim that for $1\le j\le m$,
\begin{equation}\label{eq:reg-delta}
 \Delta(L_j)=\frac{(-1)^{j+1} n u(vw)^{j-1}}{2\sqrt d}
 (T_j+o(1)),
 \quad T_1=3,\quad
 T_j=-K T_{j-1}+(2+K/2) C_j\quad(j\ge2),
\end{equation}
where $K=k^2/(1+k)\in[0,1/2]$.
Indeed $L_1=-au+(2b+3r)v+(a-2b-r)w$.
In \eqref{eq:reg-error} its normalized leading term is
\[
 -\frac{c-a}{c}+\frac{(2b+3r)(c-b)}{cuv}
 =\frac{-(1+2k)+(2+3k)(2+k)}{(1+k)^2}+o(1)=3+o(1).
\]
For the induction use $L_j=aL_{j-1}+e_j tE^j$.
The first term contributes $-K T_{j-1}+o(1)$ after normalization,
since $a/(vw)=K+o(1)$.
For the second, the coefficient of $v$ in $tE^j$ is asymptotic to
$-q(2vw)^j/(2v)$.
Its normalized contribution, including $e_j$, is therefore
\[
 C_j\frac{q^2}{2vw}+o(1)=(2+K/2)C_j+o(1),
\]
as $c-b=tq$ and $t/u\to1$. This proves \eqref{eq:reg-delta}.

Finally let $D_j=2C_j-T_j$. Then $D_1=1$, $D_2=0$ and
\[
 D_j=K\left(\frac{C_{j-1}}{j}-D_{j-1}\right)\quad(j\ge2).
\]
Induction gives $0\le D_j\le C_{j-1}/(2j)$ for $j\ge2$,
using $C_{j-2}/(2(j-1))\le C_{j-1}/j$ for $j\ge3$.
Hence
\[
 T_m-B_m=\frac{C_m}{m+1}-D_m
 \ge\frac{C_m}{m+1}-\frac{C_{m-1}}{2m}>0
\]
uniformly in $k$.
But $L_m^*=0$, \eqref{eq:reg-leading} and \eqref{eq:reg-delta} give
\[
 \frac{n^m d}{4^m a(vw)^{2m}}=\frac{T_m}{B_m}+o(1),
\]
contradicting \eqref{eq:reg-size}. This proves the theorem.
\end{proof}
\section{Descent when the smallest entry grows}

\begin{theorem}
Fix a nonsquare integer \(n\) and a real number \(M>0\).
The smallest entry \(a\) is bounded in terms of \(n,M\) among
\(D(n)\)-quadruples \(a<b<c<d\) with \(d\le c^M\).
\end{theorem}

\begin{proof}
Suppose instead that \(a\to\infty\) along a sequence of such quadruples.
We pass to subsequences as necessary.
By the result on regular triples we may assume
\(c\ne a+b+2\sqrt{ab+n}\).
Put
\[
 r=\sqrt{ab+n},\qquad s_p=\sqrt{pc+n},\qquad
 x_p=\sqrt{pd+n}\quad(p=a,b),\qquad z=\sqrt{cd+n}.
\]
Define
\[
 E=a+b+c+\frac2n(abc-rs_a s_b),\qquad
 E_+=a+b+c+\frac2n(abc+rs_a s_b).
\]
Since \(EE_+=(c-a-b)^2-4(ab+n)\) and
\(|E_+|\asymp abc\), we have \(E=O(c/(ab))\).
The smaller root \(a+b-2r\) is below \(b\) for large \(a\).
Thus \(E\ne0\), and \(nE\in\mathbb Z\) implies \(c\gg ab\).
Consequently \(b=o(c)\) and
\begin{equation}\label{eq:seq-defect}
 |E|\asymp c/(ab).
\end{equation}
All implicit constants may depend on \(n,M\).

All rational sequences here with a common denominator bound \(B\)
take values in \((1/B!)\mathbb Z\). By discreteness, any such sequence tending
to zero vanishes eventually.
In this proof \(U\equiv V\pmod{c^j}\) means that
\((U-V)/c^j\) has bounded denominator, and likewise for other moduli.
This convention allows multiplication by any rational sequence of
bounded denominators. All congruences below can equivalently be read
after clearing a fixed common denominator.
In particular if \(|E|\to\infty\), \(Y\) is bounded and
\(Y/E\) has bounded denominator, then \(Y=0\) eventually.

\paragraph{Reducing an extension of a pair.}
For either \(p=a\) or \(p=b\), put \(s=s_p\) and
\[
 T=\frac1{\sqrt n}\begin{pmatrix}s&p\\ c&s\end{pmatrix},\qquad
 \rho=\frac{s+\sqrt{pc}}{\sqrt{|n|}}.
\]
We may use a complex square root if \(n<0\).
Write \((U_j,W_j)^{\mathsf T}=T^{-j}(x_p,z)^{\mathsf T}\).
The matrix preserves \(cU^2-pW^2=n(c-p)\).
For bounded \(j\ge0\), the quantities
\[
 e_j=\frac{W_j^2-n}{c}=\frac{U_j^2-n}{p}
\]
are rational with bounded denominators. Indeed \(e_0=d\) and
\[
 e_{j+1}=p+c+e_j+\frac2n(pc e_j-s U_jW_j).
\]
The product \(U_jW_j\) has bounded denominators by the matrix formula.

We claim that one of two alternatives holds along a subsequence.
Either there is a bounded positive even index \(j\) with \(W_j=o(c)\),
or there is a bounded positive odd index \(j\) with \(e_j=0\).
To see this, write
\[
 A=\frac{z+\sqrt{c/p}\,x_p}{2},\qquad
 B=\frac{z-\sqrt{c/p}\,x_p}{2}.
\]
Then \(A\asymp\sqrt{cd}\), \(AB=n(1-c/p)/4\), and diagonalization gives
\[
 |W_j|\le A\rho^{-j}+|B|\rho^j.
\]
Choose the smallest nonnegative even \(j\) with \(A\rho^{-j}\le c\).
It is positive since \(d\gg_n a^2c^3\), and it is bounded in
terms of \(M,n\), since \(d\le c^M\) and \(\rho\asymp\sqrt{pc}\).
By minimality \(A\rho^{-j}>c/\rho^2\).
Thus \(X=A\rho^{-j}\gg1/p\), \(Y=|B|\rho^j\ll c\), and
\(XY\asymp c/p\). If \(X,Y=o(c)\), the first alternative holds.
If \(X\asymp c\), then \(|W_{j+1}|\ll\sqrt{c/p}\).
If \(Y\asymp c\), the same estimate holds for \(|W_{j-1}|\).
In each case the corresponding odd \(e_{j\pm1}\) is \(O(1/p)\),
so it vanishes. This proves the claim.

We refer to the entry at the chosen index as the reduced entry or seed.
In the even alternative this entry \(e=e_j\) is \(o(c)\).
It is eventually positive and bounded away from zero, since
\(W_j\) is rational and \(n\) is a nonsquare, so \(e\ne0\).
A negative \(e\) of bounded denominator would give \(ce+n<0\)
for large \(c\).
Writing \(w=\sqrt{ce+n}\), \(u=\sqrt{pe+n}\), the matrix formula gives
\begin{equation}\label{eq:seq-even}
 \pm z\equiv w+\frac{2c}{n}(k^2p w+k s u)\pmod{c^2},
\end{equation}
where \(k\) is a fixed nonzero signed integer with \(2|k|=j\).
Indeed the sign of \(U_j\) relative to \(W_j\) determines the sign of \(k\).
If \(U_j=0\) either sign works, a convention also used in Section 6.
The diagonal term of \(T^{2|k|}\) is \(1+2k^2pc/n\) modulo \(c^2\)
and its lower left term is \(2|k|cs/n\) modulo \(c^2\).

In the odd alternative \(j=2k+1\), both reduced coordinates are
\(\pm\sqrt n\). Expanding \(T^{2k+1}\) gives
\begin{equation}\label{eq:seq-odd}
 \pm z\equiv s+\frac{2c}{n}k(k+1)p s+\sigma(2k+1)c
 \pmod{c^2},\qquad \sigma\in\{1,-1\}.
\end{equation}
Here \(k\ge0\) is fixed. These expansions follow directly from the
binomial theorem using \(s^2=pc+n\).
More explicitly put
\(L=\left(\begin{smallmatrix}0&p\\ c&0\end{smallmatrix}\right)\).
Then \(L^2=pcI\). Modulo \(c^2\) only the zeroth and second
powers contribute on the diagonal, and only the first power
contributes below it. The respective first-order diagonal
coefficients in \(pc/n\) are
\(|k|+\binom{2|k|}{2}=2k^2\) and
\(k+\binom{2k+1}{2}=2k(k+1)\), after including the odd seed.

\paragraph{Two even indices.}
For \(p=a,b\), the two positive reduced square roots \(w\) are
\(o(c)\) and are congruent up to sign modulo \(c\).
They must coincide, with matching signs in \eqref{eq:seq-even}.
Thus the reduced entry \(e\) is common to the two pairs.
It differs from \(a,b\), because \(v^2+n\) cannot be a rational square
for an integer \(v\to\infty\) and fixed nonzero \(n\).
The four numbers \(a,b,e,c\) and all their pairwise square roots
of products plus \(n\) have bounded denominators.
Clearing them by a fixed positive integer \(D\) gives a
\(D\bigl(D^2 n\bigr)\)-quadruple of integers.
The cubic gap applied to it yields
\[
 c\gg\max(b,e)^3.
\]
Let \(k,l\) denote the two signed indices and put
\[
 F(v)=\sqrt{\frac{(vc+n)(ve+n)}{ce+n}}.
\]
Subtracting \eqref{eq:seq-even} for the two pairs gives
\begin{equation}\label{eq:seq-common}
 (k^2a-l^2b)+k F(a)-l F(b)=Jc/w,
\end{equation}
where \(J\) has bounded denominators. Indeed before division by \(w\)
the left side multiplied by \(w\) belongs to \(c\) times a fixed
rational lattice. Also
\(J=O(b\sqrt{e/c})=O(1)\), so we can take \(J\) fixed.

If \(e\to\infty\), expansion for \(v=a,b\) gives
\[
 F(v)=v+\frac{n}{2e}+o(1/e).
\]
Indeed, expand the square root of
\((1+n/(vc))(1+n/(ve))/(1+n/(ce))\) and use \(v,e=o(c)\).
The errors after the displayed \(n/(2e)\) are
\(O_n(1/c+v/(ce)+1/(ve^2))\), also for a fixed positive \(v\).
Multiplying \eqref{eq:seq-common} by \(e\), using \(ce=w^2-n\),
and using discreteness to remove an error tending to zero gives the exact equality
\[
 Jw=k(k+1)ae-l(l+1)be+(k-l)n/2.
\]
Squaring modulo \(e\) yields \(J^2n=(k-l)^2n^2/4\)
because \(e\to\infty\). Nonsquareness gives \(J=0\) and \(k=l\).

If \(e\) is bounded, take it fixed. Now \(J=0\) since
\(b\sqrt{e/c}\to0\). For \(v=a,b\) the expansion is
\[
 F(v)=v+\frac{n}{2e}-\frac{n^2}{8ve^2}
          +O(1/v^2+v/c).
\]
By discreteness, \eqref{eq:seq-common} gives
\[
 k(k+1)a-l(l+1)b=(l-k)n/(2e).
\]
Subtracting these leading terms in \eqref{eq:seq-common} yields
\(k/a-l/b=o(1/a)\), whence \(b/a\to l/k\).
Combining the two relations gives
\(k^2(k+1)=l^2(l+1)\), so \(k=l\) by strict increase of
\(j^2(j+1)\) on the nonzero integers.

In both cases \(k=l=-1\) since \(a\ne b\).
Hence \(F(a)-a=F(b)-b=L\in\mathbb Q\).
The quadratic in \(v\)
\[
 (ce+n)(v+L)^2-(vc+n)(ve+n)
\]
has leading coefficient \(n\) and roots \(a,b\).
Its constant term gives \(L^2(ce+n)=n(ab+n)\), forcing
\(n=(Lw/r)^2\), a contradiction.

\paragraph{An odd index.}
Since \(s_a,s_b=o(c)\) and \(s_a\ne s_b\),
\eqref{eq:seq-odd} cannot hold for both pairs.
Let \(p\) denote the entry with odd index and \(q\) the other entry.
Write \(s=s_p\), \(t=s_q\), \(P=k(k+1)\) for the odd index \(2k+1\),
and \(l\ne0\) for the signed even index in \eqref{eq:seq-even}.
Reduction modulo \(c\) forces the even square root \(w\) to be \(s\)
and hence the even entry to be \(p\). Subtracting the congruences gives
\begin{equation}\label{eq:seq-mix}
 (Pp-l^2 q)s-ltr+\frac{n\sigma(2k+1)}2=Jc
\end{equation}
with \(J\) of bounded denominators, possibly unbounded in magnitude.
Multiplying by \(s\) and using
\(str=pqc+n(p+q+c-E)/2\) gives
\begin{equation}\label{eq:seq-linear}
 lE=(l-2P)p+l(2l+1)q-\sigma(2k+1)s .
\end{equation}
Indeed this holds first modulo \(c\), and all terms are \(o(c)\).

We also have
\[
 \frac{tr}{s}=q\sqrt{\frac{(1+n/(qc))(1+n/(pq))}{1+n/(pc)}}
 =q+\frac{n}{2p}+o(1/p).
\]
The discarded terms here are \(O_n(1/c+q/(pc)+1/(p^2q))\),
which are \(o(1/p)\). Since \(J/s=O((p+q)/c)=o(1)\) and \(p/s=o(1)\),
multiplying \eqref{eq:seq-mix} by \(p/s\) yields by discreteness
\begin{equation}\label{eq:seq-J}
 Js=Pp^2-l(l+1)pq-ln/2 .
\end{equation}
Here \(Jpc/s=Js-nJ/s\), so the difference of the two sides of
the displayed equality has bounded denominator and tends to zero.
If \(J=0\), dividing the equality by \(p\) would make
\(ln/(2p)\) a nonzero sequence of bounded denominator tending
to zero. Hence \(J\ne0\) eventually.

As \(p=o(s)\), there are three possibilities after passing to a subsequence.
If \(q=o(s)\), then \eqref{eq:seq-linear} gives \(|E|\asymp s\).
By \eqref{eq:seq-defect} and \(s^2=pc+n\), this means
\(c\asymp p^3q^2\). But \eqref{eq:seq-mix} now gives
\(J=O((p+q)\sqrt{p/c})=o(1)\), a contradiction.
If \(s=o(q)\), then \(|E|\asymp q\) since \(l(2l+1)\ne0\).
It follows that \(c\asymp pq^2\) and \(s\asymp pq\), again impossible.

Finally let \(s\asymp q\). Then \(q\asymp p^2|E|\) by
\eqref{eq:seq-defect}. Write \eqref{eq:seq-linear} as
\(s=Aq+Bp+CE\), with \(A,B,C\) fixed rationals and \(A\ne0\).
Substitution in \eqref{eq:seq-J} gives
\[
 \left(J+\frac{l(l+1)p}{A}\right)s
  =C_1p^2+C_2pE-ln/2
\]
for fixed rational \(C_1,C_2\).
The parenthesis is \(O(1/|E|+1/p)\) and has bounded denominators.
It cannot vanish by reduction modulo \(p\).
Thus \(E\) is bounded, and both \(E\) and the parenthesis may be
taken constant. It follows that \(s\) is a fixed polynomial in \(p\)
over \(\mathbb Q\). Its constant term \(s_0\) satisfies \(s_0^2=n\)
by reducing \(s^2=pc+n\) modulo \(p\) and letting \(p\to\infty\).
This final contradiction proves the theorem.
\end{proof}
\section{Descent when the smallest entry stays fixed}

\begin{theorem}\label{thm:super}
Fix a nonsquare integer \(n\). For every real \(M>0\), there are
only finitely many \(D(n)\)-quadruples with \(d\le c^M\).
\end{theorem}
\begin{proof}
Suppose infinitely many exist. By the preceding theorem we may fix \(a\).
We have \(c\to\infty\) after passage to a subsequence since
\(d\le c^M\), and then \(b\to\infty\) by Theorem~\ref{thm:third}.
Again we exclude the regular case by the theorem on regular triples.
Use the notation of the preceding descent, now writing
\[
 s=\sqrt{ac+n},\qquad t=\sqrt{bc+n},\qquad r=\sqrt{ab+n}.
\]
All congruences use the same bounded-denominator convention.
Passing to a subsequence we may suppose \(\sqrt{b/c}\to K\in[0,1]\).

\paragraph{The ratio of the two middle entries.}
Put \(h=rs-at\). Two exact identities are
\[
 h=\frac{n(a(b+c-a)+n)}{rs+at},\qquad
 n(r^2+s^2)-2hrs+h^2-n^2-a^2 n=0.
\]
If \(K>0\), then the integer \(h\) tends to \(n(K+1/K)/2\)
and is eventually equal to that value.
If \(K=1\), this gives \(s-r=a\), the excluded regular case.
Thus \(K<1\). If \(K>0\) is rational, the identity
\[
 n(r-Ks)(r-s/K)=n^2+a^2 n-h^2
\]
forces \(r=Ks\) eventually by discreteness. Substitution yields
\[
 n=\left(\frac{2aK}{1-K^2}\right)^2,
\]
contrary to nonsquareness. Thus a positive \(K\) must be irrational,
quadratic over \(\mathbb Q\) with conjugate \(1/K\).

\paragraph{The reduced coordinates.}
For \((b,c)\) the preceding reduction applies without change, since
\(b\to\infty\) and \(c-b\asymp c\). In the even case write
\(w=\sqrt{ce+n}=o(c)\) for its positive reduced coordinate.
In the odd case put \(w=t\). Both give \(\pm z\equiv w\bmod c\).

For \((a,c)\) choose the same smallest even index as in the
reduction, giving \(W=O(c)\) and \(U^2=af+n,\ W^2=cf+n\)
with bounded denominators. Here we retain the even index even when
\(W\) is of order \(c\). Up to simultaneously changing signs,
\[
 W=w+J_0 c
\]
for a fixed rational \(J_0\), since \(W\equiv\pm z\bmod c\)
and \(w=O(c)\). The quotient \((W-w)/c\) is bounded with bounded
denominator even when \(w\asymp c\). All indices and choices
of signs can be fixed on a subsequence.

We record the exact size formula behind the comparisons below.
If an even reduction for \((p,c)\) has signed coordinates \(U,W\)
and index \(2j>0\), then, up to sign,
\[
 z=\frac{W+\sqrt{c/p}\,U}{2}
          \left(\frac{s_p+\sqrt{pc}}{\sqrt n}\right)^{2j}
   +\frac{W-\sqrt{c/p}\,U}{2}
          \left(\frac{s_p-\sqrt{pc}}{\sqrt n}\right)^{2j}.
\]
Here \(s_p=\sqrt{pc+n}\). This follows by diagonalizing the matrix
in the preceding section. The two coefficients have product
\(n(1-c/p)/4\). For an odd index \(2j+1\) the same formula uses
that exponent and \(U=\pm\sqrt n,\ W=\sqrt n\).
In taking absolute values, the two bases have magnitudes
\(\rho\sim2\sqrt{pc/|n|}\) and \(\rho^{-1}\), respectively.
We also use \(z/\sqrt c\sim\sqrt d\).

\paragraph{A useful consequence when \(w=o(c)\).}
If \(J_0\ne0\), choose the sign of \(U\) for this calculation so that
\(U\) has the sign of \(W\). From \(U^2-aW^2/c=n(1-a/c)\),
\[
 V=U-J_0s=\sqrt{a/c}\,w+O(c^{-1/2}).
\]
Writing \(w^2=ce+n\) (with \(e=b\) if \(w=t\)), we have
\(V^2-ae=o(1)\), so \(V^2=ae\) exactly by discreteness.
Also
\[
 (sV-aw)(sV+aw)=an(e-a).
\]
As \(e=o(c)\) is positive and bounded below, the difference
\(sV-aw=O(\sqrt{e/c}+1/\sqrt{ce})\) vanishes by discreteness.
Consequently \(e=a\), \(w=s\) and \(V=a\).
Now \(U=a+J_0s\) for the temporary sign choice,
\(W=s+J_0c\), and \(f=a+2J_0s+J_0^2 c\).
Thus \(U^2-af=J_0^2n=n\), giving \(J_0^2=1\).
Thus the reduced coordinates, up to signs, are \(s\pm c\) and
\(a\pm s\). They come from an odd reduction to zero, possibly after
changing the index by one. Indeed
\(T(\sigma\sqrt n,\sqrt n)^{\mathsf T}=(a+\sigma s,s+\sigma c)^{\mathsf T}\)
and \(T^{-1}(-\sigma\sqrt n,\sqrt n)^{\mathsf T}
=(-a-\sigma s,s+\sigma c)^{\mathsf T}\), for \(\sigma=\pm1\).
The orientation of \(U\) before the sign choice just interchanges
these two possibilities.

\paragraph{When the reduction for \((b,c)\) is odd.}
First let \(K=0\). Then \(w=t=o(c)\) and \(e=b\ne a\), so
\(J_0=0\). The odd and even indices are mixed with \(p=b,q=a\)
in the notation of \eqref{eq:seq-mix}, and the even seed is \(b\).
Here \(|E|\asymp c/b=o(c)\), by \(EE_+=(c-a-b)^2-4(ab+n)\).
In particular \eqref{eq:seq-linear} still holds because all terms
are \(o(c)\). Since \(t\gg b\) with \(t/b\to\infty\), it yields
\(|E|\asymp t\), so \(c\asymp b^3\). In \eqref{eq:seq-mix}
this gives \(J=O(1)\). Also
\[
 \frac{sr}{t}=a+\frac{n}{2b}+O(b^{-2}+c^{-1}).
\]
Multiplying \eqref{eq:seq-mix} by \(b/t\) as before yields
\(Jt=Pb^2-l(l+1)ba-ln/2\) exactly.
Thus \(J\ne0\) and can be fixed. This makes \(t\) a rational polynomial
in \(b\), impossible since \(t^2=bc+n\) would make its constant term
a rational square root of \(n\).

Now let \(0<K<1\), so \(W=t+J_0c\).
Since \(K\) is irrational, \(K+J_0\ne0\).
Taking the sign of \(U\) to match \(W\),
we have \(U-(r+J_0s)=O(c^{-1/2})\) by rationalizing each square root.
Thus \(U=r+J_0s\). Squaring gives \(J_0(2h+J_0n)=0\), so
\(|K+J_0|\) is \(K\) or \(K^{-1}\).
The temporary sign choice is now undone. In the exact size formula,
if \(C_+,C_-\) are the two coefficients for the pair \((a,c)\),
the larger in absolute value has magnitude \(\sim |K+J_0|c\).
The other has magnitude \(\sim |n|/(4a|K+J_0|)\) by their
product. Even when the latter multiplies the growing power,
the ratio of the decaying term to the growing one is
\(O(cF^{-2i})=o(1)\), with \(F,i\) as below.

Write \(2j+1\) for the odd index of \((b,c)\). Necessarily \(j\ge1\)
by the cubic gap. The size formula gives, for some \(\sigma=\pm1\),
\[
 \sqrt d\sim(1+\sigma K)\sqrt c
                   \left(\frac{4K^2c^2}{|n|}\right)^j .
\]
For \((a,c)\), let \(2i\) denote the even index and
\(F=4ac/|n|\). If the two original reduced coordinates have the
same sign, the formula gives \(\sqrt d\sim |K+J_0|\sqrt c\, F^i\).
With opposite signs, using the product of the coefficients gives
\(\sqrt d\sim |K+J_0|^{-1}\sqrt c\,F^{i-1}\).
Comparing exponents and then constants yields
\begin{equation}\label{eq:fixed-odd}
 K^\epsilon=(1+\sigma K)
                \left(\frac{K^2|n|}{4a^2}\right)^j,
 \qquad \epsilon\in\{1,-1\}.
\end{equation}
Dividing this by its conjugate gives
\(K^{2\epsilon-4j}=\sigma K\), impossible since \(0<K<1\)
and \(2\epsilon-4j\) is even.

\paragraph{When the reduction for \((b,c)\) is even.}
Now \(w=o(c)\). If \(J_0=0\) and \(e\ne a\), we have a common
seed \(e\) distinct from \(a,b\), since \(b^2+n\) cannot be a square
for large \(b\). As in the preceding section, \(c\gg\max(b,e)^3\).
For \(e\to\infty\) the proof using \eqref{eq:seq-common} works
unchanged, since \(F(a)=a+n/(2e)+o(1/e)\) also for fixed \(a\).
If \(e\) is bounded, take it fixed. Then \(J=0\) in
\eqref{eq:seq-common} and
\[
 F(a)=\sqrt{a(ae+n)/e}+O(1/c),\qquad
 F(b)=b+\frac{n}{2e}-\frac{n^2}{8be^2}+O(b^{-2}).
\]
Here \(F(v)\) denotes the function in \eqref{eq:seq-common}.
The coefficient of \(b\) forces \(l=-1\), and after the constant
terms agree the nonzero term of order \(1/b\) gives a contradiction.

We are left with \(e=a\), so \(w=s\). For the pair \((a,c)\)
there are two possibilities. The index is odd, say \(2k+1\), with
zero seed, or the index is even with seed \(a\), say signed index \(k\)
and length \(2|k|\). The latter requires \(u_0=\sqrt{a^2+n}\) rational.
Define
\[
 (A,B)=
 \begin{cases}
 (k(k+1)a,\ \sigma(2k+1)n/2) &\text{for an odd index},\\
 (k^2a+ku_0,\ 0)&\text{for an even index}.
 \end{cases}
\]
Write \(l\ne0\) for the signed even index on \((b,c)\).
The congruences \eqref{eq:seq-even} and \eqref{eq:seq-odd}, with
matching signs since \(s=o(c)\), give
\begin{equation}\label{eq:fixed-central}
 Jc=(A-l^2b)s-ltr+B
\end{equation}
for \(J\) of bounded denominator. As before, multiplication by \(s\)
gives
\begin{equation}\label{eq:fixed-secondary}
 l E\equiv la-2A+l(2l+1)b-2Bs/n\pmod c .
\end{equation}
Using \(F=4ac/|n|\) again, the size formulas for \((a,c)\) become
\begin{equation}\label{eq:fixed-asize}
 d\sim
 \begin{cases}
 c F^{2k} &\text{for an odd index},\\
 \dfrac{(a+\operatorname{sgn}(k)u_0)^2}{4a}F^{2|k|}
 &\text{for an even index}.
 \end{cases}
\end{equation}
The leading coefficients are nonzero since \(n\ne0\).
For the pair \((b,c)\) let \(L=|l|\) and \(G=4bc/|n|\).
The leading coefficient in the formula for \(z\) is
\((s+\operatorname{sgn}(l)\sqrt{c/b}\,r)/2\).
Rationalizing for \(l<0\) gives
\begin{equation}\label{eq:fixed-bsize}
 d\sim
 \begin{cases}
 a G^{2L}&l>0,\\
 \dfrac{n^2(1-b/c)^2}{16ab^2} G^{2L}&l<0.
 \end{cases}
\end{equation}
Indeed for \(l<0\) the growing coefficient before division by
\(\sqrt c\) has magnitude asymptotic to
\(|n|(c/b-1)/(4\sqrt{ac})\) by the product formula. The other
coefficient is \(O(\sqrt c)\), so the decaying term is negligible
by \(O(bG^{-2L})=o(1)\), using \(1-b/c\gg1\).
In particular \(l=-1\) gives \(d=O(c^2)\), impossible by the cubic gap.

\paragraph{Comparable middle entries.}
Suppose \(K>0\). Then \(E=O(1)\). Dividing
\eqref{eq:fixed-secondary} by \(c\) shows that \(K^2\) is rational,
since the difference after division has bounded denominator and
converges. As \(K+1/K=2h/n\), \(K\) itself is rational.
This contradicts the irrationality already proved for \(K>0\).

\paragraph{Separated middle entries.}
Finally \(K=0\), so \(|E|\asymp c/b=o(c)\).
The congruence \eqref{eq:fixed-secondary} is an equality.
It follows that \(b\asymp s\). If \(b=o(s)\), then \(|E|\asymp c/b\)
is larger in order than \(s\), whereas if \(s=o(b)\), then
\(|E|=o(b)\) contradicts the nonzero coefficient \(l(2l+1)\).
Thus \(J=O(1)\) in \eqref{eq:fixed-central}, and can be fixed.
Since \(tr/s=b+n/(2a)+o(1)\), multiplying
\eqref{eq:fixed-central} by \(a/s\) gives exactly
\begin{equation}\label{eq:fixed-affine}
 Js=Aa-l(l+1)ab-ln/2.
\end{equation}
In particular \(J\ne0\) since \(l\ne0,-1\). We obtain
\(s=\alpha r^2+\beta\) with fixed rationals \(\alpha>0,\beta\).
The relation
\[
 (at)^2=(r^2-n)(s^2-n)+a^2n
\]
gives \(at=r(s-\alpha n/2)+O(1/r)\) by expansion, hence equality
by discreteness. For clarity, subtracting
\(r^2(s-\alpha n/2)^2\) from \((at)^2\) gives
\[
 n(a^2+n-\beta^2)-\frac n4
       (4+4\alpha\beta+n\alpha^2)r^2 .
\]
This is \(O(r^2)\) while the sum of the two positive square roots
is of order \(r^3\), justifying the stated error.
Comparing coefficients after squaring, using the
infinitely many distinct \(r\), gives
\[
 \beta^2=a^2+n,\qquad n\alpha^2+4\alpha\beta+4=0,\qquad
 \frac{\beta}{\alpha}=-\frac{Aa}{l(l+1)}
                      -\frac{(2l+1)n}{2(l+1)} ,
\]
where the last equality follows from \eqref{eq:fixed-affine} by
substituting \(ab=r^2-n\).
Consequently \(\alpha=-2/(\beta+\epsilon a)\) for some
\(\epsilon=\pm1\). Put
\[
 T_0=\beta/a,\qquad
 P=|T_0+\epsilon|/2,\qquad Q=|T_0-\epsilon|/2 .
\]
These positive rationals have the same reduced denominator and
either sum to one or differ by one. Also \(b/s\to P\),
\(|n|/(4a^2)=PQ\), and \(G/F^{3/2}\to P\sqrt{PQ}\).

In units of \(a\), formula \eqref{eq:fixed-bsize} now reads
\[
 \frac da \sim P^{3L-\delta}Q^{L+\delta}F^{3L-\delta},
 \qquad \delta=\begin{cases}0&l>0,\\1&l<0.\end{cases}
\]
In the same units, \eqref{eq:fixed-asize} has coefficient \(PQ\) and
exponent \(2k+1\) in the odd case, or coefficient \(P^2\) or \(Q^2\)
and exponent \(2|k|\) in the even case.
Powers of \(F\) and leading coefficients must both agree.
In the odd case this gives \(P^{3L-\delta-1}Q^{L+\delta-1}=1\).
In the even case \(L\ge2\) by parity and the exclusion of \(l=-1\).
Dividing by \(P^2\) or \(Q^2\) again gives \(P^iQ^j=1\)
with \(i>0\), \(j\ge0\). In all cases a common reduced denominator
must be one, since it is coprime to the numerators. Now \(P=1\)
since \(i>0\). The sum or difference condition with \(Q>0\)
forces \(Q=2\), whence \(j=0\).
As \(\alpha>0\), this forces \(T_0=-3\), \(\epsilon=1\),
\(n=8a^2\), and \(\beta/\alpha=-3a^2\).

In the odd case the exponents now require \(l=1,k=1\), giving
\(A=2a\). In the even case they require \(l=2, |k|=3\) and
coefficient \(Q^2=4\), so \(k=3\) and \(A=18a\).
The displayed formula for \(\beta/\alpha\) gives respectively
\(-7a^2\) and \(-29a^2/3\), neither of which equals \(-3a^2\).
This exhausts the possibilities and proves the theorem.
\end{proof}
\section{Denominators and elementary polynomial estimates}

\paragraph{The local obstruction.}
We first quantify why reducing one pair at a time loses precision.
This calculation motivates the construction in Section 8. The proof
there works uniformly, including at the bad primes below.

Take \(p=a\) or \(b\), put \(s_p=\sqrt{pc+n}\),
\(x_p=\sqrt{pd+n}\), \(z=\sqrt{cd+n}\), and use the matrix \(T\)
of Section 5 for this pair. Let \(v_\ell\) be normalized by
\(v_\ell(\ell)=1\) at a prime \(\ell\). Suppose
\[
          h_\ell=v_\ell(n)-v_\ell(4pc)>0 .
\]
Then \(\operatorname{tr}(T^2)=2+4pc/n\) has valuation
\(-h_\ell\). For all positive integers \(i\) with
\(ih_\ell>C_n\log c\) and sufficiently large \(c\), the lower
coordinate \(W_{2i}\) of \(T^{-2i}(x_p,z)^{\mathsf T}\) has
\[
              v_\ell(W_{2i})=-ih_\ell+O_n(\log c).
\]
To see this, the roots of \(Y^2-\operatorname{tr}(T^2)Y+1\)
lie in \(\mathbb Q_\ell\) and have valuations \(\pm h_\ell\).
Indeed if \(t=\operatorname{tr}(T^2)\), the equation
\(Z^2-Z+t^{-2}=0\) has two simple roots modulo \(\ell\),
so they lift by Hensel's lemma and \(Y=tZ\). This also works for
\(\ell=2\). The roots have product one and sum \(t\), giving the
stated valuations. As the discriminant is \(16pc(pc+n)/n^2\),
for \(c>|n|\) we may choose \(\sqrt{pc}\) in this local field, since
\(\sqrt{pc+n}=s_p\) is a nonzero integer.
Diagonalization then writes \(W_{2i}\) as a sum of the two reciprocal
powers with coefficients
\[
       (z+\sqrt{pc}\,x_p/p)/2,\qquad
       (z-\sqrt{pc}\,x_p/p)/2 .
\]
Both valuations are at least \(-v_\ell(2)-v_\ell(p)\)
since \(x_p,z\) are integral and \(v_\ell(\sqrt{pc})\ge0\).
Their product is \(n(1-c/p)/4\ne0\), of valuation
\(O_n(\log c)\), giving upper bounds also. Once \(ih_\ell\)
is sufficiently large the two summands have distinct valuations,
and the smaller one is the valuation of the sum.

\paragraph{Example.}
Consider \(\{1,18,29,93\}\) with \(n=7\). The six square roots
in the order \(ab,ac,ad,bc,bd,cd\), after adding \(7\), are
\(5,6,10,23,41,52\).
Write \(w_i=W_{2i}\), so \(w_0=52\). Direct evaluation and the
characteristic polynomial of \(T^{-2}\) give
\[
\begin{array}{c|c|c}
 p & w_1 & w_{i+1}\quad(i\ge1)\\ \hline
 1  & -100/7 & (65/7)w_i-w_{i-1}\\
 18 & -6     & (1051/7)w_i-w_{i-1}
\end{array}
\]
For \(p=1\), induction gives \(v_7(w_i)=-i\). For \(p=18\),
it gives \(v_7(w_i)=1-i\) for \(i\ge1\). In each recurrence
the first term on the right has strictly smaller valuation than
the second. The denominators in lowest terms for \(i\ge1\)
are therefore exactly \(7^i\) and \(7^{i-1}\), respectively.

\paragraph{Polynomial estimates for Section 8.}
Use \(\|F\|\) for the sum of absolute coefficients of a polynomial.
For one or two variables let \(M(F)\) denote the exponential of
the mean of \(\log|F|\) on the unit circle or product of unit circles.
For \(F\ne0\) we use
\[
 M(FG)=M(F)M(G),\qquad M(F)\le\|F\|
       \le 2^{\sum_j\deg_jF}M(F).
\]
In one variable the factorization formula is
\(M(F)=|\operatorname{lc}(F)|\prod_\alpha\max(1,|\alpha|)\),
counting roots with multiplicity, by the circle mean of
\(\log|e^{it}-\alpha|\). In particular the coefficient of degree
\(i\) has size at most \(\binom{\deg F}{i}M(F)\).
Apply this coefficient inequality in the first variable, take
logarithmic means in the second, and apply the one-variable estimate
to each coefficient polynomial. Summing proves the displayed
inequality. Integer polynomials have \(M(F)\ge1\) by using their
leading coefficients one variable at a time. Thus the sum of
logarithmic norms of primitive irreducible factors, with
multiplicity, is at most \(\log\|F\|+O(\deg F)\).

For later use, a homogeneous system of \(r\) integer equations in
\(s>2r\) unknowns, with all entries bounded in absolute value by
\(B\ge1\), has a nonzero integral solution of sup norm at most
\(\lceil(4sB)^2\rceil\). Indeed, for \(L=\lceil(4sB)^2\rceil\)
the images of the box \(\{0,\ldots,L\}^s\) take at most
\((2sBL+1)^r<(L+1)^s\) possible values. Subtract two vectors
having equal images.

\paragraph{Resultant estimates.}
For polynomials \(P,Q\) with degrees \(a,b\) in the variable to
eliminate, use the coefficient norm in all variables. Then
\[
 \|\operatorname{Res}(P,Q)\|\le \|P\|^b \|Q\|^a .
\]
Indeed each Sylvester row has sum of entry norms \(\|P\|\)
or \(\|Q\|\). The product of these sums majorizes the
determinant expansion, which uses only terms with distinct
column choices. The same proof allows padding by zeros.
This avoids any loss proportional to \(a\log a+b\log b\)
from a count of all permutations.
The adjugate matrix applied to the constant target gives the
identity \(\operatorname{Res}(P,Q)=UP+VQ\) with polynomial
\(U,V\), up to a harmless overall sign. If one input has degree
zero and the other has positive degree this also follows from
the formula for a resultant with a constant polynomial.

\clearpage
\section{Simultaneous approximation in two Pell parameters}
\label{sec:pellpad}

\begin{theorem}\label{thm:pellpad}
Fix a nonzero integer \(n\). There is no sequence of positive
\(D(n)\)-quadruples \(a<b<c<d\), with \(c\to\infty\), for which
\[
 m=\frac{\log d}{\log c}\ \longrightarrow\ \infty.
\]
\end{theorem}

Equivalently, for some \(c_*(n),M(n)\), all such quadruples
with \(c\ge c_*(n)\) satisfy \(d\le c^{M(n)}\).
Indeed the negation would give \(c\ge j,\ d>c^j\) for each
integer \(j\ge1\).

\begin{proof}
Assume such a sequence exists. Restrict to \(c\) large enough for
all the radicands below to be positive. Write
\[
 \begin{gathered}
 R_0=ac,\qquad S_0=bc,\qquad s=\sqrt{ac+n},\qquad t=\sqrt{bc+n},\\
 x=\sqrt{ad+n},\qquad y=\sqrt{bd+n},\qquad z=\sqrt{cd+n}.
 \end{gathered}
\]
The argument will use these five roots and the fact that
\(ab,ac,bc\) are nonsquares for large \(c\). For \(ac,bc\) this
follows since two distinct squares at fixed distance \(|n|\)
are bounded. If \(ab\) is a square then \(ab+n\) being square
likewise bounds \(a,b\). But
\[
 (a t)^2-(\sqrt{ab}\,s)^2=an(a-b)\ne0
\]
is then a difference of two integer squares at bounded distance,
so \(c\) is bounded as well. This justifies the assertion for
either sign of \(n\), including the possibility of a zero root
for a small pair.
\paragraph{The moving parameters.}
For positive large real \(R\) put
\[
 u=u(R)=\frac{(\sqrt{R+n}+\sqrt R)^2}{n},
 \qquad R=\frac n4(u+u^{-1}-2).
\]
Use \(v=u(S)\) in a second variable and write \(u_0=u(R_0)\),
\(v_0=u(S_0)\). Choose positive integer indices \(i,j\) so that
\[
 |u_0|^i\le \sqrt d< |u_0|^{i+1},\qquad
 |v_0|^j\le \sqrt d< |v_0|^{j+1}.
\]
Thus \(i,j\asymp m\) since \(c\le R_0,S_0\le c^2\).
More precisely \(\log |u_0|=\log R_0+O_n(1)\), and likewise
for \(v_0\). The formula for \(R\) has derivative
\(n(1-u^{-2})/4\ne0\) at \(u_0\), including for negative \(n\).
Use the polynomials
\[
 C_i(R)=\frac{u^i+u^{-i}}2,\qquad
 D_i(R)=\frac{u^i-u^{-i}}{2\sqrt{R(R+n)}} .
\]
They have degrees at most \(i\), denominators dividing \(|n|^i\)
and norms at most \(\exp(O_n(i))\), by expansion using
\(nu^{\pm1}=2R+n\pm 2\sqrt{R(R+n)}\). Here and below the norm of
a polynomial is the sum of the absolute values of its coefficients.
In detail, for \(A=2R+n,\ B=R(R+n)\),
\[
 n^i C_i=\sum_{2t\le i}\binom{i}{2t}A^{i-2t}4^t B^t,\qquad
 n^i D_i=2\sum_{2t+1\le i}\binom{i}{2t+1}A^{i-2t-1}4^t B^t .
\]
This is also a direct proof of the coefficient norm bounds by
submultiplicativity.

Use formal variables \(R,S,X\), keeping the three rational numbers
\[
 \xi_a=n/a,\qquad \xi_b=n/b,\qquad \xi_c=n/c
\]
\emph{constant} throughout the construction and differentiation.
Adjoin formal square roots by the monic equations
\[
 Z^2=X+\xi_c,\qquad
 H_a^2=(X+\xi_a)R(R+n),\quad H_b^2=(X+\xi_b)S(S+n).
\]
Set
\[
 V_a=Z C_i(R)-H_a D_i(R),\qquad
 V_b=Z C_j(S)-H_b D_j(S).
\]
At \(X=d\) use the local branches at \(R_0,S_0\) with values
\[
 Z=z/\sqrt c,\qquad H_a=sx\sqrt c,\qquad H_b=ty\sqrt c .
\]
Then \(\sqrt c\, V_a,\sqrt c\,V_b\) at the point are the lower
coordinates of the Pell reductions at even indices \(2i,2j\).
For example diagonalization of \(T^{2}\) in Section 5 gives
\(W_{2i}=z C_i(R_0)-c s x D_i(R_0)\), as required.
In a neighborhood of the point we have exactly
\[
 V_a=A_+u^i+A_-u^{-i},\quad
 A_\pm=\frac{\sqrt{d+\xi_c}\mp\sqrt{d+\xi_a}}2,\qquad
 V_b=B_+v^j+B_-v^{-j},
\]
where \(B_\pm\) uses \(\xi_b\) in place of \(\xi_a\).
All four constants are nonzero since \(n\ne0\) and \(a,b,c\)
are distinct. Moreover
\[
 A_+ A_-=(\xi_c-\xi_a)/4,\qquad
 B_+ B_-=(\xi_c-\xi_b)/4.
\]
On the polydisc
\(|R-R_0|\le R_0/2,\ |S-S_0|\le S_0/2\) take the analytic
square root branches positive at the center. There
\(|u/u_0|,|v/v_0|\) and their reciprocals are bounded by absolute
constants for large \(c\), by expanding \(\sqrt{1+n/R}\) and
\(\sqrt{1+n/S}\). Since \(A_+, B_+=O_n(d^{-1/2})\) and
\(A_-,B_-=O_n(\sqrt d)\), it follows that
\begin{equation}\label{eq:pellpad-arch}
 |V_a|+|V_b|\le c^{O(1)}\exp(O_n(m)).
\end{equation}
For example, the two magnitudes for \(V_a\) are bounded by
\(O_n(1)C^i\) and \(O_n(1)|u_0|C^i\) for a fixed \(C>1\).
Here one uses \(\sqrt d/|u_0|^i<|u_0|\) for the second term.
In particular no factor \(d^{\epsilon}\) is spent in this estimate.
Freezing the three shifts is essential. The two variables can now
move independently with the eigencomponent coefficients unchanged.

\paragraph{An auxiliary polynomial with a high power of \(c\).}
Let
\[
 K=\left\lfloor\sqrt m+\frac{m}{\sqrt{\log c}}\right\rfloor,\qquad
 k=\lfloor K/100\rfloor.
\]
Then \(K\to\infty,\ K=o(m)\) and
\(m+\log c=o(K\log c)\). Indeed the ratio of
\(m+\log c\) to \(K\log c\) is
\(O(1/\sqrt{\log c}+1/\sqrt m)\). The two requirements serve
different purposes. The factor \(c^K\) will dominate all
\(\exp(O(m))\) denominators, while \(K=o(m)\) will separate
the powers of \(u\) and \(v\).
Fix a sufficiently large integer \(q\)
independent of the sequence, for example \(q=10^7\).
Use an auxiliary polynomial
\[
 P(R,S,Y_1,Y_2)=
 \sum_{\substack{p,l\ge0,\ p+l\le q\\p+l\ {\rm even}}}
 P_{pl}(R,S)Y_1^p Y_2^l,
 \qquad \deg_R P_{pl},\deg_S P_{pl}\le k .
\]
After substituting \(Y_1=V_a,Y_2=V_b\), reduce the formal squares.
The result is a sum in the basis
\[
 1,\quad ZH_a,\quad ZH_b,\quad H_aH_b
\]
over \(\mathbb Q[R,S,X]\), since all terms have even parity.
The representation follows by successive division by monic
quadratics, so one may work in the formal quotient ring regardless
of specialization. Require each of its four coefficients to belong
to \((R,S)^K\), that is, every monomial in \(R,S\) has total degree
at least \(K\), for every power of \(X\).

There are at most \(4(\lfloor q/2\rfloor+1)K(K+1)/2\) equations
because the \(X\)-degree is at most \(\lfloor q/2\rfloor\).
In fact each \(V\)-factor supplies one radical and each reduced
pair of identical radicals supplies one factor linear in \(X\).
There are \(K(K+1)/2\) monomials of total degree below \(K\)
in two variables. With \(Q=\lfloor q/2\rfloor\) we have
\(\sum_{s=0}^{Q}(2s+1)=(Q+1)^2\) admissible pairs.
The number of unknowns is
\((\lfloor q/2\rfloor+1)^2(k+1)^2\), more than twice that bound
for large \(K\) since the ratio to the bound tends to
\((Q+1)/20000>2\). The coefficients of the system have a common
denominator dividing \(|n|^{q(i+j)}(abc)^q\) and after clearing it
their absolute values are at most \(\exp(O_{n,q}(m+\log c))\).
This follows from the polynomial expansions above with at most
\(q\) factors. The integer box argument of Section 7 therefore gives a nonzero
solution in integers with
\[
 \log\|P\|=O_{n,q}(m+\log c).
\]

Remove any common polynomial factor of the nonzero \(P_{pl}\) over
\(\mathbb Q[R,S]\), taking the primitive integral greatest common
divisor and using Gauss's lemma. The resulting integer coefficients
still satisfy the same bounds, by the polynomial factor estimate
of Section 7 applied to each coefficient.
The order in the ideal \((R,S)\) of the removed factor is at most
\(2k\), and orders add under products of polynomials over
\(\mathbb Q[X]\) by multiplying lowest homogeneous parts.
Thus after removal every reduced coefficient still belongs to
\((R,S)^{K-2k}\). Continue to denote this polynomial by \(P\).
Here the four normal-form coefficients before removal are
individually the removed factor times the corresponding new
coefficients, by linearity of the monic reductions. No division at
the numerical center is involved. In particular it is harmless if
the removed factor vanishes there.

\paragraph{A zero of high order at the actual point.}
Set \(X=d\) and let
\(\mathcal F(R,S)=P(R,S,V_a,V_b)\) on the indicated polydisc.
By \eqref{eq:pellpad-arch} its absolute value is at most
\[
 c^{4k}\exp(O_{n,q}(m+\log c))=c^{4k+o(K)}.
\]
The same bound holds for every Taylor coefficient at the center
by Cauchy's inequality since both radii exceed one. For a Taylor
coefficient \(L\) of total order \(h\le K-2k\), we have
\begin{equation}\label{eq:pellpad-div}
 |n|^{q(i+j)}(abc)^q
 \left(4R_0(R_0+n)S_0(S_0+n)\right)^h L
 \ \in\ c^{K-2k-h}\mathbb Z .
\end{equation}
Indeed, after the first two factors in this multiplier the four
polynomial coefficients of the reduced expression are integral
and have no terms of total degree below \(K-2k\) in \(R,S\).
Taylor translation to \(R_0,S_0\) preserves the indicated power of
\(c\) through order \(h\), since both centers are multiples of \(c\).
The four basis functions have respective values
\(1,zsx,zty,cstxy\), all integers, at the center.
For their higher coefficients, expand
\[
 \frac{H_a(R_0+U)}{H_a(R_0)}
  =(1+U/R_0)^{1/2}(1+U/(R_0+n))^{1/2}
\]
and use the analogous expansion for \(H_b\). The denominators
of \(\binom{1/2}{r}\) divide \(4^r\). This proves
\eqref{eq:pellpad-div}, including after removal of the common
factor, since we used the reduced expansion of the new integral
polynomial \(P\).
More explicitly write
\[
 D_0=|n|^{q(i+j)}(abc)^q,\qquad D_1=4R_0(R_0+n)S_0(S_0+n).
\]
In the contribution where orders \(h_1,h_2\) fall respectively on
a reduced polynomial coefficient and a basis function,
\(h_1+h_2=h\), the first Taylor coefficient multiplied by \(D_0\)
belongs to \(c^{K-2k-h_1}\mathbb Z\). The second multiplied by
\(D_1^{h_2}\) belongs to \(\mathbb Z\), since the individual
binomial orders add. Multiplication by the remaining \(D_1^{h_1}\)
preserves divisibility. This uses no coprimality between \(c\)
and either multiplier.

Here and below the order of an analytic germ is the least total
degree of a nonzero Taylor term, and is infinite for the zero germ.
We have \(\log D_0=O_{n,q}(m+\log c)=o(K\log c)\)
and \(D_1\le16c^8\le c^9\) eventually. The multiplier
in \eqref{eq:pellpad-div} is at most
\(c^{9h+o(K)}\). For \(h\le K/100\) we have
\(4k+9h+o(K)<K-2k-h\). Consequently all these Taylor
coefficients are zero. Since \(R\) and \(S\) are locally invertible
functions of \(u\) and \(v\), this gives
\begin{equation}\label{eq:pellpad-order}
 \operatorname{ord}_{(u_0,v_0)}\mathcal F\ \ge\ K/100 .
\end{equation}

\paragraph{Separation into Laurent monomials.}
The remaining task is to exclude a high order of vanishing
even though some specialized coefficient polynomials may be zero
at the point. In particular we will not assume that a nonzero
formal polynomial remains nonzero upon numerical evaluation.
The eigencomponent formulas give an exact expansion
\begin{equation}\label{eq:pellpad-lambda}
 \mathcal F=\sum_{\ell,h} e_{\ell,h}\,
   G_{\ell,h}(R,S)u^{i\ell}v^{jh},
 \qquad
 e_{\ell,h}=A_{\operatorname{sgn}\ell}^{|\ell|}
             B_{\operatorname{sgn} h}^{|h|},
\end{equation}
where an exponent zero contributes the factor one and
\(|\ell|+|h|\le q\). For example the coefficient of \(u^{i\ell}\)
in \(V_a^p\), if \(|\ell|\le p\) and \(p-\ell\) is even, is
\[
 \binom{p}{(p+\ell)/2} A_{\operatorname{sgn}\ell}^{|\ell|}
       (A_+A_-)^{(p-|\ell|)/2}.
\]
Thus after the displayed scalar factors are extracted, the only
remaining dependence on these constants is via the rational
products \(A_+A_-\), \(B_+B_-\). In particular there is no
factor of size \(\sqrt d\) left in the coefficient polynomials.
The \(G_{\ell,h}\) have degrees in \(R,S\) at most \(k\)
in each variable, and their coefficients have a common denominator
and numerators bounded by \(\exp(O_{n,q}(m+\log c))\).
They have no common nonconstant factor and are not all zero.
In fact the subcollection with \(\ell,h\ge0\) and \(\ell+h\)
even is obtained from the \(P_{pl}\) by a triangular matrix
with diagonal one over \(\mathbb Q\), ordered by total degree.
Indeed in row \((\ell,h)\) only \(p\ge\ell,l\ge h\)
occur, and if the total degrees agree equality holds in both
indices. No scalar \(e_{\ell,h}\) is included in this matrix.

Clear a common integer denominator of these polynomials and
multiply the expansion by \(u^k v^k\). After substituting
\(R=n(u+u^{-1}-2)/4,\ S=n(v+v^{-1}-2)/4\), and multiplying
by \(4^{2k}\) if necessary, the individual functions have the form
\[
 g_{\ell,h}=L_{\ell,h}(u,v)u^{i\ell}v^{jh},
 \qquad L_{\ell,h}\in\mathbb Z[u,v],\quad
 \deg L_{\ell,h}=O(K),\quad \log\|L_{\ell,h}\|=O_{n,q}(m+\log c)
\]
for the nonzero terms. Their linear combination with the same
nonzero constants \(e_{\ell,h}\) still satisfies
\eqref{eq:pellpad-order}. The functions are independent over
\(\mathbb C\), since the Laurent supports lie in disjoint translates
of \([0,2k]^2\) for \(i,j>2k\).
The substitution in \(R,S\) is injective on the polynomial ring
because they are nonconstant rational functions of two separate
indeterminates. In particular the sum is a nonzero germ even if
its value at the center is zero.

\paragraph{A small curve through the point.}
For clarity all constants in the rest of the proof may depend
on the fixed \(q,n\). We use the two logarithmic derivatives
\(u\partial_u,v\partial_v\). Among the rows obtained by applying
mixed derivatives of total order at most \(N-1\) to the \(N\)
nonzero functions \(g_{\ell,h}\), there are \(N\) independent rows
over the meromorphic function field. Indeed, if the row span stops growing before
full rank, it is stable under both derivations. Choose a basis matrix for the span with an identity block
in the pivot columns. Each derivative of a basis row belongs to
the span and is zero in those columns, hence is the zero row.
All basis rows are therefore constant and a deficient span would
give a nonzero constant relation among the functions. Here \(N\) is bounded
independently of the sequence.
In detail the row space begins in dimension one and strictly
increases until it has dimension \(N\). The pivot argument
uses that both derivations annihilating a germ of a meromorphic
function on a connected polydisc in \(uv\ne0\) force it to be
constant. Although the bound on \(N\) may be very large, it
depends only on \(q\), fixed before taking any limits.

Divide the resulting determinant columnwise by the monomials
\(u^{i\ell}v^{jh}\). The quotient \(W\) is a nonzero integer
polynomial of degree \(O(K)\) and logarithmic norm
\(O(m+\log c)=o(K\log c)\). In fact each logarithmic derivative
on a column acts on its polynomial factor by adding the constant
\(i\ell\) or \(jh\) to the corresponding derivation, and only
boundedly many derivatives are used. Replacing a column in the
original determinant by the combination with coefficients
\(e_{\ell,h}\) multiplies the determinant by a nonzero constant.
Equation~\eqref{eq:pellpad-order} therefore implies
\[
 \operatorname{ord}_{(u_0,v_0)}W\ge K/100-(N-1).
\]
All monomials are units at the center. Only the order is read
from the replaced determinant. The integer polynomial \(W\)
is always formed from the original columns. For example, on
polynomial factors supported in \([0,2k]^2\) one differentiation
in the first variable increases the coefficient norm by at most
a factor \(1+2k+q i\), and similarly in the other variable.

Here is the multiplicity argument for these algebraic centers.
The sum of degrees of the primitive irreducible factors of \(W\)
over \(\mathbb Q\), counted with multiplicity, is \(O(K)\).
The sum of their logarithmic norms is \(o(K\log c)\), by the
circle measure argument of Section 7.
Choose \(\tau\to0\) with \(\tau\log c\to\infty\) such that this sum
is at most \(\tau K\log c\). By additivity of orders and comparison
with the sum of the weights
\(\deg F+\log\|F\|/(\tau\log c)\), some irreducible factor \(F\)
has positive order \(r\) at the point and satisfies
\[
 \deg F=O(r),\qquad \log\|F\|=O(\tau r\log c).
\]
For instance, take \(\tau\) to be the sum of \(1/\sqrt{\log c}\)
and the sum of the logarithmic factor norms divided by \(K\log c\).
For large \(K\) the sum of the positive orders is at least \(K/200\)
and the total weight is \(O(K)\), proving the claim by averaging.
If \(r\ge2\), the specialization \(F(u_0,v)\) is not identically
zero. Otherwise the minimal polynomial of \(u_0\) divides \(F\),
which forces \(r=1\) by separability. Thus \(\deg_v F\ge r\)
and the nonzero integer polynomial
\(\operatorname{Res}_v(F,\partial_v F)\) has order at least
\(r(r-1)\) at \(u_0\) by the following Sylvester matrix calculation.
Translate \(u=u_0+X,\ v=v_0+Y\). The resultant in \(Y\)
is the original resultant evaluated at \(u_0+X\).
Let \(d_F=\deg_v F\ge r\). In the row for \(Y^jF\) the entry
of column \(Y^l\) has \(X\)-order at least \(r+j-l\), and for
\(Y^jF_v\) at least \(r-1+j-l\). The two lists of row weights
before subtracting \(l\) are
\(r,\ldots,r+d_F-2\) and \(r-1,\ldots,r+d_F-2\).
In a determinant term the first \(2r-1\) columns use distinct
rows. The sum of the smallest \(2r-1\) row weights minus
\(0+\cdots+(2r-2)\) is \(r(r-1)\). Every other entry has
nonnegative order, proving the claim.
Indeed the smallest weights consist of \(r-1\) once and
\(r,\ldots,2r-2\) twice each. By the row estimate of Section 7,
\[
 \log\|\operatorname{Res}_v(F,F_v)\|
 \le(2d_F-1)\log\|F\|+d_F\log d_F
 =O(\tau r^2\log c).
\]
Here \(d_F=O(r)\) and \(\tau\log c\to\infty\), so this is
uniform even if \(r\) grows very fast.
On the other hand its circle measure is at least
\(|u_0|^{r(r-1)}\) by factoring in one variable and using that
its leading coefficient is a nonzero integer. Since
\(\log|u_0|\ge\log c+O_n(1)\), this is impossible for \(r\ge2\).
Consequently there is an irreducible polynomial \(F\) with
\[
 F(u_0,v_0)=0,\qquad
 \deg F=O(1),\qquad \log\|F\|=o(\log c).
\]

\paragraph{The local graph and its monomials.}
The last bounds exclude a polynomial in just one coordinate by
the ordinary root bound. The leading coefficient of \(F\) in
\(v\) and the resultant of \(F,\partial_vF\) are nonzero at \(u_0\):
these are nonzero integer polynomials in \(u\) of bounded degree
and logarithmic norm \(o(\log c)\). Thus we have a local graph
\(v=v(u)\) at the point. Let \(C\) denote the irreducible complex
curve containing this graph. Both coordinate functions on \(C\)
are nonconstant. Indeed a vertical or horizontal factor of \(F\)
over \(\mathbb C\) through this algebraic point would give the
corresponding minimal polynomial as a factor over \(\mathbb Q\).

At least one \(L_{\ell,h}\) is nonzero on \(C\).
Otherwise all \(G_{\ell,h}\) would vanish identically on the
image under \((u,v)\mapsto(R,S)\), where both coordinates are
nonconstant. This contradicts the absence of a common factor.
For example, regard the \(G_{\ell,h}\) as polynomials in \(S\)
over \(\mathbb Q(R)\). Their greatest common divisor is one
by Gauss's lemma. The Euclidean algorithm gives a polynomial
combination equal to one, with coefficients in \(\mathbb Q(R)[S]\).
It specializes in the function field of \(C\) since \(R\) is
nonconstant there. It need not specialize at every individual point.

The two functions \(u,v\) on \(C\) are multiplicatively independent
modulo constants. Suppose \(u^p v^l=\kappa\ne0\) identically
with integers \(p,l\) not both zero. We may take the pair primitive,
adjusting the constant, and both exponents must be nonzero.
The corresponding binomial is irreducible in the Laurent ring
over \(\mathbb C\), by completing \((p,l)\) to a unimodular basis
of \(\mathbb Z^2\) and changing monomial coordinates.
The irreducible curve \(C\) in the torus is contained in the
zero set of that irreducible binomial. Both have dimension one,
so they coincide there. Hence the binomial divides \(F\) in the
Laurent ring. The widths in either exponent
add under multiplication, so \(|p|,|l|\le\deg F\).
Choose an integer \(j_0\) between one and \(\deg F+1\)
with \(F(j_0,v)\) nonzero. Any solution of
\(v^l=\kappa j_0^{-p}\) is a root of this nonzero integer
polynomial. Choose one such root \(v_*\).
The root bound applied to the polynomial and its reciprocal after
removing powers of \(v\) bounds every conjugate of \(v_*\)
and of \(1/v_*\) in absolute value by \(c^{o(1)}\).
As \(\kappa=j_0^p v_*^l\) with bounded exponents, the same
bound holds for every conjugate of \(\kappa\).
But \(\kappa=u_0^p v_0^l\) and the independent quadratic fields
\(\mathbb Q(\sqrt{ac})\), \(\mathbb Q(\sqrt{bc})\) allow the two
factors to be inverted independently by conjugation. Indeed
their radicands and the product of those radicands are nonsquares,
and \(u_0\mapsto u_0^{-1}\), \(v_0\mapsto v_0^{-1}\) under the
respective conjugations. Some conjugate therefore has absolute
value \(|u_0|^{|p|}|v_0|^{|l|}\), a contradiction.
Here every embedding of the field of \(\kappa\) extends to the
field of \(v_*\), so the bound obtained from \(F(j_0,v)\)
holds for every such conjugate. The two inversions follow
directly from \(nu_0=2ac+n+2s\sqrt{ac}\) and its analogue for
\(v_0\), since \((ac)(bc)=ab c^2\) is nonsquare.

\paragraph{Independence on the curve.}
We record the degree bounds used here. On the smooth projective
model of \(C\) the orders of the zeros and poles of the two
coordinate functions are bounded in absolute value by \(\deg F\).
Indeed the degree of the map given by either coordinate is at
most \(\deg F\), by intersection with a generic coordinate line.
A nonzero restriction of a polynomial in the coordinates of degree
\(B\) has poles of total order \(O(B)\), by summing the pole
orders of the two coordinates with multiplicity \(B\).
Its zeros have the same total order, and hence a ratio of two
such nonzero restrictions has all orders \(O(B)\) as well.
By multiplicative independence there are two points of the
smooth projective model where the two rows of orders of \(u,v\)
form an invertible integer matrix. Otherwise their divisor vectors
would be rationally dependent, and a monomial without zeros
or poles would be constant. The inverse of this matrix is uniformly
bounded, since the entries are bounded integers.
All constants here are uniform in the curve. For \(D=\deg F\)
the two coordinates have pole divisors of degrees at most \(D\).
A degree \(B\) polynomial therefore has total pole order at most
\(2DB\), and the ratio of two such polynomials has every order
bounded by \(4DB\) in absolute value. The two independent
integer rows have determinant of absolute value at least one,
so all entries of the inverse matrix have magnitude at most \(D\).

Keep only the functions \(g_{\ell,h}\) with \(L_{\ell,h}\)
nonzero on the graph. These functions are linearly independent
over \(\mathbb C\) there for large \(c\). Suppose a minimal
relation among \(s_0\ge2\) functions exists. The Wronskians of
orders \(0,\ldots,s_0-2\) obtained by omitting one column are
nonzero and proportional by nonzero constants, by minimality.
Here differentiation along the graph is given by
\[
 \mathcal D=\partial_u-\frac{F_u}{F_v}\partial_v .
\]
The usual analytic Wronskian criterion applies, by reducing a
basis of independent germs to distinct orders of vanishing
and using the Vandermonde determinant of those orders.
The vector of signed maximal minors spans the right kernel of
the \((s_0-1)\)-row matrix over the meromorphic function field.
The constant coefficients in the assumed relation span that
same kernel. This proves proportionality, even if individual
minors vanish at the center.

After factoring the monomial from each column, every entry
of any such Wronskian is the restriction of a rational function
of numerator and denominator degrees \(O(K)\). In fact
\[
 (u^{i\ell}v^{jh})^{-1}\mathcal D
       (u^{i\ell}v^{jh} L)
   =\mathcal D L+
      \left(\frac{i\ell}{u}-\frac{jh F_u}{v F_v}\right)L,
\]
and the number of differentiations is bounded. An explicit
clearing formula will also give the final integer determinant.
For a column \(\nu\) write \(M_\nu=u^{\alpha}v^{\beta}\)
with \(\alpha=i\ell,\ \beta=jh\), and put
\[
 B=uvF_v,\qquad \Delta=uv(F_v\partial_u-F_u\partial_v),\qquad
 Q_\nu=\alpha vF_v-\beta uF_u .
\]
Then \(\mathcal D=\Delta/B\). Starting with
\(P_{0,\nu}=L_{\ell,h}\), the product and quotient rules give
\[
 \mathcal D^s(M_\nu L_{\ell,h})=
 \frac{M_\nu P_{s,\nu}}{B^{2s}},\qquad
 P_{s+1,\nu}=B\Delta P_{s,\nu}+(BQ_\nu-2s\Delta B)P_{s,\nu}.
\]
All \(P_{s,\nu}\) are integral polynomials. For bounded \(s\)
the degree increases by at most \(2D+1\) at each step. The norm
increases by a factor at most
\(O_{D,q}((m+K+1)\|F\|^2)\), since differentiation of a polynomial
of degree \(b\) has norm cost at most \(b\). Thus the degrees
are \(O(K)\) and the nonzero polynomials have logarithmic norms
\(O(m+\log c)\).
Taking a ratio of two omitted-column Wronskians now expresses
\(u^{i(\ell-\ell')}v^{j(h-h')}\), for distinct pairs,
as a ratio of restricted polynomials of degrees \(O(K)\),
up to a constant. The identity of germs is a rational function
identity on \(C\), since a nonzero rational function on a curve
has only finitely many zeros. Taking orders at the two points just selected
gives
\[
 |i(\ell-\ell')|+|j(h-h')|=O(K).
\]
This is impossible because \(i,j\asymp m\) and \(K=o(m)\).
It proves the claimed independence.

\paragraph{Final order estimate.}
Let \(t\ge1\) denote locally the number of surviving functions
on the graph, independently of the earlier notation for a square root.
Their original Wronskian \(\mathcal W\), with rows of orders
\(0,\ldots,t-1\), is nonzero by independence, including the case
\(t=1\). Restricting the sum from \eqref{eq:pellpad-lambda} with the
common scaling to the graph retains order at least \(K/100\),
since both coordinate increments vanish at the center. All
discarded functions vanish identically on this graph. Replacing
one column by the restricted sum therefore gives order at least
\(K/100-(t-1)\). The replaced determinant equals a nonzero
constant \(e_{\ell,h}\) times \(\mathcal W\), so this is a bound
on the order of \(\mathcal W\) itself.

Return to the \emph{original} columns and define
\[
 W_1=\det(P_{s,\nu})_{\substack{0\le s<t\\1\le\nu\le t}}
   \in\mathbb Z[u,v],\qquad
 \mathcal W=\frac{\prod_\nu M_\nu}{B^{t(t-1)}}\,W_1
 \quad\text{on the graph}.
\]
This distinction matters because a replacement coefficient may
be irrational. The displayed multiplier is a unit at the point.
Thus \(W_1\) is nonzero on the graph as a germ and has order
there at least \(K/100-O(1)\). The recurrence just proved gives
\(\deg W_1=O(K)\) and \(\log\|W_1\|=O(m+\log c)\).

The polynomial \(\operatorname{Res}_v(F,W_1)\) is nonzero, since
\(F\) is irreducible over \(\mathbb Q\) and \(W_1\) is nonzero
on the graph. Indeed \(F\) is primitive and irreducible
over \(\mathbb Q(u)\) as a polynomial of positive degree in \(v\).
A zero resultant would force \(F\mid W_1\) by Gauss's lemma,
even if \(F\) splits over \(\mathbb C\). Write \(T_1\) for the
resultant. By Section 7,
\[
 \log\|T_1\|\le(\deg_v W_1)\log\|F\|+(\deg_v F)\log\|W_1\|
    =o(K\log c).
\]
There is no assumption on \(\log K/\log c\) in this estimate.
Its order at \(u_0\) is at least \(K/100-O(1)\), by the
polynomial identity expressing the resultant in the ideal
\((F,W_1)\), evaluated on the graph. Its circle measure is
therefore at least \(|u_0|^{K/100-O(1)}\), contradicting the
norm bound. This proves the theorem.
\end{proof}

\section{Conclusion of the first proof}

\begin{proof}[Proof of the main theorem]
Fix a nonsquare \(n\), and suppose there are infinitely many
distinct quadruples. We can take a sequence with \(c\to\infty\)
by Corollary 4. In fact for a fixed \(a,b,c\) this also follows
directly from Siegel's theorem~\cite{Siegel} applied to
\[
             Y^2=(aX+n)(bX+n)(cX+n).
\]
The three roots are distinct because \(n\ne0\).

By Theorem~\ref{thm:super}, for each fixed \(M\) only finitely many
members of the sequence have \(d\le c^M\). Thus
\(\log d/\log c\to\infty\). This contradicts
Theorem~\ref{thm:pellpad}, proving finiteness.
\end{proof}

\paragraph{Connection with Section 16.}
The second proof considers limits of
\[
                     \frac{(\log a,\log b,\log c)}{\log(abc)}
\]
under the operation of subtracting the sum of the two smaller
coordinates from the largest.
In the first case, finitely many operations give a tie for the
largest coordinate. This imposes a rational linear relation on the
original limiting coordinates. In the second, the operations continue
indefinitely and the limiting coordinates are rationally independent.

Both cases have \(c\to\infty\) and \(\log d/\log c\to\infty\).
The auxiliary polynomial uses only \(ac,bc\) as its two centers,
regardless of the limiting direction. In particular, a relation
among limiting logarithms in the first case need not translate to
a relation on an algebraic curve. If an actual curve occurs in the
multiplicity argument, the two independent quadratic conjugations
exclude the only multiplicative dependence that could prevent
the final determinant estimate. In the second case the same proof
applies without any bound on the number of subtractions. This
eliminates both alternatives without requiring the classification
itself.

\paragraph{Scope.}
The assertion is for each fixed nonsquare \(n\). There is no
claimed bound uniform in \(n\), or numerical cutoff for enumeration.
The use of nonsquareness in the first six sections is essential.
The argument in Section 8, including its treatment of exponential
denominators, uses only \(n\ne0\) and the indicated square conditions.

\clearpage
\section{Second proof and preliminary estimates}

We now start again from the conclusion of Theorem~\ref{thm:super}.
The material from Section 8 is not used in what follows.
\paragraph{Setting.}
Fix a nonsquare integer \(n\). If there are infinitely many
\(D(n)\)-quadruples \(a<b<c<d\), take a sequence of distinct ones
with \(c\to\infty\) such that
\[
                        \frac{(\log a,\log b,\log c)}{\log(abc)}
\]
has a limit, by compactness, Corollary 4 and passage to a subsequence.
Theorem~\ref{thm:super} implies \(\log_c d\to\infty\).
Sections 13--16 below prove the needed classification. Once we have
excluded a zero limiting coordinate, either a tie for the maximum
occurs after finitely many subtractions (possibly zero), or the
subtractions continue indefinitely.
\paragraph{Common idea.}
Write \(G_{ij}=\sqrt{a_i a_j+n}\) and \(f_{ij}=\sqrt{a_i a_j}\)
for \(a_1=a,\ a_2=b,\ a_3=c\). The identity
\[
                      (G_{ij}-f_{ij})(G_{ij}+f_{ij})=n
\]
gives a way to make a product very small on one of the four
compatible sign choices for the \(f_{ij}\).
At the same time we require its coefficient of \(\sqrt{bc}\)
to vanish. This produces a linear form in
\(1,\sqrt{ab},\sqrt{ac}\), matched to the integer vector
\[
               \bigl(\sqrt{ad+n},a\sqrt{bd+n},a\sqrt{cd+n}\bigr).
\]
In the first case two choices of weights save enough linear
conditions. In the second, a sufficiently long fixed sequence of
reductions lets us control degrees in three Laurent variables.

\paragraph{Integer coefficients.}
The following slightly more flexible version of the box argument
is useful here. If a homogeneous system has \(r<s\) equations
and unknowns respectively, and integral entries of magnitude
at most \(M\ge1\), put \(L=\lceil(4sM)^{s/(s-r)}\rceil\).
There are at most \((2sML+1)^r<(L+1)^s\) images of
\(\{0,\ldots,L\}^s\). Subtracting two inputs gives a nonzero
integral solution of norm at most \(sL\). We always have a
fixed fractional surplus of unknowns and \(s\) polynomial
in the varying index \(m\).

\paragraph{Series conventions.}
With \(j\) denoting total order, we use the binomial series
\(\binom{1/2}{j}\) with denominators dividing \(4^j\).
Indeed for \(j\ge1\) these coefficients equal
\((-1)^{j-1}2\binom{2j-2}{j-1}/(j4^j)\) and the binomial
coefficient divided by \(j\) is a Catalan integer. When
multiplying series the orders add. In a fixed number of variables
the number of ways to distribute a multi-index of total order
\(j\) among \(l\) factors is at most \(\exp(O(j+l))\), by the
ordinary composition count in each variable. Thus if the
coefficients of order \(j\) have a common denominator dividing
\(D^{C(j+1)}\) and numerator bounds \(V^{C(j+1)}\), where
\(V\ge D\ge2\) are integers, products of \(l\) such series
have corresponding estimates with exponent \(O(j+l)\).
In a reciprocal or square-root expansion after removing a
nonzero leading term, only the first \(j\) powers of the
positive-order part are needed. This observation applies also
when \(D,V\) vary with the point.

\paragraph{Branch conventions.}
For a large parameter \(H\), an estimate with a term \(o(m)\)
in the exponent of \(H\) is always along the given sequence.
In particular \(\exp(O(m))=H^{o(m)}\) as \(H\to\infty\),
whatever the relative growth of \(m\) and \(H\).
All derivatives hold numerical coefficients fixed, even when
those coefficients vary between points.
\section{Multiplicity and linear independence at integer points}
\label{sec:rank}

For a polynomial $P$ let $\|P\|$ denote the sum of the absolute
values of its coefficients, and use total degree. The order at a
point is the least total degree of a nonzero Taylor term there.
The order of the zero function is infinite.

\begin{lemma}\label{lem:point-multiplicity}
Fix $C,\epsilon>0$. Suppose that $m\ge1$ and
$0\ne W\in\mathbb Z[T,A]$ satisfy
\[
 \deg W+\log\|W\|\le Cm,\qquad
 \operatorname{ord}_{(r,a)}W\ge\epsilon m
\]
at an integer point. If $|r|$ is sufficiently large, there is an
irreducible factor $F$ of $W$ over $\mathbb Q$ vanishing at $(r,a)$
whose primitive integral representative satisfies
$\deg F+\log\|F\|=O_{C,\epsilon}(1)$.
\end{lemma}

\begin{proof}
The sum of $\deg F+\log\|F\|$ over all primitive irreducible factors,
with multiplicities, is $O_C(m)$. To recall this estimate, let
$M(P)$ be the exponential of the mean of $\log|P|$ on the unit
two-torus. It is multiplicative and $M(P)\le\|P\|$.
For a polynomial in one variable the bound
$\|P\|\le2^{\deg P}M(P)$ follows by factoring it and using the
circle mean $\log\max(1,|z|)$ of $\log|e^{it}-z|$.
Apply the one-variable coefficient bound in $T$, take logarithmic
means in $A$, and then apply the one-variable bound to the
coefficient polynomials in $A$. Summing the resulting bounds with
their binomial factors gives
$\|P\|\le 2^{\deg_T P+\deg_A P}M(P)$.
This proves the factor estimate.

Orders add under products. Hence some factor $F$ of positive order
$h$ satisfies $\deg F+\log\|F\|\ll_{C,\epsilon}h$.
We show that $h\ge2$ would bound $|r|$.
In this case $F(r,A)$ cannot vanish identically, since otherwise
$F$ would be a multiple of $T-r$. Thus $d=\deg_A F\ge h$.
The nonzero integer polynomial
\[
 R(T)=\operatorname{Res}_A(F,\partial_A F)
\]
has $\log\|R\|=O_{C,\epsilon}(h^2)$ by expanding its Sylvester
determinant.

We verify that $(T-r)^{h(h-1)}$ divides $R$.
Translate the variables to $T=r+X$, $A=a+Y$, which gives the same
resultant $R(r+X)$ in the variable $Y$.
In the row for $Y^jF$ the entry of column $Y^i$ has $X$-order
at least $h+j-i$. In the row for $Y^j\partial_A F$ it has order
at least $h-1+j-i$. The row weights before subtracting $i$ are
$h,\ldots,h+d-2$ and $h-1,\ldots,h+d-2$.
In any determinant term the first $2h-1$ columns use distinct
rows. The sum of the smallest $2h-1$ weights, minus
$0+\cdots+(2h-2)$, is $h(h-1)$. The other columns have nonnegative
order. This proves divisibility. For $r\ne0$ the lowest nonzero
coefficient of $R$ has absolute value at least $|r|^{h(h-1)}$,
which bounds $|r|$ if $h\ge2$. Hence $h=1$ for large $|r|$.
\end{proof}

\section{A multiplicity estimate for three radicals}
\begin{lemma}\label{lem:aux-rank}
Let $Q_0,Q_1,Q_2$ be fixed nonzero rational functions in
$\mathbb Q(T,A)$ whose pairwise quotients are nonsquares in
$\mathbb C(T,A)$. Consider integer points $(r,a)$ with $r\to\infty$
at which all $Q_i$ are defined and positive and their pairwise
quotients are nonsquares in $\mathbb Q$. Write $f_i=\sqrt{Q_i}$
for the positive local branches. Let $m\to\infty$ and let
$P_i\in\mathbb Z[T,A]$ depend on the point. Assume they are not
all zero, have no common nonconstant factor, and satisfy
\[
 \deg P_i+\log\|P_i\|=O(m)\qquad(P_i\ne0).
\]
For any fixed $\delta,\epsilon>0$ and numbers $\eta_i$ with
$|\eta_i-1|\le r^{-\delta m}$, one has, eventually,
\[
 \operatorname{ord}_{(r,a)}
 \left(\sum_{i=0}^2\eta_i P_i f_i\right)<\epsilon m .
\]
Here the $\eta_i$ are held constant in taking derivatives.
\end{lemma}

\begin{proof}
Use a common denominator formed from reduced denominators,
so that it is nonzero at every point under consideration.
After multiplying all $Q_i$ by its square
we may take them to be integer polynomials. This multiplies all
positive branches by the same locally nonvanishing analytic function.
Suppose the order is at least $\epsilon m$ on a sequence.
Pass to a subsequence with a fixed set of indices for which
$P_i\ne0$, and put $g_i=P_i f_i$.
The nonzero $g_i$ are linearly independent over $\mathbb C(T,A)$.
Indeed a relation involving two radicals contradicts the quotient
condition, and squaring a relation expressing the third in terms
of the other two gives the same contradiction.

\paragraph{Locating a curve.}
We may choose independent rows of mixed partial derivatives of the
$g_i$ of total orders at most two, with one column for each nonzero
$g_i$. Here independence is over the field of meromorphic functions
on a small open polydisc where the radicals are analytic.
To see this, start with the row of order zero. If the span of rows
up to order $j$ stops increasing at order $j+1$, that span is stable
under both partial derivatives by the product rule. Reduce a basis
to have an identity matrix in its pivot columns. The derivatives
of each basis row then have zero pivot columns, so vanish. The
resulting constant rows would give a constant linear relation
among the functions if the rank were deficient. There are at most
three columns, proving the assertion.

Put $D=Q_0Q_1Q_2$. Divide each column by $f_i$ and multiply each
row of order $j$ by $D^j$. The entries are polynomials with
denominators dividing $4$ since $j\le2$ and
$\partial f_i/f_i=(\partial Q_i)/(2Q_i)$.
After a fixed integer scaling the nonzero determinant $W$ has
degree and logarithmic norm $O(m)$. Its order at $(r,a)$ is at
least $\epsilon m-2$. Indeed before scaling, replace one column by
the sum of the columns with coefficients $\eta_i$ on the active
indices. This changes the determinant by a nonzero constant factor
and every entry in that column has the asserted order.
The scaling functions do not vanish or have poles at the point.
By Lemma~\ref{lem:point-multiplicity} we may pass to a subsequence
lying on a single irreducible curve $F(T,A)=0$ over $\mathbb Q$,
since the possible integer polynomials form a finite set.
The polynomial $F$ has positive degree in $A$ since $r\to\infty$.
For large $r$ its leading coefficient in $A$ does not vanish at $r$,
and $F_A(r,a)\ne0$ by the nonzero resultant of $F$ and $F_A$.

\paragraph{Derivatives along the curve.}
Restrict to the local analytic graph $A=A(T)$ through $(r,a)$.
Let $s$ be the dimension over $\mathbb C$ of the span of the
restricted germs $g_i$. It is positive. Otherwise every $P_i$
would vanish along this graph, so every nonzero $P_i$ would have
zero resultant with $F$ in $A$ and be divisible by $F$.
Choose $s$ of the functions forming a basis and take their
Wronskian of orders $0,\ldots,s-1$ in $T$. It is nonzero as a germ.
Indeed elimination of leading Taylor coefficients gives a basis
with distinct orders, for which the leading determinant contains
a nonzero Vandermonde factor in those orders.

Along the graph differentiation is
$\partial_T-(F_T/F_A)\partial_A$. Dividing the Wronskian columns
by the corresponding $f_i$ and clearing a fixed power of $2DF_A$
therefore gives an integer polynomial $W_1$ of degree and logarithmic
norm $O(m)$ with the same order along the graph. The resultant
$R_1=\operatorname{Res}_A(F,W_1)$ is nonzero, since $F$ is irreducible
over $\mathbb Q$ and $W_1$ is nonzero on the graph. Moreover
$\log\|R_1\|=O(m)$. To check the bound, the Sylvester determinant
has only $\deg_A F$ rows of coefficients of $W_1$. Each of its
other $O(m)$ rows has a bounded number of nonzero entries of bounded
norm, so the number of nonzero determinant terms is at most
exponential in $m$.

The order of $R_1$ at $r$ is at least that of $W_1(T,A(T))$,
by the polynomial identity $R_1=UF+VW_1$ supplied by the resultant.
As in the previous lemma the former order is $O(m/\log r)=o(m)$.
Differentiate the Wronskian up to its order of vanishing at $r$.
The product rule shows that among the derivatives through order
$o(m)+2$ there are $s$ independent rows at $r$.
The assumed order $\epsilon m$ in two variables implies at least
this order along the graph. Thus the linear combination
$\sum_i\eta_i g_i$ must vanish identically on the graph, since the
indicated rows determine every element of the $s$-dimensional span.

\paragraph{Excluding an exact relation.}
For a constant vector $\xi$ define the polynomial
\[
 N_\xi=\prod_{\sigma,\tau\in\{1,-1\}}
 (\xi_0g_0+\sigma\xi_1g_1+\tau\xi_2g_2).
\]
The product depends polynomially on the $P_i$ and $Q_i$,
since the powers of all three square roots are even after expansion.
It follows that $N_{\boldsymbol 1}$ is integral and
\[
 \deg N_\xi=O(m),\qquad
 \|N_\eta-N_{\boldsymbol 1}\|\le e^{O(m)}r^{-\delta m}.
\]
The first bound applies whenever the polynomial is nonzero.
The exact relation on the graph gives
$\operatorname{Res}_A(F,N_\eta)=0$.
In contrast, $\operatorname{Res}_A(F,N_{\boldsymbol 1})\ne0$.
Indeed, fix the polynomials from one member of the sequence
and test those same polynomials at the infinitely many other
points on the fixed curve. Some $P_i$ is not
divisible by $F$. It is nonzero at all but finitely many of the
points on our subsequence, by its nonzero resultant with $F$.
At each such point the three radical values are independent over
$\mathbb Q$ by the nonsquare quotient assumption, so the product
$N_{\boldsymbol 1}$ is nonzero there.

To compare these resultants use the same degree bound in $A$ for
both second arguments, padding with zero coefficients if necessary.
Padding changes a resultant only by a power of the leading coefficient
of $F$, up to sign, as is seen by expanding the Sylvester determinant.
Their difference has norm at most $e^{O(m)}r^{-\delta m}$ by the
same determinant estimate as for $R_1$, using multilinearity in
the fixed number $\deg_A F$ of rows of the second argument.
This tends to zero, contradicting the nonzero integer polynomial
obtained for $N_{\boldsymbol 1}$. The lemma follows.
\end{proof}

\section{Regular triples of the same logarithmic size}
\label{sec:balanced}
\begin{lemma}\label{lem:balanced}
There is no sequence of \(D(n)\)-quadruples with
\(c=a+b+2r\), \(r=\sqrt{ab+n}\), \(b\to\infty\), and
\(\log a/\log b\to1\).
\end{lemma}
\begin{proof}
Put \(H=\sqrt b\), so \(a,b,c=H^{2+o(1)}\).
We take residues at three nearly parallel integer vectors.

\paragraph{Choice of coordinates.}
The form \(Q_*(X,Y)=aX^2+2rXY+bY^2\) has determinant \(-n\).
The positive definite form
\[
 (\sqrt a X+rY/\sqrt a)^2+|n|Y^2/a
\]
dominates \(|Q_*|\) and has determinant \(|n|\). On nonzero integer
vectors it is at least one, since \(Q_*\) has no rational zero.
In this metric the integer lattice has a basis of lengths \(O_n(1)\).
Indeed its shortest vector is primitive, of length between one
and \(O_n(1)\) by Minkowski's lattice point theorem~\cite{Cassels}.
Complete it to a basis and subtract a multiple of the first vector
from the second to reduce the parallel component. The perpendicular
component is bounded by the fixed covolume divided by the first length.

In this basis write \(Q\) for \(Q_*\), \(M\) for the matrix of the
original basis and \(v_1,v_2\) for its columns. Thus \(Q\) is integral
with bounded coefficients, \(M\) is unimodular, and
\[
 Q(M(X,Y))=Q_*(X,Y),\qquad v_3=v_1+v_2,\qquad
 (Q(v_1),Q(v_2),Q(v_3))=(a,b,c).
\]
The positive definite metric and Euclidean norm in the new coordinates
are uniformly comparable by the bounds on the basis and the fixed determinant.
Thus all three vectors have lengths \(H^{1+o(1)}\).
After a subsequence \(Q\) is fixed and their directions tend to a
common unit vector on which \(Q\) is positive. Indeed the determinants
of pairs have modulus one, their positive-definite inner products
are positive, and \(Q(v_i)\) divided by the positive-definite squared
length tends to one. In the original coordinates the discrepancy
between the positive metric squared and \(Q_*\) is either zero
or \(2|n|Y^2/a\). Here the three \(Y\)-values are \(0,1,1\).
The positive metric inner product of the first two vectors
is \(r>0\) eventually. After a signed coordinate interchange we use
the affine coordinate \(Z=X/Y\), with all second coordinates positive
and the limiting direction finite. A fixed small circle about its
affine coordinate encloses the three directions and no zero of \(Q\).

\paragraph{A binary form in two coordinate systems.}
Fix \(m=12\). There is a nonzero homogeneous integer polynomial \(R\)
of degree \(m\) such that
\[
 \|R\|,\ \|R\circ M\|\le H^{m/3}
\]
for large \(H\), using the sum of absolute coefficients.
To see this, the singular values of \(M\) are
\(\sigma,\sigma^{-1}\), where \(\sigma=H^{1+o(1)}\).
In the orthogonal coordinates from a singular value decomposition,
the action on forms is diagonal with entries \(\sigma^{m-2j}\)
for \(0\le j\le m\). The orthogonal changes have bounded norms
and determinants of modulus one on this fixed-dimensional space.
The intersection of the two indicated norm balls therefore has
volume at least a fixed positive multiple of
\[
 H^{m(m+1)/3}\,
 \sigma^{-\sum_{j=0}^m\max(0,m-2j)}
 =H^{52-42+o(1)}.
\]
Minkowski's theorem~\cite{Cassels} gives the assertion.

\paragraph{The residues.}
Let \(k\to\infty\), \(t=\lfloor(k-m-4)/m\rfloor\) and
\(h=k-mt\), so \(m+4\le h<2m+4\). For any monomial \(P\) of
degree \(h\) consider the differential in \(Z\), writing \(V=(Z,1)\),
\[
 \omega_P=\frac{Q(V)^{k+1/2}R(V)^t P(V)}
                 {\prod_{i=1}^3\det(v_i,V)^{k+1}}\,dZ .
\]
Use the square root positive along the real part of the small disk.
Let the residues be \(B_i(P)\sqrt{Q(v_i)}\).
On the boundary of the circle the three determinants have moduli
\(H^{1+o(1)}\). Consequently
\begin{equation}\label{eq:balanced-est}
 \left|\sum_i B_i(P)\sqrt{Q(v_i)}\right|
   \le H^{(-3+1/3+o(1))k},\quad
 4^kB_i(P)\in\mathbb Z,\quad
 |B_i(P)|\le H^{(2+1/3+o(1))k}.
\end{equation}
The first bound is the residue theorem. For the other two, use
\(V=v_i+T v_j\) projectively with \(j\ne i\).
This substitution is valid since the homogeneous expression
has degree \(2k+1+mt+h-3(k+1)=-2\), cancelling the denominator of the derivative
of the fractional linear transformation. Up to signs the three
determinants are \(T,1,1\pm T\). Write \(Q(v_i+T v_j)=q_0+q_1T+q_2T^2\).
After dividing out \(\sqrt{q_0}\), the coefficients through order
\(k\) in its power \(k+1/2\) have denominators dividing \(4^k\).
This follows by expanding in \((q_1T+q_2T^2)/q_0\) with prefactor
\(q_0^k\). Their magnitudes are at most \(H^{(2+o(1))k}\).
The factor \(R^t\) costs at most \(H^{k/3+o(k)}\), since the columns
used are bounded integer combinations of the columns of \(M\).
The bounded degree of \(P\) costs only \(H^{O(1)}\).
All combinatorial factors exponential in \(k\) are absorbed in
\(H^{o(k)}\), proving \eqref{eq:balanced-est}.

\paragraph{Rank of the residue vectors.}
Suppose a nonzero linear combination of the three residue functionals
vanishes on all degree \(h\) forms. Make a complex projective change
of variable taking one of the two distinct zeros of \(Q\) to infinity.
The three poles remain finite. The test forms now range over every
polynomial of degree at most \(h\), and the weight, up to a constant,
becomes
\[
 W(Z)=Q_1(Z)^{k+1/2}R_1(Z)^t D_1(Z)^{-k-1},
\]
where \(Q_1\) is linear, \(D_1\) has the three simple zeros, and
\(R_1\) has degree at most \(m\). Local branch signs can be absorbed
in the three constants. Write \(\mu(P)\) for this combination of
residues of \(W P\,dZ\). Put \(S=Q_1 R_1 D_1\).
An exact derivative has residue zero. Hence for \(j\ge0\),
\[
 \mu\bigl(j Z^{j-1}S+Z^j(S'+SW'/W)\bigr)=0 .
\]
The argument is a polynomial of degree \(j+\deg S-1\).
Its leading coefficient is the leading coefficient of \(S\) times
\[
 j+\deg S+k+\tfrac12+t\deg R_1-3(k+1),
\]
a nonzero half-integer. Since \(\deg S\le m+4\), induction gives
\(\mu(P)=0\) for every polynomial \(P\).
But \(W\) has an actual pole at each of the three points, since
\(t\deg R_1\le k-h<k+1\).
Polynomial interpolation of Taylor coefficients at these points
can isolate a single nonzero residue, a contradiction.

\paragraph{Conclusion.}
Let \(\lambda=\log_H\sqrt d\). By Theorem~\ref{thm:super},
\(\lambda\to\infty\). Take \(k=\lfloor 2\lambda/5\rfloor\).
Some vector \(4^k(B_i(P))_i\) has a nonzero integer product with
\((\sqrt{ad+n},\sqrt{bd+n},\sqrt{cd+n})\).
Each coordinate of this latter vector differs from
\(\sqrt d\,\sqrt{Q(v_i)}\) by \(O_n(d^{-1/2})\).
By \eqref{eq:balanced-est},
\[
 1\le H^{\lambda-(8/3)k+o(k)}+H^{(7/3)k-\lambda+o(k)}.
\]
Both terms tend to zero.
\end{proof}

\section{Subtraction of logarithmic proportions}
\label{sec:nullarea}
\setcounter{theorem}{16}
\begin{proposition}
At any fixed stage with positive limiting coordinates and a unique
maximum, the largest coordinate is at least the sum of the others.
One can subtract their sum from it and retain a system of three
square conditions with fixed nonzero integer twists.
\end{proposition}
\begin{proof}
We use only the three square conditions on the first three entries.
Allow positive integers \(A,B,C\) with
\[
 r^2=AB+u,\qquad s^2=AC+v,\qquad t^2=BC+w,
\]
where \(r,s,t\) are nonnegative integers and \(u,v,w\) are fixed
nonzero integers. Initially \(A=a,B=b,C=c\) and \(u=v=w=n\).
Continue to divide logarithms by the original \(\log(abc)\)
throughout the reductions.

Suppose all three limiting proportions are positive with a unique
largest one, say the one for \(C\). Thus \(A,B\to\infty\) and
\(A+B=o(C)\). Put
\[
 E_\pm=2ABC+wA+vB+uC\pm2rst .
\]
Direct expansion gives
\[
 E_-E_+=(wA+vB+uC)^2-4(ABvw+ACuw+BCuv+uvw)
       \sim u^2 C^2 .
\]
Since \(E_+\sim4ABC\), the integer \(E_-\) is eventually positive
and \(E_-\sim u^2 C/(4AB)\). Moreover
\[
 (rs-At)^2=AE_-+uv,\qquad (rt-Bs)^2=BE_-+uw.
\]
We may replace \(C\) by \(E_-\), with the new constants
\(u,uv,uw\). They remain nonzero at every finite step, even if a
constant is negative. The same calculation applies to any choice of
largest coordinate by relabeling.

Thus a unique largest limiting coordinate must be at least the sum
of the other two. The reduction subtracts that sum from it and
leaves the others unchanged. Every finite sequence of these operations
is given by an invertible linear map on the limiting coordinates.

\end{proof}
Write \(M_i\) for the identity with row \(i\) replaced by
\((1,1,1)\). It inverts the subtraction at \(i\), with determinant
one. Under the forward subtraction on the twists the unchanged pair keeps
its twist, and each incident pair has its previous twist multiplied
by that of the unchanged pair. Thus each twist remains a power of
\(n\), with the exponent tracked by this rule even if \(n=-1\).

\section{Excluding a zero limiting coordinate}
\label{sec:strip}
\begin{theorem}\label{thm:strip}
In the reduction of Section~\ref{sec:nullarea}, no limiting coordinate
can be zero initially or at the end of any fixed finite sequence
of strict reductions from positive coordinates, including a last
step that reduces the largest coordinate to zero.
In particular, for some \(\epsilon_n>0\), apart from finitely many
quadruples, \(a\ge b^{\epsilon_n}\).
\end{theorem}

\begin{proof}
Suppose such a first zero occurs. We work along the given sequence
and write \(H=abc\) for the original product. At the initial stage
\(b,c\) have positive limiting coordinates by
Theorem~\ref{thm:third}, since
\(\log H\le3\log c\) and \(\log c\le O_n(1)+K_n\log b\). At any later first zero the other
two coordinates are still positive. Relabel the entries at this
stage as \(A,B,C\), with \(A=H^{o(1)}\). Use
\[
 r^2=AB+u,\quad s^2=AC+v,\quad t^2=BC+w,\qquad
 r=H^{\beta+o(1)},\quad s=H^{\gamma+o(1)},\quad 0<\beta\le\gamma.
\]
The three roots are positive. Call a rational number small here if
its numerator and denominator have absolute value at most \(H^{o(1)}\).
Write
\[
 h=rs-At,\qquad D=uv+wA^2,\qquad
 vr^2+us^2+h^2-2rsh=D .                                      \tag{*}
\]
In fact
\[
 h=\frac{vr^2+us^2-D}{rs+At}.
\]
Since \(D=H^{o(1)}\) in absolute upper bound and \(rs\) grows
as a positive power, this gives \(h=O(1+s/r+r/s)\), with a constant
allowed to depend on the fixed sequence of reductions.

\paragraph{Recovering the original roots.}
For a step replacing a largest entry \(C\) by \(E_-\), the signed
roots \(U=rs-At,\ V=rt-Bs\) have the sign of \(u\). Indeed
\((rs)^2-(At)^2=uAC+vAB-wA^2+uv\sim uAC\), and similarly
for \(V\). Inverting gives \(us=rU+AV,\ ut=BU+rV\).
With positive roots, the same formulas use \(|u|\) in the denominator
and \(|U|,|V|\) in the numerator. The previous \(C\) is then
\((s^2-v)/A\), or equivalently the polynomial
\[
 C=\bigl(2ABE_-+uv B+uw A+uE_-+2r|U||V|\bigr)/u^2 .
\]
Thus all inverse steps are polynomial with fixed rational
coefficients. In the last display the terms \(2ABE_-\) and
\(2r|U||V|\) have the same positive leading term whenever
the three pairwise products grow as positive powers of \(H\).
This holds at the first zero and at every earlier stage.

In particular the original positive roots \(G_1=\sqrt{ab+n}\) and
\(G_2=\sqrt{ac+n}\) are polynomials in \(r,s,h\) of bounded degree with
small rational coefficients, by using
\[
 B=(r^2-u)/A,\quad C=(s^2-v)/A,\quad t=(rs-h)/A .
\]
We need to approximate the three functions
\[
 f_0=1,\qquad f_i=(G_i^2-n)^{1/2}\quad(i=1,2)
\]
on the branch with \(f_i\sim G_i\). At the given point these give
\(1,\sqrt{ab},\sqrt{ac}\). Write
\[
 x=\sqrt{ad+n},\qquad (X_0,X_1,X_2)=(x,a\sqrt{bd+n},a\sqrt{cd+n}).
\]
Then \(\lambda=\log_H x\to\infty\) by Theorem~\ref{thm:super},
and \(X_i=xf_i+O_n(H^3/x)\) by rationalization.
We use this approximation in two constructions.

\paragraph{Irrational ratio.}
First let \(\beta/\gamma\) be irrational, so \(\beta<\gamma\).
In independent variables \(R,S\) of weights \(\beta,\gamma\), set
\[
 h(R,S)=RS\left(1-
 \sqrt{1-v/S^2-u/R^2+D/(R^2 S^2)}\right).
\]
This gives the correct \(h\) at \(r,s\), and its unique highest-weight
term is \(uS/(2R)\). Every exponent \((i,j)\) in its expansion has
\(i,j\le1\). All expansions here use integer powers.
The polynomials \(G_i\) have a unique highest-weight term with
small nonzero rational coefficient and positive weight. To see this,
\(B,C,t\) have leading terms \(R^2/A,S^2/A,RS/A\).
At each inverse step the two terms in a recovered root add with
the same leading monomial, since the current roots have leading
monomials equal to the positive square roots of the leading products.
The polynomial for the previous largest entry has leading term
\(4ABE_-/u^2\). This proves the assertion inductively.
Consequently \(f_i=G_i(1-n/G_i^2)^{1/2}\) also have expansions
with a unique leading term.

We describe the polynomials available for constructing coefficients.
For every fixed integer vector \(p=(p_1,p_2)\) with
\(\ell(p)=\beta p_1+\gamma p_2>0\), there is a polynomial
\(Z_p(R,S,h)\) with small coefficients whose expansion has leading
exponent \(p\) and whose entire support satisfies
\(i\le |p_1|,\ j\le |p_2|\).
We will only require products of a fixed finite collection of
generators to obtain these polynomials in a closed sector strictly
inside the positive half-plane.

To prove this claim start with \(R,S\), of exponent vectors
\((1,0),(0,1)\). Replace the larger member \(S\) by \(h\),
whose vector is \((-1,1)\), and keep \(S\) as the third member.
Continue with the two current members. For clarity write \(P,Q\)
for them in order of increasing weight and \(J\) for the previous
larger member. They satisfy
\[
 d_P P^2+d_Q Q^2+d_J J^2-2PQJ=D,\qquad
 \{d_P,d_Q,d_J\}=\{v,u,1\}
\]
as multisets. The leading exponent of \(J\) is the sum of those
of \(P,Q\). Replace \(Q\) by
\[
 J'=2PQ/d_J-J=(d_P P^2+d_Q Q^2-D)/(d_J J).
\]
Its leading vector is the vector of \(Q\) minus that of \(P\).
Its coordinatewise upper bounds follow from the polynomial expression.
Indeed in each coordinate the two current vectors have opposite
signs or one is zero. Thus their absolute values add to the
absolute value of their difference. The discarded member \(Q\)
becomes the new third member. This proves the claimed support bounds
inductively. The calculation of a leading exponent by division is
valid since one factors out the leading monomial and expands the
remaining reciprocal in strictly decreasing weights.

The two vectors at each stage form a unimodular basis. Their cones
increase to the open half-plane \(\ell>0\), with the origin adjoined.
In fact the weights follow the subtractive Euclidean algorithm.
Both tend to zero, since there are infinitely many changes of
larger member and the sum decreases by the smaller weight each time.
The two rays therefore tend to the two opposite boundary rays,
using the opposite signs in the coordinates and the nesting of
the cones. This proves the assertion about the cones.
There is one detail in taking products. In a cone between two
successive vectors on the \emph{same} side of the starting quadrant,
the coordinate signs agree, so powers give the stated bounds
without loss. These cones, together with the starting quadrant,
cover each successive enlarged cone. Indeed each enlargement adds
the cone between the discarded vector and its difference with the
retained vector, and that pair is unimodular with compatible signs.
This proves the claim.

\paragraph{A strip of exponents.}
Set \(m=\lfloor\lambda/1.15\rfloor\) and \(L=1.3m\).
Use the integer vectors \(p\) in
\[
 |\beta p_1|,\ |\gamma p_2|\le 100m,\qquad
 0.02m\le\ell(p)\le m .
\]
The normalized region is compact inside \(\ell>0\), so a fixed
number of enlargements suffices. Each \(Z_p\) is a product of
\(O(m)\) fixed generators and has degree \(O(m)\) and coefficients
with a common denominator and numerators of size \(H^{o(m)}\).
Use independent linear combinations \(P_i\) of these polynomials
for the three coefficients. Require
\[
 \mathcal F=\sum_{i=0}^2 P_i f_i
\]
to have no terms of weight greater than \(-L\).
The number of vectors \(p\) is at least
\[
 \frac{198\cdot0.98}{\beta\gamma}\,m^2+O(m).
\]
Indeed take \(\beta p_1\) between \(-99m\) and \(99m\),
then choose the weight in the indicated interval.
All positions to be cancelled satisfy
\[
 -1.3m<\ell(i,j)\le m+O(1),\qquad
 \beta i,\ \gamma j\le 100m+O(1).
\]
For these upper bounds on coordinates, observe that every term
of \(G_i\) lies below its leading exponent \emph{in each coordinate}.
This holds for \(B,C,t\), since \(rs-h\) in variables \(R,S\)
is \(RS\) times a series in \(R^{-2},S^{-2}\).
It is preserved by the inverse formulas. In the formula for a
previous entry the lower terms divide the leading monomial in
nonnegative powers of \(R,S\), since the leading exponents of all
entries are coordinatewise nonnegative. It follows that expanding
\(f_i\) preserves the bounds. Thus the number of equations is at most
\[
 \frac{202\cdot 2.3}{\beta\gamma}\,m^2+O(m),
\]
strictly less than three times the lower bound on the number of
vectors, with a fixed fractional margin. These counts follow by
comparing areas with unit squares along the polygon boundaries.

Here and in the remaining construction all coefficients to be cancelled
can be made integral with size \(H^{o(m)}\) using a common multiplier
of that size. More explicitly, let \(V=H^{o(1)}\), \(V\ge2\),
bound the finitely many small numerators and denominators of the
fixed formulas, including reciprocals of nonzero leading coefficients.
After factoring off the leading powers, the series for \(h/(RS)\),
for the roots and for the reciprocals needed above are obtained by
a fixed number of polynomial operations, binomial expansions and
geometric series in \(R^{-1},S^{-1}\). Through total order \(j\)
their common denominator divides a power \(O(j+1)\) of the product
of the fixed denominators and \(4\), and their numerators are at most
\(V^{O(j+1)}\). This follows by adding orders in products, as in
Section 10. A product of \(O(m)\) fixed factors uses bounds
\(V^{O(j+m)}\), since the number of ordered distributions of \(j\)
is exponential in \(j+m\). Each polynomial \(Z_p\) can be treated
as a sum of monomials in \(R,S,h\) of total degree \(O(m)\).
Before any cancellations the weights are \(O(m)\), so only
\(j=O(m)\) is needed, since \(\min(\beta,\gamma)>0\).
The integer box argument now gives a nonzero solution with
coefficients \(H^{o(m)}\). Distinct leading exponents show
that not all \(P_i\) vanish as functions.

On \(|R-r|\le r/2,\ |S-s|\le s/2\) it follows that
\[
 |P_i f_i|\le H^{m+o(m)},\qquad
 |\mathcal F|\le H^{-1.3m+o(m)} .
\]
Indeed each surviving Laurent term of expansion order \(j=O(m)\)
has the corresponding weight bound and both coordinates \(O(m)\)
in absolute value. For \(j>Cm\), before cancellations the bound
is \(V^{O(m+j)}H^{O(m)-j\min(\beta,\gamma)/2}\), a summable
geometric tail smaller than the second bound for \(C\) large.

\paragraph{Derivatives and a determinant.}
At \((r,s)\) each Taylor coefficient of order \(j\) of
\(P_i f_i/f_i(r,s)\) is rational, with a common denominator
at most \(H^{O(j)+o(m)}\) for \(j=O(m)\).
Indeed the local expansion of
\[
 RS-h=\sqrt{(R^2-u)(S^2-v)+wA^2}
\]
has constant term \(At\), so the coefficient denominators
through order \(j\) divide \((4(At)^2)^j\).
Composing the fixed polynomials and the binomial series
for \(f_i/f_i(r,s)\) costs an additional fixed product
of powers \(O(j)\) of \(4,ab,ac\) and of the small denominators.
The polynomials \(P_i\) themselves have the common coefficient
denominator already bounded above. These estimates also show that
the denominators can be chosen simultaneously for all three terms.
By Cauchy's estimates, taking the scalar product of each such row
with the \(X_i\) gives a rational of absolute value at most
\[
 2^{O(j)}\bigl(H^{\lambda-1.3m+o(m)}
                  +H^{m+3-\lambda+o(m)}\bigr).
\]
Thus for some fixed \(\epsilon>0\) the products are zero for
all \(j\le\epsilon m\). In other words
\(\sum_i\eta_i P_i f_i\) vanishes to order at least \(\epsilon m\),
with \(\eta_i=X_i/(x f_i(r,s))=1+O_n(H^3/x^2)\).

Over the field \(\mathbb C(R,S,h)\) the active radicals \(f_i\)
are independent. Here is a justification that also deals with
specializations of the small parameter \(A\). No nonzero polynomial
in \(R,S\) of fixed bounded degree and small rational coefficients
can vanish at \(r,s\) for large \(H\), since the exponents have
distinct weights. More generally, independence over \(\mathbb C\)
of the functions \(P_i f_i\) can be checked directly by square
classes over the function field, as follows.
The surface \((RS-h)^2=(R^2-u)(S^2-v)+wA^2\) is geometrically
irreducible. The right side as a polynomial of degree two in \(S\)
has two distinct roots over \(\overline{\mathbb C(R)}\).
If a ratio \(f_i^2/f_j^2\) were a square over the complex
function field, its square root with the prescribed leading term
would belong to the rational function field \(\mathbb Q(R,S,h)\).
Indeed its Laurent expansion just constructed has rational
coefficients. Invariance under all automorphisms of \(\mathbb C\)
over \(\mathbb Q\) then gives the assertion by uniqueness of the
expansion and of the representation in the basis \(1,h\).
At the integer point this would make \(f_i(r,s)/f_j(r,s)\)
rational. To justify specialization even in case of a removable
denominator, substitute a rational line through \((r,s)\) on which
the denominator is not identically zero. The local series of \(h\)
there has rational coefficients and the quotient has finite
nonzero limit, necessarily rational. But the pairwise products
\(ab,ac,bc\) cannot be squares for large \(H\), since each differs
by \(n\ne0\) from a square. Thus the three square classes are
distinct and independence follows as in Lemma~\ref{lem:aux-rank}.

Construct the determinant of derivatives of orders at most two
on the active columns as in Lemma~\ref{lem:aux-rank}. After dividing
by the respective roots and clearing denominators it is a nonzero
polynomial in \(R,S,h\) of degree \(O(m)\), with integer coefficients
of size \(H^{o(m)}\), of order at least \(\epsilon m-2\) at the point.
In clearing derivatives of \(h\) one only needs a bounded power of
\(RS-h\). Taking the product with the conjugate under
\(h\mapsto 2RS-h\) gives a nonzero integer polynomial in \(R,S\)
after clearing small denominators, with the same bounds on degree
and size and at least the same order. The conjugate is regular there.

Here, as in Lemma~\ref{lem:aux-rank}, the column replacement
only measures order. All arithmetic estimates refer to the
determinant of the original columns.

In the factor argument of Lemma~\ref{lem:point-multiplicity}
for this polynomial, weighting a factor \(F\) by
\(\deg F+\log\|F\|/\log H\) would not by itself suffice.
Instead choose \(\tau=\tau(H)\to0\) with
\(\tau\log H\to\infty\) such that the sum of the logarithmic
norms of the factors is at most \(\tau m\log H\).
Use the weight \(\deg F+\log\|F\|/(\tau\log H)\).
A factor of positive order \(k\) then has
\(\deg F=O(k),\ \log\|F\|=O(\tau k\log H)\).
If \(k\ge2\), the same resultant has logarithmic norm
\(O(\tau k^2\log H)\) and is divisible by
\((R-r)^{k(k-1)}\), impossible since \(\log r\sim\beta\log H\).
So \(k=1\), giving a bounded-degree polynomial of small height
vanishing at \(r,s\), already excluded by irrationality.

\paragraph{Rational ratio.}
If \(\beta=\gamma\), the variable \(h\) in \((*)\) is small.
Otherwise begin the same subtraction process with \(r,h\) of
positive weights \(\beta,\gamma-\beta\), retaining \(s\) as
the third member. Perform the displayed replacement of \(J\)
by \(J'\) while the two weights differ. Each value is rational
with bounded denominator, since only a fixed number of steps
is now needed. Unequal weights give a difference of weights by
the quotient formula for \(J'\), with no leading cancellation.
The process reaches equal weights in finitely many steps because
after a common scaling these are the steps of the subtractive
Euclidean algorithm on two positive integers.
When the two weights agree, apply the replacement once more.
Its numerator has weight at most the sum of those two weights
and its denominator has that sum as weight. The new value is
therefore small, possibly zero. We have in all cases a conic
\[
 d_P P^2+d_Q Q^2-2J_0PQ=D-d_J J_0^2,
\]
where \(J_0\) is small and \(|P|,|Q|=H^{\omega+o(1)}\)
for some fixed \(\omega>0\). Put
\[
 T=P,\qquad q=d_Q Q-J_0P,\qquad
 q^2=\Delta T^2+K,\qquad
 \Delta=J_0^2-d_Pd_Q,\quad K=d_Q(D-d_J J_0^2).
\]
Here \(T_0\) denotes the value of \(T\) at our point.
Both \(\Delta,K\) are small. If \(\Delta K=0\) the branch
through the point is a rational line, since either \(q\) is a
rational constant or \(q/T\) is a rational constant. In the other
case the conic is smooth, \(\Delta>0\) for large \(H\), and
\(q(T_0)\ne0\). Use one infinity on the line and both on the conic.
The slopes of \(Q\) are nonzero since \(d_Pd_Q\ne0\).

On every branch at infinity the recovered \(r,s\) have leading
terms that are nonzero constants times positive powers of \(T\).
Indeed reversing each replacement recovers the old third member
as \(2PQ/d_J-J'\), with the product of strictly greater degree.
Here the degrees are exactly the previous weights divided by
\(\omega\), by induction from the final two variables of degree one
and the small parameter of degree zero. When \(\beta<\gamma\),
the recovered \(h\) has strictly smaller degree than \(rs\), and
the same is immediate for \(\beta=\gamma\).
Thus the recovery formulas for \(G_i\) again have the leading
terms proved above, now with nonzero coefficients on both branches.
In particular \(G_i\) have positive degree at infinity.
This argument uses the signed leading terms inherited from
\(r,s\) on each branch. The leading products in the inverse formulas
are equal as monomials, including their coefficients, so no choice
of sign of \(T\) or of the slope introduces a cancellation.

\paragraph{Approximation on this conic or line.}
We give the details needed when the fixed degrees in the recovery
formulas are large. Put \(U=|T_0|\) and
\(m=\lfloor\log_U x/1.5\rfloor\). Use polynomials \(P_i\) of
degree at most \(m\) in \(T\) on the line, and
\(P_i=A_i(T)+B_i(T)q\) of degrees at most \(m,m-1\) in the two
parts on the conic. Require
\(\mathcal F=\sum_i P_i f_i=O(T^{-1.9m})\) at every infinity,
using \(f_i\sim G_i\) for \(i=1,2\).
For the two branches use the single formal
algebra \(\mathbb Q[\theta]/(\theta^2-\Delta)\) with
\(q=\theta T(1+K/(\Delta T^2))^{1/2}\). Requiring both
coefficients in \(1,\theta\) to vanish covers both slopes
even when \(\Delta\) is a rational square. Thus with \(\nu=1,2\) respectively, this costs
\(\nu(2.9m+O(1))\) rational equations in \(3(\nu m+1)\) unknowns.
Their coefficients have numerators and a common denominator of
size \(U^{o(m)}\). Indeed the leading coefficients and their inverses
are formed by fixed products of small rational numbers and, in
the conic case, of \(J_0\pm\sqrt\Delta\), whose product is
\(d_Pd_Q\), and \(\sqrt\Delta\). In that algebra all nonzero leading factors used here are
units. In particular \((J_0+\theta)(J_0-\theta)=d_Pd_Q\). The same coefficient count as above applies
through order \(O(m)\). Hence there is a nonzero solution with
integer coefficients \(U^{o(m)}\).
The expansions converge for \(|T|\ge U^{o(1)}\) with the radius
chosen sufficiently large, by the coefficient estimates, and
give the desired positive values at the point since \(G_i(T_0)>0\).
To justify the estimate on the disk, choose an exterior
radius \(R=U^{o(1)}\) with all the fixed normalized series
absolutely convergent and bounded there. The coefficient bounds
permit this by a geometric majorant. At \(|T|=R\) the function
\(T^{\lceil1.9m\rceil}\mathcal F\) on each chosen branch
has magnitude \(U^{o(m)}\). It is holomorphic at infinity,
so the maximum principle in \(1/T\) gives the same bound in
the exterior. The individual terms use their degree bounds. Thus
\[
 |P_i f_i|\le U^{m+o(m)},\qquad
 |\mathcal F|\le U^{-1.9m+o(m)}
 \quad\text{on } |T-T_0|\le U/2.
\]
At the point the normalized Taylor rows again have a common
denominator \(U^{O(j)+o(m)}\) through order \(j=O(m)\), by
expanding \(q/q(T_0)\) first in the conic case, and then the
fixed polynomials and the normalized roots. The coefficients
of the conic and the point have rational heights bounded by
a fixed power of \(U\). In evaluating the degree-\(m\) polynomials
the denominator of \(T_0\) is bounded independently of \(H\),
since only finitely many replacements were made. Its \(m\)-th
power is therefore \(U^{o(m)}\). Thus the same integer argument gives
\[
 \operatorname{ord}_{T_0}\sum_i\eta_i P_i f_i\ge\epsilon m
\]
for a sufficiently small fixed \(\epsilon>0\), since
\(\log_U x=1.5m+O(1)\) and \(H^3=U^{O(1)}\).

Choose a basis from the germs \(P_i f_i\) for their complex span
and its Wronskian as in the curve part of Lemma~\ref{lem:aux-rank}.
After dividing out the corresponding roots and multiplying by a
fixed product of the radicands and, on the conic, \(q\), to bounded
powers, it becomes a nonzero polynomial on the line or conic
of degree \(O(m)\), with coefficients of size \(U^{o(m)}\)
after clearing denominators. These multipliers are nonzero at
the point. Taking the norm on the conic gives a nonzero integer
polynomial of the same bounds after clearing small denominators.
Its order at the rational \(T_0\) is \(o(m)\). Indeed the primitive
linear factor for \(T_0\) has circle measure at least \(U\),
so this follows from multiplicativity and the norm bound of
Lemma~\ref{lem:point-multiplicity}.
Differentiating the Wronskian as in Lemma~\ref{lem:aux-rank}, we see that the
combination with coefficients \(\eta_i\) must vanish identically
on this branch.

This last conclusion is impossible even if the functions are
dependent over the complex numbers. Use the four-factor product
\(N_\xi\) of Lemma~\ref{lem:aux-rank} with \(g_i=P_i f_i\).
Then \(N_\eta=0\), but \(N_{\boldsymbol 1}\ne0\). Indeed divide
all \(P_i\) locally by their common power of \(T-T_0\) of greatest
possible order. Their values are now rational and not all zero,
and \(1,\sqrt{ab},\sqrt{ac}\) are linearly independent over
\(\mathbb Q\) by the nonsquare pairwise products. This local
division only tests nonvanishing. Using the original \(P_i\), reduce both
products in the basis \(1,q\) on the conic, or use ordinary
polynomials on the line. A common multiplier of size \(U^{o(m)}\)
makes the coefficients for \(N_{\boldsymbol 1}\) integral.
With the same multiplier, the difference has coefficient norm
at most \(U^{o(m)}\max_i|\eta_i-1|=o(1)\), since reduction uses
only the fixed quadratic equation and powers of small coefficients
of order \(O(m)\). This contradicts integrality, proving the theorem.
\end{proof}

\section{The alternatives for a limiting direction}
\begin{corollary}
All three proportions remain positive at every fixed stage.
There is either a tie for the maximum at a finite stage or
an infinite sequence of strict subtractions. If the tie occurs
at the initial stage the three proportions cannot all be equal.
In the infinite case the original coordinates are linearly
independent over \(\mathbb Q\).
\end{corollary}
\begin{proof}
Proposition 17 and Theorem 18 give positivity and the dichotomy.
In the first case let \(A,B,C\) be the entries at the first tie
and \(u,v,w\) their twists as in Section 14. With the tied
coordinates of exponent \(L>0\) and remaining exponent \(l>0\),
\(\max(A,B,C)^2=H^{2L+o(1)}\) while
\(ABC=H^{2L+l+o(1)}\), where \(H=abc\).
Then \(E_+\sim4ABC\) and
\(|E_+E_-|\ll\max(A,B,C)^2=o(ABC)\), so the integer \(E_-\)
is zero eventually. Thus \(uv\) and \(uw\) are integer squares,
and the exact relation is
\[
 (uC-wA-vB)^2=4vw(AB+u).
\]
In particular the three twists, all powers of \(n\), have exponents
of the same parity. Indeed \(E_-=0\) in the two identities for the new square
roots gives squares \(uv,uw\), and the product formula for
\(E_-E_+\) gives the displayed equation. An odd power of
a nonsquare integer is a nonsquare. If the tie is initial,
then \((c-a-b)^2=4(ab+n)\), giving \(c=a+b+2\sqrt{ab+n}\)
by the ordering for large \(a\). Equal initial proportions
would now contradict Lemma~\ref{lem:balanced}.

For an infinite word, every letter must occur infinitely often, since an untouched
positive coordinate would decrease the sum by at least that amount
at every subsequent step. An integral relation vector \(v\ne0\)
must have both signs, and must retain both signs after each update
\(v\mapsto M_i^{\mathsf T}v\). This leaves \(v_i\) unchanged
and adds \(v_i\) to each other component. The new range
(maximum minus minimum) equals the range of the old vector with
\(v_i\) replaced by zero. It never increases, and decreases strictly
when a unique extreme is chosen. After stabilization,
suppose \(x=v_i\ne0\) is chosen. The other entries must attain both
extremes \(m<0<M\). After the update, \(m+x<x<M+x\), so only
\(i\) can be chosen next. Since \(x\) is unchanged, induction forces
\(i\) at every subsequent step, contradicting recurrence.

A suffix selecting only zero components would leave the relation
unchanged and is impossible since all three labels recur. This
completes the proof.
\end{proof}
\section{Elimination of the finite terminal case}\label{sec:tietotal}

\begin{theorem}\label{thm:tietotal}
The finite alternative of Section 16 is impossible, including
an initial tie with a strictly smaller remaining proportion.
\end{theorem}

\begin{proof}
Suppose such a sequence exists. Fix the finite list of subtractions
up to its first tie, passing to a subsequence as needed.
All entries at every stage under consideration grow as positive
powers of the original product \(abc\), by Section 15.
In particular, at the terminal stage the limiting proportions are
\(l,L,L\), where \(0<l\le L\).

\paragraph{A positive presentation of the terminal triple.}
Use terminal labels \(A,B,C\), which we may permute, and denote the
twists on the pairs \(AB,AC,BC\) respectively by \(u,v,w\).
Each twist is a power of \(n\), and their exponents have the same
parity by Section 16. The parity vector cannot be zero since
\((u,v,w)\mapsto(u,uv,uw)\) acts by an invertible linear
transformation on exponents modulo two and the initial parity
vector is nonzero. Thus all three exponents are odd. In particular
\(u\) is nonsquare, and \(v/u=p^2,\ w/u=q^2\) for positive fixed
rationals \(p,q\).

Set \(T=\sqrt{AB+u}\). The terminal equation gives
\[
 C=q^2 A+p^2 B\pm2pqT .
\]
The three scaled entries \((q^2 A,p^2 B,C)\) satisfy this regular
relation with common twist \(p^2q^2u\). Equivalently, they are a
common nonzero multiple of \((wA,vB,uC)\), with the multiple
chosen to give positive entries. Indeed the equation is symmetric in
\(X=wA,Y=vB,Z=uC\), taking the form
\(X^2+Y^2+Z^2-2XY-2XZ-2YZ=4uvw\). Hence their order
permutes with the labels. Take \(C\) to be the largest scaled entry and
fix the ordering on a subsequence. The minus sign is impossible,
since for positive \(X\le Y\) both tending to infinity and a fixed
twist \(N\), one has \(X+Y-2\sqrt{XY+N}<Y\) eventually.
Hence
\[
 \begin{aligned}
 B&=(T^2-u)/A, & C&=q^2 A+p^2 B+2pqT,\\
 \sqrt{AC+v}&=pT+qA, & \sqrt{BC+w}&=pB+qT .
 \end{aligned}
\]
If \(l<L\), choose \(A\) to have proportion \(l\).
In this case a sequence with no inverse steps is permitted.
The weights and their strict inequalities below hold already
at that stage. If \(l=L\),
choose \(A\) among the two remaining labels so that it is not the
coordinate replaced in the first inverse step. This is possible
since Corollary 19
guarantees a previous step when \(l=L\). The presentation stays positive
on interchanging the two smaller labels.

Use \(A,T\) as independent variables, with \(A_0,T_0\) the actual
positive integer values, and \(B_0=(T_0^2-u)/A_0\).
Write
\[
 \alpha=l/L,\qquad H=B_0,\qquad
 A_0=H^{\alpha+o(1)},\qquad T_0=H^{(1+\alpha)/2+o(1)} .
\]
Work in the ring
\[
 \mathcal R=\mathbb Q[A,T,B]\subset\mathbb Q(A,T),
 \qquad B=(T^2-u)/A .
\]
It has basis \(A^i B^j T^e\), \(i,j\ge0,\ e=0,1\), as a vector
space over \(\mathbb Q\). Indeed \(A,B\) are independent and
\(AB+u\) is not a square in \(\mathbb Q(A,B)\).
For positive \(s,t\) assign this basis element the weight
\(si+tj+(s+t)e/2\). The weight of a nonzero polynomial is the
maximum weight of its terms. It is also its order of growth in a
generic positive specialization
\[
   A=\rho R^s,\qquad B=\tau R^t,\qquad T=\sqrt{AB+u},
                \qquad R\longrightarrow\infty .
\]
Indeed the leading coefficients of the basis elements are the
distinct monomials \(\rho^{i+e/2}\tau^{j+e/2}\).
Here \(\rho,\tau\) are arbitrary positive constants outside the
zero set of the sum of the leading terms. This observation allows
an upper bound obtained at all such specializations to be read as
a bound on every basis element present.

\paragraph{Recovering entries and pair roots.}
We detail how the inverse steps act both at the actual points and
in these specializations. If the preceding triple was \(D,E,F\)
with twists \(U,V,W\) on the pairs \(DE,DF,EF\), write its roots
as \(r,s_1,t_1\) in the same order. The subtraction at \(F\)
replaced it by
\[
 K=2DEF+WD+VE+UF-2rs_1t_1 .
\]
The new roots on \(DK,EK\) are
\(S=|rs_1-Dt_1|,\ J=|rt_1-Es_1|\), with twists \(UV,UW\).
Before this subtraction, \(F\) had strictly larger proportion than
\(D,E\), so
\[
 (rs_1)^2-(Dt_1)^2=UDF+VDE-WD^2+UV\sim UDF
\]
and similarly the other signed difference has the sign of \(U\).
Thus the inverse formulas are
\[
 \begin{aligned}
 s_1&=(rS+DJ)/|U|,\qquad t_1=(ES+rJ)/|U|,\\
 F&=\bigl(2DEK+UV E+UW D+UK+2rSJ\bigr)/U^2 .
 \end{aligned}
\]
These recover the original entries \(a,b,c\) and pair roots
\[
 G_1=\sqrt{ab+n},\qquad G_2=\sqrt{ac+n},\qquad
 G_3=\sqrt{bc+n}
\]
as fixed elements of \(\mathcal R\). In the formulas for functions
the letters \(a,b,c\) denote these recovered elements, specializing
to the original integers at the point. All the indicated square
identities hold as rational function identities, by direct
substitution in the terminal and inverse formulas.

For any weights \(0<s\le t\), the weights of the terminal entries
are \(s,t,t\) and their leading values are positive in every
positive specialization above. Each pair root has half the sum
of its entry weights and positive leading value. This persists
through all inverse steps. In fact the two largest terms \(2DEK\)
and \(2rSJ\) have equal positive leading values, while the
individual entries have strictly lower weight. The new entry has
weight equal to the sum of the three old weights. The two
contributions in each new root also add with positive leading
values. Consequently the three weights of the pair roots transform
by the following rule when the third entry is replaced,
\[
                 (d_1,d_2,d_3)\longmapsto
                       (d_1,d_1+d_2,d_1+d_3),
\]
with a permutation for a different coordinate.

\paragraph{Two weights with a strict triangle inequality.}
Use the primary weight \(\phi=(\alpha,1)\), and let \(d_i>0\)
denote the final weights of \(G_i\) for this choice. Choose a
second weight
\[
 \psi=\begin{cases}
       (\alpha,1-\zeta),&\alpha<1,\quad 0<\zeta<1-\alpha,\\
       (1-\zeta,1),&\alpha=1,\quad 0<\zeta<1 .
      \end{cases}
\]
Write the secondary weights of the roots as
\(d_i'=d_i(1-\zeta\theta_i)\). At any inverse step the fraction
\(\theta_i\) for an unchanged pair is unchanged. For each of the
other two pairs it becomes the weighted mean of two old fractions,
with strictly positive primary weights as coefficients.

If \(\alpha<1\), the initial fractions at the terminal triple
are \(1/(1+\alpha),1/(1+\alpha),1\), so the final three lie in
\([1/(1+\alpha),1]\) and satisfy strict triangle inequalities.
If \(\alpha=1\), the terminal fractions are \(1/2,1/2,0\)
in the pair order \(AB,AC,BC\). The first inverse replacement is
at \(B\) or \(C\), by our choice of labels. It gives the multiset
\(\{1/2,1/2,1/4\}\). Thereafter all fractions stay in
\([1/4,1/2]\), with \(1/4\) occurring at most once, since each
updated fraction averages two distinct positions with positive
weights. Again the strict triangle inequalities hold. In either
case there is a fixed \(\tau_0>0\) such that
\[
            \zeta(\theta_j+\theta_k-\theta_i)\ge2\tau_0
            \qquad(\{i,j,k\}=\{1,2,3\}).
\]

\paragraph{Four components and one projection.}
Work initially with the formal basis \(1,f_1,f_2,f_3\) over
\(\mathcal R\), using
\[
 \begin{gathered}
 f_1^2=ab,\qquad f_2^2=ac,\qquad f_3^2=bc,\\
 f_1 f_2=a f_3,\qquad f_1 f_3=b f_2,\qquad f_2 f_3=c f_1 .
 \end{gathered}
\]
These multiplication rules are associative, for example by using
the indicated even monomials in three formal square roots of
\(a,b,c\). At positive specializations choose the positive roots
and the four sign patterns with sign product one. The coefficient
of a basis element in any product, multiplied by its positive
value, is the average of the four evaluations weighted by its
respective sign. In particular the three signs cannot be chosen
independently.

For a large integer \(m\), set \(k_i=\lfloor m/(2d_i)\rfloor\)
and form
\[
                U_m=\prod_{i=1}^3(G_i-f_i)^{k_i}.
\]
It is invertible in this algebra, since
\((G_i-f_i)(G_i+f_i)=n\) for each \(i\).
At a positive specialization of primary weight, the positive
evaluation of \(U_m\) has weight \(-3m/2+O(1)\), by this same
identity. Each of the other evaluations has weight \(m/2+O(1)\).
Indeed exactly two signs change. For the secondary weight, if
the unchanged sign is at \(i\), the weight is
\[
 -k_i d_i'+k_j d_j'+k_k d_k'
     =\tfrac m2\bigl(1-\zeta(\theta_j+\theta_k-\theta_i)\bigr)+O(1)
     \le (1/2-\tau_0)m+O(1).
\]
The positive evaluation has negative weight linear in \(m\), so
it satisfies this upper bound as well after decreasing \(\tau_0\)
if necessary.

Put \(f_0=1\) and take a variable element \(V=\sum_{i=0}^3 V_i f_i\)
with \(V_i\) supported on the basis elements of primary weight
at most \((1/2-\kappa)m\), where \(\kappa>0\) will be small.
This bound applies also in the secondary weight since both
coordinates have only decreased or stayed the same. The four
evaluations of \(V\) have weight at most
\((1/2-\kappa)m+O(1)\) in either specialization. Consider the
linear map
\[
                        V\longmapsto [f_3](U_m V)
\]
to the \(f_3\)-coefficient in \(\mathcal R\).
By the averaging formula and the generic specialization criterion,
its image is supported in primary weight at most \(m+O(1)\) and
secondary weight at most \((1-\tau_0)m+O(1)\).
Dividing by the specialized \(f_3\) in the averaging formula
only decreases the weight.

The number of basis elements of primary weight at most \(M\)
is \(M^2/\alpha+O(M+1)\), by counting the two triangles for
\(e=0,1\). The image bound omits a fixed positive fraction of
this area at \(M=m\). Indeed one coordinate of \(\psi\) agrees
with the corresponding coordinate of \(\phi\). Near the intercept
on that axis a smaller triangle of positive area is cut out by
the secondary bound. More explicitly, on the line segment of that
axis with primary weight strictly between \(1-\tau_0/2\) and
\(1-\tau_0/4\) in the rescaled coordinates \((i/m,j/m)\), the
secondary weight is greater than \(1-\tau_0\). A fixed open region
inside the primary triangle has this property as well.
The image therefore has dimension at most
\((1/\alpha-\gamma)m^2+O(m)\) for some \(\gamma>0\).
There are \(4(1/2-\kappa)^2m^2/\alpha+O(m)\) unknowns, so choosing
\(\kappa>0\) small gives a positive fractional surplus.

In the basis used above, after multiplying by a common denominator,
the equations of this projection have integer entries of size
\(\exp(O(m))\). In fact each multiplication by \(G_i-f_i\)
uses a fixed matrix of fixed rational polynomials in \(A,B,T\).
Reducing powers of \(T\) uses only \(T^2=AB+u\), so multiplication
by a fixed matrix increases the coefficient norm and common
denominator by at most fixed factors. There are \(O(m)\)
multiplications. The integer box argument in Section 10 gives nonzero \(V\) with integral coefficients bounded
by \(\exp(O(m))\) and with vanishing projection.
By invertibility of \(U_m\) its product with \(V\) is nonzero.
Clearing a common denominator of size \(\exp(O(m))\), we have
obtained
\[
                 \mathcal F=P_0+P_1f_1+P_2f_2,\qquad
                 P_i\in\mathbb Z[A,T,B],
\]
where the degrees and logarithmic coefficient norms are \(O(m)\).

\paragraph{Bounds at the integer point.}
On a polydisc
\[
 |A-A_0|\le c_0 A_0,\qquad |T-T_0|\le c_0 T_0
\]
with a sufficiently small fixed \(c_0>0\), the recovered entries
and roots have the same size exponents as at the center, uniformly.
Here and below the size parameter is \(H\).
Indeed \(B=(T^2-u)/A\) has relative variation \(O(c_0)\), and
the positive presentation gives the same property for the terminal
\(C\) and pair roots. At each inverse step the two dominant terms
in the recovered entry are positive at the center and the other
terms are of smaller order. The recovered roots are sums of
positive terms at the center. Induction over the fixed number of
steps therefore gives relative variations \(O(c_0)\), with constants
depending on that number. This argument also covers \(\alpha=1\)
when the ratios of the terminal entries can vary by subpowers of \(H\).
Use the analytic branches \(f_i=G_i(1-n/G_i^2)^{1/2}\) near
\(G_i\) for \(i=1,2,3\). They take the positive values at the center,
and the formal product rules hold on the polydisc by continuation.

Since \(|G_i|=H^{d_i+o(1)}\), we have
\(|G_i-f_i|=H^{-d_i+o(1)}\) and
\(|G_i+f_i|=H^{d_i+o(1)}\). Thus the bounds proved for the primary
weight and the four sign patterns yield, on this polydisc,
\[
 |\mathcal F|\le H^{-(1+\kappa)m+o(m)},\qquad
 |P_i f_i|\le H^{(1-\kappa)m+o(m)}\quad(0\le i\le2).
\]
For the individual terms we used the signed averages. The fixed
exponential factors in the coefficient and denominator bounds
are absorbed in \(H^{o(m)}\).

\paragraph{Common factors.}
We remove common factors inside the coefficient ring. Put \(g=T^2-u\). For an integral Laurent polynomial
\(P=\sum_j e_j(T)A^j\) define
\[
               v_g(P)=\min_j\{j+\operatorname{ord}_g e_j\}.
\]
It is additive on products, by substituting \(A=gZ\) and using
the coefficient valuation at the irreducible polynomial \(g\).
The condition \(v_g(P)\ge0\) is equivalent to membership in
\(\mathbb Z[A,T,B]\), since \(g\) is monic.
Take the common factor of the nonzero \(P_i\) in
\(\mathbb Z[T,A,A^{-1}]\) and normalize it by a power of \(A\)
to have valuation zero. Both this factor \(D\) and the quotients
\(P_i/D\) belong to \(\mathbb Z[A,T,B]\).
Their degrees, absolute Laurent exponents and logarithmic coefficient
norms remain \(O(m)\), by the factor estimate of Section 11 after
clearing Laurent powers. The normalization shifts exponents by
\(O(m)\), since the orders in \(g\) are bounded by the \(T\)-degrees.

On the polydisc with half the radii, division by \(D\) costs only
\(\exp(O(m))\) in the two displayed estimates. Indeed \(D\)
has a monomial \(T^iA^j\) with \(T_0^i A_0^j\ge1\).
If all \(j<0\), use \(g^{-j}\mid e_j\), its highest \(T\)-power
and \(T_0^2\ge A_0\). Otherwise any term with \(j\ge0\) works.
On the product of circles of radii \(c_0T_0/4,c_0A_0/4\)
centered at any point in the smaller polydisc, the mean of
\(\log|D|\) is at least \(-O(m)\). To see this clear a Laurent
power \(A^N\), \(N=O(m)\). In the coordinates \(T/T_0,A/A_0\),
the coefficient norm of \(A^N D\) is at least \(A_0^N\).
Translation and scaling to the two unit circles lower this by
at most \(\exp(O(m))\), since the inverse affine changes have
bounded coefficients. Apply the two-variable circle estimate of
Section 11 and subtract the mean of \(N\log|A|\).
The submean inequality for the analytic quotients now proves the
assertion. Replace \(P_i\) and \(\mathcal F\) by their quotients,
retaining the same notation and bounds.

\paragraph{The contradiction.}
At the point put
\[
 X_0=\sqrt{ad+n},\qquad X_1=a\sqrt{bd+n},\qquad X_2=a\sqrt{cd+n}.
\]
We have \(X_i=X_0 f_i(T_0,A_0)+O(H^{O(1)}/X_0)\)
by rationalization, since the finite inverse substitutions give
\(a,b,c\le H^{O(1)}\). Theorem 7 gives
\(\lambda=\log_H X_0\to\infty\), as \(H\) is a positive power
of \(abc\) up to subpower factors. Choose \(m=\lfloor\lambda\rfloor\).

The Taylor coefficients of total order \(j\) of the three functions
\(P_i f_i/f_i(T_0,A_0)\) at the point are rational and have a
common denominator at most \(H^{O(j)}\). Indeed the series for
\(B\) has an integral constant term and denominators dividing
\(A_0^j\) through order \(j\), by expanding
\[
 \frac{(T_0+Z)^2-u}{A_0+Y}
        =B_0+\frac{2T_0Z+Z^2-B_0Y}{A_0+Y}.
\]
The same applies to the \(P_i\) regardless of their degrees.
For the normalized radicals use the fixed rational polynomials
\(G_i^2-n\), with integral values \(ab,ac\) at the point for
\(i=1,2\), and the binomial theorem. Positive orders in their
series have only the fixed additional rational denominators of
those polynomials, and a common power \(j\) of \(4ab\,ac\)
and those fixed denominators suffices after the binomial expansion.

By Cauchy's estimates, taking the scalar product of each Taylor
row with \((X_0,X_1,X_2)\) gives a rational of absolute value at most
\[
 \exp(O(j))\left(
 H^{\lambda-(1+\kappa)m+o(m)}
      +H^{(1-\kappa)m-\lambda+o(m)}\right).
\]
For sufficiently small fixed \(\epsilon>0\) the denominator times
this bound tends to zero whenever \(j\le\epsilon m\).
Thus the products vanish and
\[
 \operatorname{ord}_{(T_0,A_0)}
 \sum_{i=0}^2\eta_i P_i f_i\ \ge\epsilon m,\qquad
 \eta_i=\frac{X_i}{X_0 f_i(T_0,A_0)}
                 =1+O(H^{-2\lambda+O(1)}).
\]

We apply Lemma 10. Clear the common Laurent
power of \(A\) with the smallest shift making the \(P_i\) polynomials.
They now have no common nonconstant factor, and this multiplication
does not change the order at the point. The rational functions
\(1,G_1^2-n,G_2^2-n\) are fixed, positive and defined there.
The ratios of their values are nonsquares over \(\mathbb Q\),
since none of \(ab,ac,bc\) can be a square for large \(H\).
Each differs by the fixed nonzero integer \(n\) from a square.

Their pairwise ratios are also nonsquares in \(\mathbb C(T,A)\).
Here are details to exclude an issue with the field of constants.
If such a ratio were a square over \(\mathbb C(T,A)\), unique
factorization would make it \(q R^2\) for \(q\in\mathbb Q^\times\)
and \(R\in\mathbb Q(T,A)\). Indeed each irreducible rational
polynomial is squarefree in characteristic zero after extension of
constants, and distinct irreducibles have no common component there.
Alternatively apply this observation first to polynomials in \(T\)
over \(\mathbb Q(A)\), using coprimality with their derivatives
over \(\mathbb C(A)\), and then to rational functions in \(A\).
Choose positive rational \(\rho,\tau\) that avoid the zeros of the
highest homogeneous parts of the numerator and denominator of \(R\).
Substitute \(T=\rho Z,\ A=\tau Z\) and let \(Z\to+\infty\).
All \(G_i\) have positive degree and positive rational leading
coefficient under this substitution, by the positive inverse formulas
with terminal entries of degree one. The leading coefficient of
the ratio is therefore a rational square. The same is true of
\(R^2\), forcing \(q\) to be a rational square. This contradicts
the nonsquare values at the integer point. A rational square root
in reduced form would be defined there since its squared denominator
divides any polynomial denominator of the ratio.

Finally \(T_0=H^{(1+\alpha)/2+o(1)}\), so
\(|\eta_i-1|\le T_0^{-\epsilon' m}\) for some fixed
\(\epsilon'>0\). All hypotheses of Lemma 10 are satisfied.
It contradicts the order just obtained, proving the theorem.
\end{proof}

\section{Elimination of the persistent case}
\label{sec:persisttotal}

\begin{theorem}\label{thm:persisttotal}
The second alternative
of Section 16 is impossible. In other words, no sequence of
distinct quadruples can have a limiting direction on which the strict
subtractions continue indefinitely.
\end{theorem}

We first give the multiplicity estimate used in the proof.
\begin{lemma}\label{lem:threeweight}
Let \(H\to\infty\), and let \(P=(P_1,P_2,P_3)\) be positive
integer points with \(\log_H P_i\to w_i\), where the \(w_i\)
are positive and linearly independent over \(\mathbb Q\).
If \(m\to\infty\) and nonzero integer polynomials \(W\) in
three variables have degree and logarithmic coefficient norm
\(O(m)\), then \(\operatorname{ord}_{P}W=o(m)\).
The norm is the sum of absolute coefficients.
\end{lemma}

\begin{proof}
A polynomial of bounded degree and bounded norm cannot vanish at
these points for large \(H\), since the weights of the finitely many
possible monomials are distinct. Suppose the order is at least
\(\epsilon m\) along a subsequence. By the factor argument of
Lemma 9, some primitive irreducible factor
\(F\) of order \(h\ge1\) has \(\deg F+\log\|F\|=O(h)\).
The factor estimate extends to three variables by one more
application of the same circle-mean bound on coefficients.
Thus \(h\to\infty\) after passage to a subsequence.

Take a variable \(Z\) of degree \(d\ge h/3\) in \(F\) and put
\(l=\lfloor h/3\rfloor\). The nonzero polynomial
\(\operatorname{Res}_{Z}(F,F_Z)\) in the two other variables has
degree and logarithmic norm \(O(h^2)\), by the Sylvester determinant.
At the projected point its order is at least \(l(l-1)\).
Indeed translate the point to zero. The rows from \(Z^j F\) and
\(Z^j F_Z\) have orders in column \(i\) at least
\(l+j-i\) and \(l-1+j-i\), respectively.
The first \(2l-1\) columns in a determinant term use distinct rows.
The sum of the \(2l-1\) smallest row weights before subtracting
the column indices, less \(0+\cdots+(2l-2)\), is \(l(l-1)\).
All other columns contribute nonnegative orders.
Lemma 9, with parameter \(h^2\), now produces a bounded-degree,
bounded-norm relation on the two projected coordinates. This is
impossible by independence of their weights.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:persisttotal}]
Suppose such a sequence exists. The three limiting proportions are
positive and linearly independent over \(\mathbb Q\) by Sections
15 and 16. All three labels occur infinitely
often in the subtraction sequence. We take a sufficiently long
but fixed initial segment. The entries at its end will be denoted by
\(A,B,C\), which we also use as independent variables. We will
construct small linear forms for the original square roots, using
polynomials in these later entries and their three pair roots.

\paragraph{Choice of the initial segment.}
Let \(M_i\) be the identity with row \(i\) replaced by \((1,1,1)\)
as in Section 14. For a segment \(i_1,\ldots,i_N\) set
\[
 M=M_{i_1}\cdots M_{i_N},\qquad
 p_j=\sum_i M_{ij}.
\]
Thus \(M\) sends the current limiting proportions back to the
original ones. Write \(y\) for the original vector normalized
to have sum one. For each column we have
\[
                      M_{ij}/p_j\longrightarrow y_i
                      \qquad(N\to\infty).
\]
Here is a direct proof. Appending a letter \(i\) adds column \(i\)
to each other column. Their sums retain the triangle inequalities,
and the last letter indexes a smallest sum. At a change of letter,
the new chosen column has sum at least half the largest sum, by the
triangle inequalities. Consequently the three new normalized columns
are convex combinations with at least \(1/3\) of their mass on the
chosen normalized column. The diameter of their convex hull contracts
by a factor at most \(2/3\) at each change and never increases.
Every such convex hull contains \(y\), proving the convergence.
Just after each change of letter we also have
\(\max p_j\le3\min p_j\).

Let \(x=(x_1,x_2,x_3)\) be the current proportions rescaled so
that the minimum of the three pairwise sums is one, and put
\[
 w_j=\sum_{i\ne j}x_i,\qquad
 \mathcal L(q)_j=\sum_i q_i-2q_j
\]
for a three-vector \(q\). Thus
\(w\cdot\mathcal L(q)=2x\cdot q\).
The size parameter \(H\) is chosen so that the three entries are
\(H^{2x_1+o(1)},H^{2x_2+o(1)},H^{2x_3+o(1)}\).
For instance take the square root of the product of the two entries
of smallest limiting proportions. These exponents remain linearly
independent over \(\mathbb Q\), since the operations were invertible.
For \((i,j)=(1,2),(1,3),(2,3)\), indexed by \(\nu=1,2,3\) in
that order, define
\[
 q_\nu=(M_{i,*}+M_{j,*})/2,\qquad
 v_\nu=\mathcal L(q_\nu),\qquad d_\nu=w\cdot v_\nu>0,\qquad
 l=\frac{\mathcal L(p)}{2p\cdot x}.
\]
Here \(M_{i,*}\) denotes a row. The triangle inequalities give
\(l_j\ge0\), and \(w\cdot l=1\).
We choose \(N\) just after a change, sufficiently large that
\begin{equation}\label{eq:persist-close}
      \sum_j w_j\big|v_{\nu,j}/d_\nu-l_j\big|<10^{-3}
                        \qquad(\nu=1,2,3).
\end{equation}
Indeed, componentwise \(q_{\nu,j}=((y_i+y_{i'})/2+o(1))p_j\)
for the corresponding pair \(i,i'\), all leading constants positive.
Errors \(o(\max p_j)\) in \(\mathcal L(q_\nu)\), when summed
with weights \(w_j\) and divided by \(p\cdot x\), are \(o(1)\),
since \(\sum w_j=2\sum x_j\) and the sums \(p_j\) are comparable.
This proves \eqref{eq:persist-close} even when the rescaling
of the current proportions varies with \(N\).
For a direct estimate put \(q_\nu=\lambda p+e\) with
\(\lambda=(y_i+y_{i'})/2>0\) and \(|e_j|\le\eta p_j\),
\(\eta\to0\). Then
\(\sum_j w_j|\mathcal L(e)_j|\le 2\eta(\sum p_j)(\sum x_j)
\le18\eta\,p\cdot x\). Moreover \(d_\nu\ge2(\lambda-\eta)p\cdot x\).
Normalizing gives an upper bound \(10\eta/(\lambda-\eta)\)
for the left side of \eqref{eq:persist-close}.
We require also that all labels occur within this segment.
From now on \(N\) and the segment are fixed. Constants may depend on
them, and limits are taken along the sequence of quadruples.

\paragraph{The coefficient ring and the inverse formulas.}
For the fixed nonzero integer twists \(u,v,w_0\) at this stage put
\[
 R^2=BC+w_0,\qquad S^2=AC+v,\qquad T^2=AB+u,\qquad
 \mathcal R=\mathbb Q[A,B,C,R,S,T].
\]
The three square classes are independent even over
\(\mathbb C(A,B,C)\), by the three distinct irreducible factors.
A basis of \(\mathcal R\) over \(\mathbb Q\) is therefore
\[
     A^{b_1}B^{b_2}C^{b_3}R^{e_1}S^{e_2}T^{e_3},
       \qquad b_i\ge0,\quad e_i\in\{0,1\}.
\]
At actual points all roots are taken positive.
The original entries \(a,b,c\) and roots
\(G_1=\sqrt{ab+n}, G_2=\sqrt{ac+n}, G_3=\sqrt{bc+n}\)
are fixed elements of this ring. We recall the formulas.
If a subtraction at the third entry of a triple \(D,E,F\)
with twists \(U,V,W\) on \(DE,DF,EF\) gives \(D,E,K\), write
\(r_0,s_0,t_0\) for the three previous roots in that order.
The new roots on \(DK,EK\) have signs fixed by
\[
 S_0=\operatorname{sgn}(U)(r_0s_0-Dt_0),\qquad
 J_0=\operatorname{sgn}(U)(r_0t_0-Es_0).
\]
Indeed \((r_0s_0)^2-(Dt_0)^2\sim UDF\), and similarly for the
second root, since the replaced coordinate was strictly largest.
They have twists \(UV,UW\). The inverse formulas are
\[
 \begin{aligned}
 s_0&=(r_0 S_0+D J_0)/|U|,& t_0&=(E S_0+r_0 J_0)/|U|,\\
 F&=(2DEK+UV E+UW D+UK+2r_0 S_0 J_0)/U^2 .
 \end{aligned}
\]
Direct substitution verifies the square identities and recovers
\(S_0,J_0\) by the forward formulas. One then recovers \(K\)
from \(D K=S_0^2-UV\). Thus the substitutions are birational.
In particular
\[
 \mathbb C(A,B,C,R,S,T)=\mathbb C(a,b,c,G_1,G_2,G_3)=:\mathcal K,
\]
and \(a,b,c\) are algebraically independent. Over this field
the classes of \(ab,ac\) are independent. In fact over
\(\mathbb C(a,b,c)\) the classes of \(ab,ac,ab+n,ac+n,bc+n\)
are independent by their prime factors. Adjoining the last
three square roots therefore leaves the first two independent.
This uses the elementary multiquadratic degree rule, which follows
by induction since the square of \(u+v\sqrt{g}\) in the ground
field requires \(uv=0\) for a nonsquare \(g\).

Use \(f_0=1,\ f_1=\sqrt{ab},\ f_2=\sqrt{ac},\ f_3=\sqrt{bc}\),
with signs chosen so \(f_1 f_2=a f_3\). These four functions
give a basis over \(\mathcal K\) of the extension that they
generate. The free \(\mathcal R\)-module on them is a ring, since
\(f_1 f_3=b f_2,\ f_2 f_3=c f_1\) and their squares lie in
\(\mathcal R\). Its four evaluations over any chosen branch of the
coefficient ring correspond to the sign patterns of product one.
At the actual point we use the positive sign pattern as primary.

\paragraph{Laurent expansions and weights.}
Use formal coordinates
\[
 X=\sqrt{BC},\quad Y=\sqrt{AC},\quad Z=\sqrt{AB},\qquad
              A=YZ/X,\quad B=XZ/Y,\quad C=XY/Z .
\]
They have weights \(w_1,w_2,w_3\) respectively. The exponent vector
attached to the displayed basis monomial of \(\mathcal R\) is
\(\mathcal L(\mathbf b)+e\), where \(\mathbf b=(b_1,b_2,b_3)\).
It is the leading exponent in the expansion using
\[
 R=X(1+w_0/X^2)^{1/2},\quad S=Y(1+v/Y^2)^{1/2},\quad
 T=Z(1+u/Z^2)^{1/2}.
\]
Every other term is obtained by coordinatewise decreases.
These expansions also apply to the \(G_\nu,f_\nu\) with leading
exponents \(v_\nu\), which are nonnegative integer vectors.
Here is the verification. Initially each pair product has leading
exponent twice a coordinate vector. On recovering a previous
entry, its two product terms \(2DEK\) and \(2r_0 S_0 J_0\)
have equal positive leading monomials. Each single-entry term
relative to this product introduces the reciprocal of a leading
pair product. Each new leading pair product is a positive constant
times a product of two old leading pair products or is unchanged.
Both terms in each recovered root have equal positive leading
monomials. Consequently all lower terms give only coordinatewise
decreases, and the leading exponents of entries evolve by the
row-sum rule defining \(M\). Those of the pair roots are half the
corresponding sums, namely \(v_\nu\). Finally use
\(f_\nu=G_\nu(1-n/G_\nu^2)^{1/2}\). These expansions have rational
coefficients and give the positive values at our point. In this
calculation the basis elements are kept separate. Their leading
exponents need not be distinct across the eight choices of \(e\),
which is why the next estimate uses all eight signs. In
particular each \(G_\nu\) and \(f_\nu\) has weight \(d_\nu\).

\paragraph{A second estimate, on the three axes.}
To bound a projection in \(\mathcal R\) we must also control the
degrees when just one of \(X,Y,Z\) tends to infinity, allowing
\emph{all} signs of \(R,S,T\). We show in this calculation that
\(G_\nu\) has degree \(v_{\nu,j}>0\) on axis \(j\), with
\[
                         G_1G_2G_3\sim abc.
\]
Degrees here mean leading powers of the one large coordinate,
with the other two held at generic nonzero complex constants.
Equivalently one can work with Laurent series in the reciprocal
coordinate and independent transcendental values for the other two.

Take \(X\) large. Initially the degrees of the entries are
\((-1,1,1)\). The pair roots \(S,T\) have algebraically independent
finite limiting values over \(\mathbb Q\) for generic constants,
and \(A R\) tends to one of the two roots
of \((S^2-v)(T^2-u)\). Until \(A\) is replaced, this pattern
persists. Indeed replacing \(B\) leaves \(S\) fixed and replaces
\(T\), up to a nonzero constant multiplier, by \(ST+AR\).
The limiting value of this sum is nonconstant as a function of
the old \(T\) over \(\overline{\mathbb Q(S)}\), since squaring
an asserted constant minus \(ST\) would give \(S^2=S^2-v\)
by comparison of the quadratic terms. Thus the two limits remain
independent, \(B\) still has degree one by its pair identity
with \(A\), and the same argument applies when \(C\) is replaced.
The twists used here are those at the current stage and are
always nonzero.

When \(A\) is first replaced, the two new roots, up to the same
nonzero multiplier, are \(RT+BS\) and \(CT+RS\).
Both have degree one. Cancellation would require \(CT^2\sim BS^2\),
contradicting independence of the limiting \(S,T\) since
\(AC=S^2-v,\ AB=T^2-u\) at this stage.
Their ratio is asymptotic to \(B/R\), as is seen from
\[
 (RT+BS)-(B/R)(CT+RS)=T(R^2-BC)/R,
\]
of degree \(-1\). If the two new roots on the pairs with \(B,C\)
are \(s',t'\) respectively, this gives
\(R s't'\sim B(t')^2\sim BC A'\), where \(A'\) is the new entry.
Consequently the new entry has degree one and the product of
the three roots is asymptotic to the product of the three entries.
All subsequent entries have positive degree. At each subsequent
inverse step the product asymptotic ensures that the two leading
terms add in the entry and both roots, and it persists thereafter.
For example \(r_0 S_0 J_0\sim DEK\) implies
\(r_0 S_0\sim D J_0\) and \(r_0 J_0\sim E S_0\), giving the
assertion by the inverse formulas. The degrees at every step
therefore follow the same row-sum rule, including the initial
steps with one negative degree. The final root degrees are
\(v_{\nu,1}\). The other axes follow by relabeling, and the
chosen segment contains all three labels as required.

A bound by degree \(b_j'\) on an axis for all choices of signs of
\(R,S,T\) implies that every basis monomial occurring in the
element of \(\mathcal R\) has exponent at that coordinate at most
\(b_j'\). In fact average over the eight signs with the indicated
character to isolate each fixed \(e\). After extracting the
root factors the remaining polynomial in \(A,B,C\) is Laurent in
\(X,Y,Z\) with distinct monomials, since \(\mathcal L\) is
invertible. The generic choices of the other coordinates prevent
accidental cancellation at the highest power.

\paragraph{Counting basis elements in a box.}
For a positive three-vector \(b'\) let \(\mathcal B_m(b')\)
be the span of the basis elements whose attached exponent vectors
are at most \(mb'\) coordinatewise. We claim
\[
 \dim\mathcal B_m(b')=m^3 V(b')+O(m^2),\qquad
 V(b')=(I-J)(J+D)^2+\tfrac23(J+D)^3-\tfrac43D^3,
\]
where \(I\ge J\ge D\) are the coordinates of \(b'\) in decreasing
order. Bounded translations of the three faces change the count
by \(O(m^2)\).
Indeed, \(\mathcal L\) has determinant of modulus four, and
\(\mathcal L(\mathbb R_{\ge0}^3)\) consists of the vectors with
all pair sums nonnegative. For each of the eight choices of \(e\),
we count the points of a translated lattice of covolume four in
this cone, translated by \(e\), cut off by the three upper faces.
Translation by a fixed vector costs at most \(O(m^2)\) boundary
points by comparing fundamental parallelepipeds along the faces.
Thus \(V\) equals \emph{twice} the volume of the intersection of
the cone with the three bounds \(I,J,D\).
At third coordinate \(z\) between \(-J\) and \(D\) the section has
area \((I+z)(J+z)-2\max(0,z)^2\), by cutting the triangle where
the first two coordinates have negative sum. Integration proves
the formula.

For a prescribed positive \(B\) the exact maximum is
\begin{equation}\label{eq:persist-max}
 \max_{b'\ge0,\ w\cdot b'=B}6w_1w_2w_3 V(b')=\mathcal C B^3,
       \qquad \mathcal C\ge8/9.
\end{equation}
To see this order \(w\) increasingly as \(1,\theta,\mu\)
and write \(\alpha=1+\theta-\mu\), with \(0<\alpha\le1\)
by the strict triangle inequalities.
By rearrangement, ordering the bounds oppositely minimizes the dot
product for given \(V\), and one can scale back to the required
dot product. Set \(k=J+D\), \(r'=I-J\). Then
\[
 B=r'+(1+\theta)k-\alpha D,\qquad
 V=B k^2-(\theta+1/3)k^3+\alpha Dk^2-\tfrac43D^3 .
\]
For fixed \(k\) maximize the last two terms at
\(D=\sqrt{\alpha}\,k/2\), then maximize in \(k\) at
\(k=2B/(1+3\theta-\alpha^{3/2})\).
These choices give \(r'=(\theta-1)k/2\ge0\), so are feasible
with all three bounds positive. We obtain
\[
 \mathcal C=\frac{8\theta\mu}{(1+3\theta-\alpha^{3/2})^2}.
\]
Putting \(s=\sqrt{\alpha}\), the difference
\(9\theta\mu-(1+3\theta-\alpha^{3/2})^2\) equals
\((1-s)^2(3\theta(1+2s)-(1+s+s^2)^2)\ge0\), since
\(1+s+s^2\le1+2s\le3\). This proves \eqref{eq:persist-max}.

\paragraph{The four evaluations and the projection.}
Choose \(b'\) attaining the maximum in \eqref{eq:persist-max}
with \(w\cdot b'=1.2\). Put
\[
 h=0.4,\qquad k_\nu=\lfloor hm/d_\nu\rfloor,\qquad
 U_m=\prod_{\nu=1}^3(G_\nu-f_\nu)^{k_\nu},\qquad
 V_m=\sum_{\nu=0}^3 P_\nu f_\nu,\quad P_\nu\in\mathcal B_m(b').
\]
Here \(m\) tends to infinity and we use independent unknown rational
coefficients in the four \(P_\nu\). The element \(U_m\) is invertible
since \((G_\nu-f_\nu)(G_\nu+f_\nu)=n\).
Require the coefficient of \(f_3\) in \(U_mV_m\) to be zero.
We next bound the dimension of this projection in \(\mathcal R\).

On axis \(j\) use the reference choices \(f_\nu\sim G_\nu\),
which are consistent since \(G_1G_2G_3\sim abc\), as proved above.
Indeed taking \(f_1\sim G_1,\ f_2\sim G_2\) determines
\(f_3=f_1 f_2/a\sim G_3\). On this evaluation
\(G_\nu-f_\nu\) has degree \(-v_{\nu,j}\), by the norm identity.
For the opposite sign its degree is \(v_{\nu,j}\).
There are precisely four evaluation choices. At the reference choice
the degree of \(U_m\) is negative for large \(m\). At each of the
other three it is
\[
                 -k_i v_{i,j}+k_{i'} v_{i',j}+k_{i''}v_{i'',j}
               \qquad(\{i,i',i''\}=\{1,2,3\}).
\]
Thus every evaluation has degree at most
\[
   m(h l_j+\delta_j)+O(1),\qquad
   \delta_j=h\sum_{\nu=1}^3|v_{\nu,j}/d_\nu-l_j|,
           \qquad w\cdot\delta<0.01
\]
by \eqref{eq:persist-close}. The degree of each evaluation
of \(V_m\) is at most \(mb'_j+O(1)\).
Averaging the four products with the sign of \(f_3\) extracts
the desired coefficient times the reference value of \(f_3\).
Division by this value costs at most a fixed shift of degrees.
This works for all eight signs of \(R,S,T\).
The axis estimate therefore places the projection inside the box
with bounds \(m(b'+hl+\delta)+O(1)\). Hence its vanishing costs
at most
\[
            \frac{\mathcal C(1.61)^3}{6w_1w_2w_3}m^3+O(m^2)
\]
rational linear equations by \eqref{eq:persist-max}.

\paragraph{The four Laurent conditions.}
In the three-variable Laurent expansions where \(R\sim X\),
\(S\sim Y\), \(T\sim Z\), impose the following further conditions
on \(V_m\), independently counting the equations even if some
are redundant. At the positive evaluation \(f_\nu\sim G_\nu\)
cancel all terms of weight greater than \(0.19m\). At each other
evaluation cancel all terms of weight greater than \(0.59m\).
Each expansion has coordinatewise upper bounds \(mb'+O(1)\)
on its exponents by the proved support property.
The number of integer positions with these bounds and weight greater
than \(um\), for \(u=0.19\) or \(0.59\), is at most
\[
             \frac{(1.2-u)^3}{6w_1w_2w_3}m^3+O(m^2).
\]
Indeed subtract each exponent from its upper bound and count the
lattice points in the resulting simplex. The number of unknowns
less the total number of equations from the projection and all
four expansions is at least
\[
 \frac{m^3}{6w_1w_2w_3}
 \left(\mathcal C\bigl(4(1.2)^3-(1.61)^3\bigr)
          -(1.01)^3-3(0.61)^3\right)+O(m^2).
\]
The coefficient in parentheses is at least
\(1627139/2250000>0.7\) by
\(\mathcal C\ge8/9\). We have a fixed positive fractional surplus.

These rational equations have integer coefficients of size
\(\exp(O(m))\) after clearing denominators. For the projection,
multiplication by each \(G_\nu-f_\nu\) uses a fixed matrix
of polynomials over \(\mathcal R\). Reduction in the three
quadratic equations for \(R,S,T\) and multiplication by any
fixed basis expression cost at most a fixed factor in coefficient
norm and denominator per step. There are \(O(m)\) steps.
For the Laurent conditions, each basis element has ordinary degree
\(O(m)\), since the box intersected with the cone of nonnegative
pair sums is bounded after scaling by \(1/m\). The weight is
at most \(1.2m+O(1)\) and each coordinate weight is at least one.
Thus expansion orders \(O(m)\) suffice. Inverse substitutions and
the normalized series for the \(f_\nu\) involve just a fixed number
of polynomial, reciprocal and binomial expansions with rational
coefficients. The lower terms, after factoring out leading monomials,
are power series in \(X^{-1},Y^{-1},Z^{-1}\). Through total order
\(j\) the coefficients have common denominator dividing a fixed
integer to power \(O(j+1)\), and numerators of size
\(\exp(O(j+1))\). This follows by adding orders in products
and expanding geometric series and the square root series,
whose denominators divide the corresponding powers of four.
For products of \(O(m)\) factors use the same bounds with
\(j+m\) in place of \(j+1\), by counting ordered distributions
of the total order.

The integer box argument of Section 10 now
gives a nonzero solution with integral coefficients of size
\(\exp(O(m))\). Invertibility of \(U_m\) and the independence of
the four basis elements imply that \(U_m V_m\) is nonzero.
Clearing a positive integer denominator \(D_m=\exp(O(m))\) we
obtain
\[
           \mathcal F=D_m U_m V_m=\sum_{i=0}^2 Q_i f_i,
               \qquad Q_i\in\mathbb Z[A,B,C,R,S,T]
\]
with degrees and logarithmic coefficient norms \(O(m)\) for
the nonzero coefficients.

\paragraph{Evaluation at the integer point.}
Denote the point \((A,B,C)\) by \(P\) when the same letters are
used for variables. On a complex polydisc about \(P\) of radii
half the respective coordinates, choose the branches of \(X,Y,Z\)
positive at \(P\). Their magnitudes are \(H^{w_j+o(1)}\) uniformly,
and the identities for \(A,B,C\) hold by continuation.
The three-variable expansions above converge uniformly there for
large \(H\), since after removing the leading monomials the fixed
power series are convergent near zero in the reciprocal coordinates.
In particular \(|G_\nu|,|f_\nu|=H^{d_\nu+o(1)}\).
The primary branch of \(V_m\) satisfies \(|V_m|\le H^{0.19m+o(m)}\),
and each other evaluation has magnitude at most \(H^{0.59m+o(m)}\).
To justify the cancellation after truncation, truncate the
expansion of each summand separately at total coordinate decrease
\(4m\). A term of decrease \(j>4m\) has weight at most
\(1.2m+O(1)-j\) since all \(w_i\ge1\). Hence such a term
cannot occur at any position subject to cancellation. The
cancellation equations are still exact for the sum of the truncated
expansions. All retained exponents have size \(O(m)\). There are
only polynomially many positions and the coefficients cost
\(\exp(O(m))\). Each remaining term has the asserted weight bound.
Before cancellation the tail at decrease \(j>4m\) is bounded
by \(\exp(O(m+j))H^{1.2m+o(m)-j/2}\), since the moduli of all
three coordinates are at least \(H^{1/2}\) eventually. This
geometric majorant sums to at most \(H^{-0.8m+o(m)}\).

On the primary evaluation \(|U_m|=H^{-1.2m+o(m)}\), since
\(|G_\nu-f_\nu|=H^{-d_\nu+o(1)}\) by the norm identity.
On each of the other three evaluations \(|U_m|=H^{0.4m+o(m)}\).
Averaging with the corresponding signs to recover the individual
terms therefore gives
\begin{equation}\label{eq:persist-small}
 |\mathcal F|\le H^{-1.01m+o(m)},\qquad
 |Q_i f_i|\le H^{0.99m+o(m)} \qquad(0\le i\le2)
\end{equation}
on the primary branch.

Take the original integer vector
\[
   (X_0,X_1,X_2)=(\sqrt{ad+n},a\sqrt{bd+n},a\sqrt{cd+n}).
\]
At \(P\), rationalization yields
\(X_i=X_0 f_i(P)+O(H^{O(1)}/X_0)\), since the three original
entries are bounded by fixed powers of \(H\).
Set \(\lambda=\log_H X_0\), which tends to infinity by Theorem 7. Choose \(m=\lfloor\lambda\rfloor\).

For a multi-index \(\gamma\) of total order \(j\), the Taylor row
\[
    C_{\gamma i}
       =\frac{\partial^\gamma(Q_i f_i)(P)}
                    {\gamma!\,f_i(P)} \qquad(0\le i\le2)
\]
is rational with a common denominator at most \(H^{O(j)}\).
In fact the constant terms of \(R,S,T\) are integers at the
point, and their series through order \(j\) have denominators
dividing the corresponding powers \(j\) of four times the square
of that integer root. For any polynomial with integer coefficients
in these six quantities, the common denominator for positive order
\(j\) can be taken as the product of those three multipliers to
power \(j\), independently of the polynomial degree, since
orders add. For \(f_i/f_i(P)\) use the fixed rational polynomials
\(G_i^2-n\) with integer values \(ab,ac\) at the point, and the
binomial series. These introduce only a fixed integer and the two
additional factors \(4ab,4ac\), to powers \(O(j)\). This proves
the estimate.

Cauchy's estimates in \eqref{eq:persist-small} give
\[
 \left|\sum_i C_{\gamma i} X_i\right|
 \le 2^{O(j)}\left(H^{\lambda-1.01m+o(m)}
                        + H^{0.99m-\lambda+o(m)}\right).
\]
After multiplication by the common denominator this tends to zero
for \(j\le\epsilon m\) with a sufficiently small fixed \(\epsilon>0\).
Thus the scalar products vanish exactly. In particular with constants
\(\eta_i=X_i/(X_0 f_i(P))\ne0\) we have
\[
         \operatorname{ord}_P\sum_i\eta_i Q_i f_i\ge\epsilon m .
\]

\paragraph{Contradiction by multiplicity.}
The active functions \(g_i=Q_i f_i\), meaning those with
\(Q_i\ne0\), are linearly independent over \(\mathcal K\) by
the square classes proved above. As in Lemma 10, take a nonzero determinant of mixed derivatives of these
functions with one column for each active function and rows of
orders at most two. To see the rank assertion, consider the row
spaces over meromorphic functions, starting at order zero. If
the dimension stops increasing before reaching full rank,
the space is stable under all three partial derivatives.
Choose a basis with an identity matrix in the pivot columns.
Every derivative of a basis row then vanishes, since it is in
the space and has zero pivot entries. This yields a constant
linear relation between the functions, a contradiction.
There are at most three columns, giving the order bound.

Replacing one column by the linear combination with coefficients
\(\eta_i\) changes the determinant by a nonzero constant factor.
It follows that the order of the determinant at \(P\) is at least
\(\epsilon m-2\). Return to the original determinant, using the replaced one
only to infer the order. Divide each column by \(f_i\) and clear fixed
denominators to obtain a nonzero element of \(\mathcal R\)
of at least this order. Indeed logarithmic derivatives of \(f_i\)
are obtained using the rational polynomials \(G_i^2-n\), and
derivatives of \(R,S,T\) require only powers of these roots
in denominators, besides rational constants. Only orders through
two occur, so fixed powers suffice. All factors used are nonzero
at \(P\). The degrees and logarithmic coefficient norms are
\(O(m)\), after clearing rational constants.
Multiply over all eight sign changes of \(R,S,T\).
Every conjugate of the cleared element is regular at the point,
so this gives a nonzero integer polynomial in \(A,B,C\), of order
at least \(\epsilon m-2\), with degree and logarithmic norm
\(O(m)\). This contradicts Lemma~\ref{lem:threeweight}, completing
the proof.
\end{proof}

\paragraph{Conclusion.}
Theorems~\ref{thm:tietotal} and~\ref{thm:persisttotal} exclude
both alternatives of Section 16. Thus the supposed infinite sequence
does not exist. This gives another proof of finiteness for each
fixed nonsquare \(n\), using Theorem 7 and no polynomial upper
bound for \(d\).

\plainsection{Lean 4 formalisation and verification}\label{sec:lean}

The accompanying project~\cite{Code} contains two derivations of the
main theorem in Lean~4~\cite{Lean} using mathlib~\cite{Mathlib}.
Both take \(n\in\mathbb Z\) and the sole hypothesis
\(\forall t\in\mathbb Z,\ t^2\ne n\). Each proves finiteness of the set
of increasing positive integer quadruples satisfying the six square
conditions on page~1. Each separately proves boundedness and eventual
constancy of the counting function.

\paragraph{Correspondence with the paper.}
Both files prove finiteness for \(d\le c^M\) first for natural
exponents and then for real exponents (\texttt{Dn.theorem\_seven}).
For a fixed triple the written proofs use Siegel's theorem. Lean
uses simultaneous approximation for the three square conditions,
which suffices for \texttt{Dn.finite\_bounded\_third}.

\paragraph{First proof.}
The first file proves \texttt{Dn.theorem\_eight} using squared
eigencomponents. It sums squares over four sign choices to force
vanishing and uses a degree estimate on a curve for the multiplicity
bound. The two sides of the contradiction appear in
\texttt{Dn.Box.vanishing} and \texttt{Dn.Box.sparse\_order}.

\paragraph{Second proof.}
The second file normalises logarithms by \(\log c\). In the
persistent case, a single monomial dominates. For a zero coordinate
or a finite tie, two auxiliary constructions give incompatible height
bounds for a polynomial relation.
In fact, \texttt{Dn.Second.finite\_obstruction} rules out the
hypothetical sequence without a restriction on its direction.
The second file shares auxiliary lemmas with the first but does
not invoke \texttt{Dn.theorem\_eight}. These changes replace the
particular constructions in Sections~15, 17 and~18.

\clearpage
\plainsection{Verification record and source files}
On 25 December 2026 I ran \texttt{bash verify.sh} on an Apple silicon
MacBook Pro with Lean~4.19.0 and mathlib~v4.19.0. The two modules have
overlapping names, so Lake builds them separately. In each environment
the check file derives \texttt{Dujella.problem\_1\_7d} from the theorem
shown below. The counts include all theorem entries in that proof
module, including shared material.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrc@{}}
\toprule
Source & Final theorem & Entries & Result\\
\midrule
\leanfile{FirstProof.lean} & \texttt{Dn.First.finiteness\_explicit} & 2,706 & \textsf{PASS}\\
\leanfile{SecondProof.lean} & \texttt{Dn.Second.finiteness\_explicit} & 3,110 & \textsf{PASS}\\
\bottomrule
\end{tabular*}
\end{center}

\noindent Lake reported \texttt{Build completed successfully.}
The build treated warnings as errors. Both final theorems depend only on
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The audit found no additional axioms or proof placeholders
(\texttt{sorry} or \texttt{admit}).

\paragraph{Reproduction.}
I first posted the PDF on GitHub on 25 December 2026~\cite{Code}.
The accompanying Lean archive contains the sources from
\leanproject{} at revision \texttt{7fb28f0}. Its
\leanfile{lean-toolchain} and \leanfile{lake-manifest.json}
fix the compiler and library versions. With Git and Elan installed,
run the command for your platform in the directory containing both proofs.
\begin{center}
\begin{tabular}{@{}ll@{}}
macOS Terminal & \texttt{bash verify.sh}\\[2pt]
Windows PowerShell & \texttt{lean -DwarningAsError=true -{}-run -{}- Verify.lean}
\end{tabular}
\end{center}
\noindent
The \leanfile{README.md} gives setup instructions for both platforms.
The files \leanfile{CheckFirst.lean} and \leanfile{CheckSecond.lean}
display the exact six square conditions. The audit in
\leanfile{ProofAudit.lean} checks the axioms of safe, nonpartial
declarations in each proof module and tests which intermediate
theorems the two final results use.

\plainsection{Declaration of AI use}\label{sec:ai}
I selected Problem~1.7(d) from Dujella's list and directed the investigation.
I used OpenAI's ChatGPT-6.3 Astra Pro exclusively. The AI system proposed proof
strategies, developed substantial parts of both mathematical arguments,
drafted the manuscript, searched for gaps and proposed repairs.
It also generated and debugged the Lean proofs and verification
scripts and helped prepare this preprint and its references.

I requested repeated checks, particularly of the denominator estimates
and the multiplicity argument. I personally ran the Lean verification
reported above. That run checks the formal statements and proof terms.
I take responsibility for the manuscript and the accompanying files.

\plainsection{Acknowledgements}
I thank Andrej Dujella for maintaining his problem list~\cite{List}.
I gratefully acknowledge Goran Dražić's earlier work~\cite{Dr} on
this same problem, in particular his quantitative descent and proposed
effective bound for the total number of quadruples. I also acknowledge
the five near-squares theorem of Dujella, Kazalicki and
Slijepčević~\cite{DKS}. I thank the Lean and mathlib communities
for their software.

\clearpage
\begingroup
\renewcommand{\refname}{References}
\phantomsection

\endgroup

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{7pt plus 1pt minus 1pt}
\setlength{\parskip}{0pt}

\bibitem{Code}
J.~Agbanwa, \emph{DujellaProject. Problem 1.7(d), manuscript and Lean~4
formalisation}, GitHub, 2026.
\href{https://github.com/JAgbanwa/DujellaProject/commit/95dff577d7bec9d4c92f4e0a278e34cefc1654d0}{Original PDF posted 25 December 2026}.
Lean sources at \leanproject,
\href{https://github.com/JAgbanwa/DujellaProject/tree/7fb28f0e439b451faf5265c0ab35fe4b926b522a}{revision \texttt{7fb28f0}}.
The \href{https://github.com/JAgbanwa/DujellaProject/blob/8e4abd210b446c572300dd18f6776499503b8aab/README.md}{macOS verification record} is at revision \texttt{8e4abd2}.

\bibitem{Badesa}
J.~Badesa, On the asymptotics of \(D(n)\)-pairs and triples,
\emph{Ramanujan Journal} \textbf{67} (2025), article~101.
\doi{10.1007/s11139-025-01149-9}.

\bibitem{Cassels}
J.~W.~S.~Cassels, \emph{An Introduction to the Geometry of Numbers},
Classics in Mathematics, Springer, Berlin, 1997.
\doi{10.1007/978-3-642-62035-5}.

\bibitem{Lean}
L.~de Moura and S.~Ullrich, The Lean~4 theorem prover and programming
language, in \emph{Automated Deduction -- CADE~28}, Lecture Notes in
Computer Science \textbf{12699}, Springer, 2021, 625--635.
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{\texttt{doi:10.1007/978-3-030-79876-5\_37}}.

\bibitem{Dr}
G.~Dražić, \emph{Effective finiteness of Diophantine quadruples with
nonsquare shift}, preprint, 21 December 2026.
\preprint{2612.05536v1}.

\bibitem{DKM}
G.~Dražić, M.~Kazalicki and R.~Mrazović, Equidistribution of Diophantine
pairs among the equivalence classes of quadratic forms,
\emph{Research in Number Theory} \textbf{12} (2026), article~85.
\doi{10.1007/s40993-026-00776-5}.

\bibitem{D08}
A.~Dujella, Conjectures and results on the size and number of
Diophantine tuples, in T.~Komatsu (ed.), \emph{Diophantine Analysis and
Related Fields}, AIP Conference Proceedings \textbf{976} (2008), 58--61.
\doi{10.1063/1.2841911}.

\bibitem{Book}
A.~Dujella, \emph{Diophantine \(m\)-tuples and Elliptic Curves},
Developments in Mathematics \textbf{79}, Springer, Cham, 2024.
\doi{10.1007/978-3-031-56724-7}.

\bibitem{List}
A.~Dujella, \emph{Open problems on Diophantine \(m\)-tuples and elliptic
curves}, Problem~1.7(d), pp.~3--4. Online list, versions of 22 and 25
December 2026. \url{https://web.math.pmf.unizg.hr/~duje/pdf/open2.pdf}.

\bibitem{DKS}
A.~Dujella, M.~Kazalicki and S.~Slijepčević, \emph{Regularity and
finiteness of Diophantine quadruples with square shifts}, preprint,
21 December 2026. \preprint{2612.04827v2}.

\bibitem{DP}
A.~Dujella and V.~Petričević, On the largest element in
\(D(n)\)-quadruples, \emph{Indagationes Mathematicae}
\textbf{30} (2019), 1079--1086.
\doi{10.1016/j.indag.2019.08.003}.

\bibitem{Mathlib}
The mathlib Community, The Lean mathematical library, in
\emph{Proceedings of the 9th ACM SIGPLAN International Conference on
Certified Programs and Proofs}, ACM, 2020, 367--381.
\doi{10.1145/3372885.3373824}.

\bibitem{Siegel}
C.~L.~Siegel, Über einige Anwendungen diophantischer Approximationen,
\emph{Abhandlungen der Preußischen Akademie der Wissenschaften,
Physikalisch-Mathematische Klasse} (1929), no.~1, 1--70.

\end{thebibliography}
\end{document}